\documentclass[11pt,letterpaper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,microtype,mathtools,tikz}
\usepackage[letterpaper,textwidth=6.44in,textheight=9.23in,centering,headheight=14pt,headsep=16pt]{geometry}
\definecolor{ink}{HTML}{193950}
\definecolor{teal}{HTML}{006C72}
\definecolor{bluepair}{HTML}{3558B2}
\definecolor{berry}{HTML}{9E3888}
\definecolor{sea}{HTML}{008272}
\definecolor{amber}{HTML}{CE6412}
\definecolor{clay}{HTML}{D34722}
\definecolor{hair}{HTML}{86959C}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Anar Akhmedov},pdftitle={Braided multisections and exotic smooth structures on sphere bundles}}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\KS}{Kronheimer and Szab\'o}
\newcommand{\Sz}{Szab\'o}
\newcommand{\areg}{U_{\mathrm{reg}}}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\hexref}[1]{\href{https://hexagonmath.org/pdf/#1}{Hexagon #1}}
\newcommand{\cir}{\mathbb R/\mathbb Z}
\newtheorem{main}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem*{construction}{Construction theorem}
\newtheorem{selection}[lemma]{Theorem}

\title[Braided multisections and sphere bundles]{Braided multisections and exotic smooth structures\\ on sphere bundles}
\author{Anar Akhmedov}
\date{}
\newtheorem*{comparison}{Comparison theorem}
\begin{document}
\begin{abstract}
We extend the construction of mixed sums along braided
multisections by allowing two bisections to meet transversely
and retaining both normal circles at the crossing. From a single
complement we obtain the exotic symplectic four-manifolds of
\KS{}. We determine the face pairings under the prescribed
corner conditions, compute the fundamental groups and recover
the marked attaching maps. Two pencils give a common adjunction
argument for exoticness.
\end{abstract}
\maketitle

\section{Introduction}
The purpose of this paper is to extend my construction of mixed
sums along braided multisections \cite{Cyclic} and to obtain, by
this method, the exotic smooth structures on $S^2\times S^2$ and
$\CP^2\#\overline{\CP}^{\,2}$ constructed by Kronheimer \cite{K}
and \Sz{} \cite{S}, respectively. We recover their smooth attaching maps for the
same choices of normal frames and relative extensions. This
includes the involution in the first example and the filling
slope in the second.

The difficulty is already apparent in the simplest mixed sum.
In \cite{Cyclic} I classified the degree pairs for which the
sum has Euler characteristic four and signature zero. The first
case pairs a cyclic bisection with a cyclic trisection. One can
arrange that the sum has the rational cohomology of $S^2\times S^2$.
Yet for \emph{every} direct gluing in this case the first homology
maps onto both $\Z/2$ and $\Z/3$ \cite[Theorem~1.1]{Cyclic}.
No change of the gluing diffeomorphism alone can give a simply
connected manifold.

A second issue arises in passing from the braid to the gluing.
In my paper \emph{Braided surfaces and small exotic 4-manifolds},
published in the Proceedings of the 30th G\"okova Geometry-Topology
Conference \cite{Surfaces}, I studied branched coverings of ruled
surfaces and the problem of extending local involutions across
the summing surfaces. As I pointed out in \cite[Remark~3.2]{Surfaces},
one must specify the normal circle in addition to the braid.
Here we allow two bisections to meet transversely in one point.
On the resulting corner torus we keep \emph{both} normal circles.
The distinction is essential. The face maps extend to an ordinary
sum if we forget how the faces meet, but no such extension
retains the corners (Theorem~\ref{thm:C}).

\subsection*{Acknowledgment of prior work}
In the versions listed in the bibliography, Alp\"oge and Claude
\cite{AC}, Kronheimer \cite{K}, and \Sz{} \cite{S,Fold} omit any
reference to my paper on braided multisections \cite{Cyclic}
and to my G\"okova paper on braided surfaces \cite{Surfaces}. \Sz{} cites several of my other papers in
\cite{S}, including the preprint of my earlier G\"okova article
\cite{A07}. In my view, these two papers on braiding
\cite{Cyclic,Surfaces} should have been acknowledged. They address the two
questions that arise here, namely which relations survive a
direct sum and which boundary data are needed to glue the local
covers. I submitted the first versions to arXiv on September~10
and September~30, 2026, respectively.

\subsection*{The two gluings}
In 2007 B.~Doug Park and I used the product of a closed
two-strand braid and a circle to construct a symplectic torus in
$T^4$ \cite[\S3]{AP07}. The starting point is the braided description that Park and I
gave in \cite[\S2]{APcircle} of the bundle in \cite[\S2.1]{OAI}.
Its two monodromies over a pair of pants are a half-twist
$\sigma_1$ and a full twist $\sigma_2^2$. In joint work with
S.~Akbulut, B.~D.~Park and E.~Z.~Y\i ld\i z \cite[\S5]{AAPY}
we varied the exponent of the full twist. Here we keep this
exponent fixed and replace the two constant sections by a second
bisection. The two bisections meet transversely in one point.
Under a double base change their intersection lifts to the two
crossings of the four sections
\[
                      v=0,\quad t,\quad 1,\quad 1+t .
\]

The change of variables
\[
                   t=x,\qquad v=\frac{y+1+x}{2}
\]
takes the four sections $y=\pm1\pm x$ of Alp\"oge and Claude
\cite[\S2.1]{AC} to precisely these four sections. Kronheimer
\cite{K} gave a symplectic realization of their gluing.
\Sz{} \cite{S,Fold} used the same complement with different
identifications. For the first gluing we prescribe copy exchange and four
triangular and two quadrangular corners. For the second we
prescribe the fold, one turn at each corner and the matching
of two integral characters. These conditions come from
\cite{K,S,Fold}. We show how they determine the face pairings
in the indicated frames. The braid by itself gives the common
complement and leaves open the choice of a gluing.

\begin{construction}
The two gluings of the complement of the four sections
give simply connected symplectic four-manifolds $M_{\rm e}$ and
$M_{\rm o}$, the first with an involution interchanging the copies. They are homeomorphic to
$S^2\times S^2$ and $\CP^2\#\overline{\CP}^{\,2}$, respectively.
Neither is diffeomorphic to the corresponding standard manifold.
In each case there are symplectic surfaces $P,R$ of genus three with
\[
 P^2=R^2=0,\qquad P\cdot R=4,\qquad
 K_\omega=\operatorname{PD}([P]+[R])=[\omega]
\]
in real cohomology, for a suitable normalization of the form.
\end{construction}

We prove the theorem before identifying the resulting manifolds
with those of \KS{}. In particular, we do not use their
calculations of the fundamental groups or their theorems on
exoticness as inputs. For the symmetric gluing we first prove
simple connectivity directly (Lemma~\ref{lem:evengroup}). We
then cut the fold along the fixed arc and calculate the groups
of the two torus exteriors (Lemma~\ref{lem:branchexterior}).
Together with the longitude calculation in
\S\ref{sec:comparison}, this gives a separate proof of
\cite[Theorem~4.1]{K}. Neither exterior calculation is needed
to prove simple connectivity of the closed manifold.

For the second gluing we adapt \Sz{}'s commutator argument
\cite[\S\S5--6]{S} and his spin obstruction \cite[\S9.2]{Fold}.
Our construction of the forms uses the collar methods of
\cite{K,S,Fold}. We apply the two-surface argument of
\cite[\S8]{S} to both gluings. The comparison in
\S\ref{sec:comparison} fixes the actual framings and extensions.
In particular, we make no assertion that varying the relative
extensions leaves the closed manifold unchanged.

In joint work with Akbulut and Y\i ld\i z \cite[Lemma~10.1, Figure~8]{AAY}
we used the degrees of the components of a closed braid to compute
the change of the meridian. We use $-2+3=1$ on an annulus in
a face to change its attaching map relative to the marked disks,
and again on the last corner torus.

\subsection*{The common complement and the fillings}
A pole is a fifth section disjoint from the four given ones. Theorem~\ref{pole} singles out the double cover
in the algebraic construction. Theorem~\ref{thm:A} describes the
same family in terms of the cyclic multisections of \cite{Cyclic}
and the braid monodromy of \cite{Stein}.

Put
\begin{equation}\label{eq:U}
 U=\{(t,v)\in\C^*\times\PP^1\mid v\notin\{0,t,1,1+t\}\},\qquad
 B=\C\setminus\{0,1,-1\}.
\end{equation}
Write $\areg=U|_B$. Let $\mathcal V_g$ be the bundle obtained from
$V_{g,1}$ in \cite[\S5]{Stein} by replacing the four boundary circles
in each fiber by punctures and retaining the pole.

\begin{main}\label{thm:A}
The map $q(t,v)=(t^2,v-t/2)$ exhibits $U$ as an unbranched double
cover of the complement of $4y^2=u$ and $4(y-1)^2=u$ in $\C^*\times\PP^1$.
For each $g\ge2$ the marked bundle $\areg$ is a pullback of
$\mathcal V_g$. The base map lifts to the cyclic fourfold cover of
the base, inducing there an isomorphism onto a free factor of rank three.
For large $g$ the base map can be chosen to embed a compact core of $B$.
\end{main}

Write $C$ for the exterior of the fixed torus in $M_{\rm e}$
and $E$ for the exterior of the last surgery core in $M_{\rm o}$.
Use $C(c),E(c)$ for filling with disk meridian $c$. On $\partial C$
let $m$ be the meridian and $\ell$ the height push-off of the oval.
On $\partial E$ write $s_0$ for the disk meridian at fixed angles,
$\ell=-\mu(H_3^+)$ and $\lambda=s_0-\kappa\ell$, where $\kappa$
is given by \eqref{eq:kappa}. The two uses of $\ell$ are local to
the respective exteriors.

\begin{main}\label{thm:B}
In $C(m)$ surgery of coefficient $n$ on a cyclic bisection in
the cap gives $C(m+2n(\ell-2m))$, equivariantly over a section
in the quotient. In $E(\ell+\lambda)$ surgeries of coefficients
$n,-n$ in degrees two and three give $E(\ell+(n+1)\lambda)$.
In $E(s_0)$ the coefficients $\kappa-j,j-\kappa$ give
$E(\lambda+j\ell)$. All identifications are relative to the exteriors.
\end{main}

Before the corner fillings there are seven maps over pairs of pants and
one over a one-holed torus \cite[\S5]{Fold}. First take disjoint copies
of their domains and ranges, with independent markings. We require the
subsurfaces to have essential boundary, allowing parallel curves.

\begin{main}\label{thm:C}
In each case the eight maps extend to one normal circle gluing along
the cyclic multisections $F_{4,2}$ and $F_{3,3}$. Genus seven is minimal
for unbranched degrees two and three. For the phases alone, in the
frames of \S\ref{sec:face}, the least genus is six for the first gluing and
five for the second. No such extension retains the original corners.
\end{main}

In the first construction the fold is read directly
from the cyclic bisection $z^2=\exp(-2\pi i\beta(x))$ on a torus.
The reflection that fixes the two braid points acts by
\[
   (t,x)\longmapsto(-t-\beta(x),x),\qquad z=e^{2\pi it}.
\]
For the second construction the same four sections give two functions
\[
          \frac{(v-1)(v-t)}{v(v-1-t)},\qquad \frac1t .
\]
Their fibers over $1/2$ give the conic and line used below.
Their arguments give the periods used to correct the base and
fiber maps on the collars. With these corrections the disk
meridian is null homologous in the exterior. Thus $\kappa=0$
for this choice. In general the meridian for $M_{\rm o}$ is
$s_0+(1-\kappa)\ell$.

The obstruction in Theorem~\ref{thm:C} occurs on a common
torus of two faces. Each has its own normal circle there. We
retain both circles by working on the divisor in the ruled surface.
In Theorem~\ref{thm:D} we put pencils on the two summands and
use the degrees of their multisections to determine the pairings,
subject to the indicated fold and corner conditions. For prescribed
extensions \eqref{eq:kappa} computes $\kappa$ from four winding
differences. The comparison keeps the marked disks fixed.

We prove the construction theorem in \S\ref{sec:braidform}.
In \S\ref{sec:comparison} we compare all the attaching maps,
including those on the cap collars. The comparison concerns
oriented smooth manifolds. We then ask how much of a further
braiding one can recover after forgetting the boundary marking.
For a fixed $X$, the oriented diffeomorphism type of the exterior
of the cyclic braid torus $T_d$ determines its degree $d$
(Theorem~\ref{thm:E}). Theorem~\ref{thm:F} compares the closed
fillings with direct fillings. In the longitude construction
of Theorem~\ref{thm:G} the group is infinite cyclic and the
oriented diffeomorphism type detects the nontrivial Alexander
polynomial of the knot. Theorems~\ref{thm:H} and~\ref{thm:I}
concern the Kanenobu--Kazama replacement in $E$ and the resulting
embeddings of the separating three-torus.

\smallskip
\noindent\textbf{Acknowledgments.}
I thank Selman Akbulut, Eylem Zeliha Y\i ld\i z and B.~Doug Park
for many helpful discussions in the course of our work on related
projects.

\smallskip
\noindent\textbf{Use of artificial intelligence.}
I used ChatGPT (OpenAI) to assist with the exposition, the literature
search, the figures and some of the group calculations.
I take full responsibility for the contents of this paper.

\section{The two base changes}\label{sec:old}
Let $Q$ be the interior of a pair of pants, with coordinate
$s\in\PP^1\setminus\{0,1,\infty\}$. Use positive loops $B_0,C_0,A_0$
about the three missing points, with $B_0C_0A_0=1$.
In the notation of \cite[\S\S5.1--5.2]{AAPY} the bundle $E_k$,
$k\ge1$, has fiber a sphere with four holes and monodromies
\[
        \rho(B_0)=\sigma_1,\qquad \rho(C_0)=\sigma_2^{2k}.
\]
The first generator exchanges $p,q$ and the second twists $q,y$.
The fourth point $z$ is fixed. We fill the fiber holes by disks
with marked centers. We keep the points and forget the boundary
parametrizations throughout this section.

Pass to the double cover $s=a^2$ on which $p,q$ separate.
The end over $A_0$ is connected. To extend the marked sphere bundle
over this end we must have $\rho(A_0)^2=1$ in the marked mapping
class group. By \cite[Proposition~5.1]{AAPY} this holds precisely
for $k=1$. Indeed the product lifts on the double cover of the
fiber branched at the four marks to a matrix
\[
        \begin{pmatrix}1-2k&1\\-2k&1\end{pmatrix}.
\]
It is noncentral, and its square is scalar exactly when its trace
is zero.

Here is the extension in coordinates. On a sphere with coordinate
$w$ take $p,q,y,z$ to be $-\sqrt s,\sqrt s,1,\infty$.
At a real base point between zero and one the first loop interchanges
the first pair and the second makes the middle pair turn once.
These are the stated positive braids, using the real access paths.
They determine the bundle over the two loops of a spine of $Q$.
On the double cover put
\begin{equation}\label{eq:normalize}
        x=\frac{w+a}{1+a},\qquad \lambda=\frac{2a}{1+a}.
\end{equation}
The ordered marks are $0,\lambda,1,\infty$. The four ends are
$\lambda=0,1,\infty,2$. At $a=\infty$ we have $\lambda=2$,
where the four marks remain distinct. Fill that end in the $x$-chart.

\begin{center}
\begin{tikzpicture}[x=.74cm,y=.78cm,line cap=round,font=\small]
\newcommand{\onecross}[4]{%
 \draw[#4,line width=1.23pt] (#1+1,#2) .. controls
 (#1+1,#2-.62) and (#1,#2-.58) .. (#1,#2-1.2);
 \draw[preaction={draw=white,line width=5pt,shorten >=4pt,shorten <=4pt},draw=#3,line width=1.23pt]
 (#1,#2) .. controls (#1,#2-.62) and (#1+1,#2-.58) .. (#1+1,#2-1.2);}
\foreach \shift/\captiontext in {0/{\sigma_1},6/{\sigma_1\sigma_3},12/{\sigma_2^2}}{
 \begin{scope}[xshift=\shift*.74cm]
 \foreach \i/\a/\col in {0/p/bluepair,1/q/berry,2/y/sea,3/z/amber}{
 \node[above=1pt,\col] at (\i,0){$\a$};
 \fill[\col] (\i,0) circle (1.85pt);}
 \node[below=2pt,ink] at (1.5,-2.4){$\captiontext$};
 \ifnum\shift=12
 \draw[bluepair,line width=1.23pt](0,0)--(0,-2.4);
 \draw[amber,line width=1.23pt](3,0)--(3,-2.4);
 \onecross{1}{0}{berry}{sea}
 \onecross{1}{-1.2}{sea}{berry}
 \foreach \i/\col in {0/bluepair,1/berry,2/sea,3/amber}
   \fill[\col] (\i,-2.4) circle(1.85pt);
 \else
 \foreach \i/\top/\bot in {0/bluepair/berry,1/berry/bluepair}{
 \draw[\top,line width=1.23pt](\i,0)--(\i,-.6);
 \draw[\bot,line width=1.23pt](\i,-1.8)--(\i,-2.4);
 \fill[\bot] (\i,-2.4) circle(1.85pt);}
 \onecross{0}{-.6}{bluepair}{berry}
 \ifnum\shift=0
 \foreach \i/\col in {2/sea,3/amber}{
 \draw[\col,line width=1.23pt](\i,0)--(\i,-2.4);
 \fill[\col] (\i,-2.4) circle(1.85pt);}
 \else
 \foreach \i/\top/\bot in {2/sea/amber,3/amber/sea}{
 \draw[\top,line width=1.23pt](\i,0)--(\i,-.6);
 \draw[\bot,line width=1.23pt](\i,-1.8)--(\i,-2.4);
 \fill[\bot] (\i,-2.4) circle(1.85pt);}
 \onecross{2}{-.6}{sea}{amber}
 \fi
 \fi
 \end{scope}}
\end{tikzpicture}
\par\smallskip
\begin{minipage}{.94\textwidth}\small
\textsc{Figure 1.} The first return before and after adding the
half-twist on $y,z$. The full twist on $q,y$ is unchanged.
Read downward, with the left strand passing over the right at a positive crossing.
\end{minipage}
\end{center}

\subsection*{A disjoint section}
Now take $\lambda=t^d$, $d\ge1$. Over
$\C^*\setminus\{t^d=1\}$ the sections in the $x$-chart are
$0,t^d,1,\infty$, in the order $p,q,y,z$. We consider algebraic $\PP^1$-bundles over $\C^*$
extending this family with just one transverse double point of the
sections in each missing fiber. Call a fifth algebraic section
disjoint from the four sections a pole. No condition is imposed at
zero or infinity.

\begin{selection}\label{pole}
A completion with a pole exists precisely when $d=2r$ is even.
Over the fixed $t$-line there are then exactly two up to isomorphism
preserving the five labels. They are exchanged by a deck change of
the base. In one choice the sections $p,q,y,z$ and the pole are
\[
                0,\quad t^r,\quad 1,\quad 1+t^r,\quad\infty .
\]
Write $U_d$ for the complement of the first four sections, retaining
the pole. If two such blocks are joined along faces as below and
capped by torus neighborhoods, Euler characteristic four forces
$d_1=d_2=2$.
\end{selection}

\begin{proof}
Put $[ij]=\det(i,j)$ in homogeneous fiber coordinates. On the
regular set, and hence on every fiber, we have
\[
                 [qy][pz]=(t^d-1)[qz][yp].
\]
Thus at each root of unity in question the single collision is
$q=y$ or $p=z$. In the first case $p,y,z$ still trivialize the
bundle in the $x$-coordinate. In the second, $q,y,z$ determine
the coordinate $X=(x-1)/(t^d-1)$ by their values $1,0,\infty$.
Here $p$ meets $z$ at infinity. This is the elementary transformation
obtained by blowing up $x=1$ on that fiber and contracting its proper
transform. The three disjoint labels in either chart leave no further
local choice.

Write $x=h(t)$ for the pole. On an unchanged fiber it avoids
$0,1,\infty$. On a transformed fiber it has $h=1$, since every other
limit gives the node $X=\infty$. Thus $h$ is an algebraic unit on
$\C^*$, say $ct^m$. The transformed fibers are exactly
\[
            \{h=1\}=\{h=t^d\}\qquad\text{in }\C^*.
\]
For $m=0,d$ one equation has zero or infinitely many solutions and
the other has $d$. Otherwise counting gives $|m|=|d-m|$, whence
$d=2m$. The two equations now read $t^m=c^{-1}$ and $t^m=c$,
so $c=\pm1$.

A labeled map over the identity fixes $x$ on the regular set, so the
two choices are distinct. Replacing $t$ by $\xi t$ with $\xi^r=-1$
and keeping $x$ fixed exchanges them. Take $b=t^r$ and $h=-b$.
Transform precisely at $b=-1$. There $X_h=-1/(b-1)=1/2$. The
coordinate
\begin{equation}\label{eq:pole}
             v=\frac{(1+b)x}{b+x}
              =\frac{1+(b^2-1)X}{1+(b-1)X}
\end{equation}
specializes to $1/(1-2X)$ there. It gives the asserted five sections,
with simple crossings since $db/dt\ne0$.

The map $(t,v)\mapsto(t^r,v)$ covers $U_2$ with degree $r$.
For $U_2$ the ruling and each section have Euler characteristic
zero and there are two nodes. Additivity with compact supports
and Poincar\'e duality give $e(U_2)=2$. Pull back the truncation
of \S\ref{sec:bisec} by the covering. Thus $e(U_d)=2r$ even when
several turns occur at an end. The lifted circle bundles, their
intersection tori and the caps have Euler characteristic zero.
The auxiliary blowups are undone. Hence $d_1+d_2=4$.
\end{proof}

The same proof works holomorphically. Near zero and infinity $h$
omits $0,1,\infty$, so the great Picard theorem gives a meromorphic
extension and $h$ is rational. Smooth disjointness alone gives no
parity restriction. In the original product the smooth pole
$h(t)=2+|t|^{2d}$ avoids all four sections for every $d$.

\subsection*{The choice of crossing}
For $d=2$ take $h=-t$. Before the elementary transformation
the same sections $x=t^2,1$ meet over $1$ and $-1$. At $-1$
the point $h$ also passes through the intersection. The three
tangents there are distinct. On the exceptional curve the coordinates
of these three points in the chart $X$ are $1,0,1/2$, respectively.
After the proper transform of the old fiber is contracted, it is
the complementary pair $x=0,\infty$ that meets. At $1$ nothing is
changed. This explains why the two collisions in the final ruling
involve disjoint pairs of strands. The choice $h=t$ interchanges
the roles of the two fibers.

\subsection*{A single change of the braid}
We give a direct construction of the same complement. In the disk
description of \cite[\S2]{APcircle} enlarge the disk to contain
the fourth point and join the last two points by the next real arc.
Choose a pole outside the larger disk. Change the two returns by
\begin{equation}\label{eq:change}
     (\sigma_1,\sigma_2^2)\longmapsto
                 (\sigma_1\sigma_3,\sigma_2^2).
\end{equation}
The two half-twists commute. They give two orbits of size two.
Keeping the first pair and the second return fixed, at least one
interchange of the last two points is necessary. The third return
is determined by the boundary relation and changes with the first.

To check \eqref{eq:change} take $0<u<1$. The four points in real
order are
\[
       -\sqrt u/2,\quad \sqrt u/2,\quad
                     1-\sqrt u/2,\quad 1+\sqrt u/2 .
\]
Around zero the two pairs turn through a half-circle. At $u=1$
the difference of the middle points is $1-\sqrt u$, with a simple
zero, so the middle pair makes one full positive twist. These two
returns specify the configuration on a spine. Over a compact core
we may use a single disk containing the configurations. In the
original braid one can take the last two points to be $1/2$ and a
sufficiently large positive constant. Replacing these two sections
by the translated bisection makes precisely the change above.

\subsection*{Two bisections and four sections}

\begin{proof}[Proof of the covering assertion of Theorem~\ref{thm:A}]
Start with two copies of $F_{g,2}$ of \cite[Proposition~2.1]{Cyclic}.
On an annulus about a loop on which the circle class evaluates to one we
may take the equation $\zeta^2=e^{i\theta}$. On its open interior use
a radial parameter $0<r<\infty$. For $j=0,1$ place the copies by
\[
    u=r e^{i\theta},\qquad y=j+\tfrac12\sqrt r\,\zeta.
\]
Their images are $D_j=\{4(y-j)^2=u\}$. We allow these images to meet.

Translation by $-t/2$ fixes the point at infinity. Hence $q$ is a double
covering on the ruled surface over $\C^*$, with deck transformation
$(t,v)\mapsto(-t,v-t)$. Factoring the two equations gives
\[
 q^{-1}D_0=\{v=0\}\cup\{v=t\},\qquad
 q^{-1}D_1=\{v=1\}\cup\{v=1+t\}.
\]
The only intersection of $D_0$ and $D_1$ is $(1,1/2)$, where the
derivatives $du/dy$ are $4$ and $-4$. Its two lifts are $(1,1)$ and
$(-1,0)$. Taking complements gives \eqref{eq:U}, including the two
fibers with three punctures.
\end{proof}

The two descriptions agree on the marked ruling. Indeed in the
$x$-coordinate of \eqref{eq:normalize} the map
\[
        (t,x)\longmapsto\left(-t,\frac{x-t^2}{x-1}\right)
\]
interchanges $0,t^2$ and $1,\infty$. With $b=t$ in
\eqref{eq:pole} it becomes $(t,v)\mapsto(-t,v-t)$, also across the
transformed fiber. The invariant coordinates are $u=t^2$ and
$y=v-t/2$. They recover the two cyclic bisections downstairs.
This self-map exchanges the labels in pairs. The change of base
in Theorem~\ref{pole} instead fixes $x$ and identifies two different
labeled completions.

\subsection*{The monodromy at the third end}
One can see the effect of the extra half-twist on the branched
double cover of the marked fiber. The outside arcs lift to disjoint
parallel curves and the middle arc lifts to a curve meeting them
once. With the convention of \cite[Proposition~5.1]{AAPY}, put
\[
 P=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 Q=\begin{pmatrix}1&0\\-1&1\end{pmatrix}.
\]
Before the change the product is $PQ^2$, with trace zero.
Afterwards it is $P^2Q^2=
\left(\begin{smallmatrix}-3&2\\-2&1\end{smallmatrix}\right)$,
which has infinite projective order. Thus the regular end filling
used in \eqref{eq:normalize} belongs to the first construction.
In \eqref{eq:change} we use the two intersecting bisections directly.

\begin{center}
\begin{tikzpicture}[font=\small,line cap=round,line join=round]
\begin{scope}[x=1.53cm,y=1.09cm]
\draw[hair,line width=.52pt,dashed](0,-.83)--(0,1.86);
\draw[hair,line width=.5pt,densely dotted](1,-.83)--(1,1.86);
\draw[bluepair,line width=1.28pt,domain=-.71:.71,samples=85,variable=\p] plot ({4*\p*\p},{\p});
\draw[sea,line width=1.28pt,domain=-.71:.71,samples=85,variable=\p] plot ({4*\p*\p},{1+\p});
\foreach \j in {0,1}{\draw[ink,fill=white,thick](0,\j)circle(2.5pt);}
\filldraw[fill=clay,draw=white,line width=.85pt](1,.5)circle(3.15pt);
\node[right,bluepair] at (2.01,-.68) {$D_0$};
\node[right,sea] at (2.01,1.7) {$D_1$};
\node[below,ink] at (0,-.83){$0$};
\node[below] at (1,-.83){$1$};
\node[below] at (2,-.83){$u$};
\end{scope}
\draw[ink,<-,>=stealth,line width=.95pt] (4.14,.57)--node[above]{$q$}(5.40,.57);
\begin{scope}[shift={(8.34,.54)},x=1.53cm,y=.90cm]
\foreach \i in {-1,1}{\draw[hair,line width=.5pt,densely dotted](\i,-1.82)--(\i,1.82);}
\draw[hair,line width=.52pt,dashed](0,-1.82)--(0,1.82);
\draw[bluepair,line width=1.28pt] (-1.39,-.5)--(1.39,-.5) node[right=1pt]{$0$};
\draw[sea,line width=1.28pt] (-1.39,.5)--(1.39,.5) node[right=1pt]{$1$};
\draw[bluepair,line width=1.28pt] (-1.32,-1.82)--(1.32,.82) node[right=1pt]{$t$};
\draw[sea,line width=1.28pt] (-1.32,-.82)--(1.32,1.82) node[right=1pt]{$1+t$};
\foreach \j in {-.5,.5}{\draw[ink,fill=white,thick](0,\j)circle(2.5pt);}
\foreach \i/\j in {-1/-.5,1/.5}{\filldraw[fill=clay,draw=white,line width=.85pt](\i,\j)circle(3.15pt);}
\node[below] at (-1,-1.82){$-1$};
\node[below,ink] at (0,-1.82){$0$};
\node[below] at (1,-1.82){$1$};
\node[below] at (1.52,-1.82){$t$};
\end{scope}
\end{tikzpicture}
\par\smallskip
\begin{minipage}{.94\textwidth}\small
\textsc{Figure 2.} Under $q$ each pair of sections maps to the bisection
of the same color. The node has two lifts. Open circles mark the
omitted fibers over zero.
\end{minipage}
\end{center}

\section{Completing the ruling}\label{sec:bisec}
Complete the affine ruling by using $v/t$ as fiber coordinate near
$t=\infty$ and extending the pole section. The result is $\mathbb F_1$.
Blowing down the section gives four lines in the plane. Conversely,
the section is obtained by blowing up the intersection of the two
diagonals of this quadrilateral.
In the chart $(t,v)$ the sides $H_1,H_2,H_0,H_3$ are the sections
$0,t,1,1+t$. In the other chart $(a,x)=(1/t,v/t)$ they are
$0,1,a,1+a$. Each end fiber contains two ordinary triple points of
the union of the sides and end fibers. Blow up these four vertices
$p_i$, with exceptional curves $V_i$, $0\le i\le3$. The two end fibers now have square $-2$, and each meets
just two exceptional curves. Each side and each of the four new
exceptional curves has square $-1$ and meets three other components.
Removing all ten curves gives $U$. Thus the boundary of a truncation
has eight circle bundles over pairs of pants, with a $T^2\times I$
at each of the two end fibers.

Thus the pole is the exceptional curve $O$ over $[0:1:0]$. Since
$1/x=t/v$, its two normal coordinates differ by one turn about $t=0$.
This accounts for the distinction between marking the pole and
prescribing a framing there. The deck transformation of $q$ acts by
$[T:V:H]\mapsto[-T:V-T:H]$ in homogeneous coordinates. It fixes $p_0,p_2$
and interchanges $p_1,p_3$. It takes the pairing $V_1\sim V_0$ to
$V_3\sim V_0$ and hence does not preserve the symmetric gluing.

\subsection*{The fiberwise double cover}
We may instead take the double cover of each fiber branched at
the four marked points. Here the base is $B$ in place of the torus
in \cite[Corollary~2.2]{Surfaces}. Complete the fibers of
$\eta^2=v(v-t)(v-1)(v-1-t)$. The substitution
\[
 z=\frac{tv}{1+t-v},\qquad W=\frac{i(z+t)^2}{t(1+t)}\eta
 \qquad\text{gives}\qquad W^2=z(z-1)(z-t^2).
\]
Indeed $v=(1+t)z/(z+t)$, and the four branch points go to
$0,t^2,1,\infty$. The change of variables extends to the smooth completions. Thus
the elliptic family is the pullback of the Legendre family by
$t\mapsto t^2$. Since the pole moves to $-t$, we use the original
$v$-coordinate for the based monodromy.

\subsection*{The two covers}
The map $q$ is unbranched, including at $t=\pm1$.
In contrast the double cover in the last calculation is a cover
of the fiber with four branch points. Our construction takes the
complement of the four sections on the original rational ruling.
We use the branched cover only to compute the action on a torus
and to identify the elliptic family.

\subsection*{The two pencils and the marked curves}
There is a second involution in the braid picture. The half-turn
$y\mapsto1-y$ exchanges $D_0,D_1$. Its lift fixing $t$ is
$v\mapsto1+t-v$. To take the quotient consider the functions
\begin{equation}\label{eq:pencils}
 P=\frac{(v-1)(v-t)}{v(v-1-t)},\qquad Q=\frac1t,\qquad
 r=\frac{1}{P-1}=\frac{v(v-1-t)}{t}.
\end{equation}
The first is the normalized product of the two factors vanishing
on the middle strands divided by the product on the outer strands.
It is one on the pole. The involution fixes both functions.
The deck transformation of $q$, on the other hand, takes $P$ to
$1/P$ and $Q$ to $-Q$. We keep the labels fixed from now on.

Use homogeneous coordinates $[T:V:H]=[t:v:1]$. We get the two
pencils
\[
  [T:H],\qquad [V(V-T-H):TH].
\]
The first is resolved by the blowup at $[0:1:0]$. The base of
the second consists of the four transverse intersections at the
vertices $p_i$, already blown up. On each copy the closures of
the separate fibers $P=1/2$ and $Q=1/2$ are the proper transforms
of
\[
  V(V-T-H)+2TH=0,\qquad T=2H.
\]
We use this conic and line to mark the faces.
They meet at $t=2$, $v^2-3v+4=0$. The conic marks the four
vertex curves and the line marks the four sides. For example at
$p_0,p_2$ the tangent directions of the conic are $v/t=2$ and
$(v-1)/t=-1$, respectively. The other two follow by interchanging
$T,H$. We use these marks before making any homotopy of the
arguments of $P$ and $Q$.

The map to the two pencil parameters is generically two-to-one.
Its double cover gives the crossing charts. Indeed
\[
          (2v-1-t)^2=(1+t)^2+4rt .
\]
With $s=1/r$ and $Y=s(2v-1-t)$ the equation at infinity becomes
\[
             (Y/2)^2=s\bigl(t+(1+t)^2s/4\bigr).
\]
The two factors on the right are local coordinates at $s=t=0$.
The equation is the quotient by simultaneous negation in two
coordinates $\xi,\eta$, with the factors $\xi^2,\eta^2$ and
$Y/2=\xi\eta$. At $t=0$ the two vertex curves lift to
$\eta=\pm\xi/2$. Taking $\eta-\xi/2,\eta+\xi/2$ as coordinates
makes them the two axes and preserves simultaneous negation.
Interchanging $T,H$ gives the other chart. This recovers the
contraction in \cite[(4.1)--(4.2)]{S}.

For instance, at a general point of the first diagonal
$s=t/(v(v-1-t))$ has a simple zero in $t$ and
$\eta/\xi=v-(1+t)/2$ has a finite limit. Its meridian lifts to a
simultaneous half-turn. Thus the angular lattice is
$\Z^2+\Z(1/2,1/2)$. The two meridians span an index-two sublattice.
For the first branch the ordered basis
$(1,0),(-1/2,1/2)$ gives the coordinates
\[
  (\phi,\psi)=(\theta_1+\theta_2,2\theta_2),\qquad
  (u,v')=(\rho_1,(\rho_2-\rho_1)/2).
\]
The second equality is the dual change on the radial variables.
This explains the framing of \cite[(4.5)]{S} directly from the
two pencils.

\section{The marked bundle}\label{sec:pullback}

Let $B_g=\Sigma_g\setminus\operatorname{int}D^2$. On the standard
generators of $\pi_1(B_g)$ the only nontrivial transports of
$\mathcal V_g$ are $a_1\mapsto r$ and $a_2\mapsto\tau$
\cite[\S5, Lemma~5.1]{Stein}. On peripheral loops $x_1,\ldots,x_4$
based at the north pole, with $x_1x_2x_3x_4=1$, the rotation $r$ sends
$x_i$ to $x_{i+1}$ cyclically. The twist $\tau$ conjugates $x_1,x_2$
by $x_1x_2$ and fixes $x_3,x_4$. Put $T_j=r^j\tau r^{-j}$.

\begin{proof}[Proof of the pullback assertion of Theorem~\ref{thm:A}]
Take $0<t_0<1/2$ and order the punctures $0,t_0,1,1+t_0$.
Use positive meridians with access arcs in the upper half-plane
disjoint except at $\infty$, identifying this peripheral system with
$x_1,\ldots,x_4$. Read fiber words from left to right and compose
transports from right to left, traversing the rightmost base loop first.
The counterclockwise half-twist $\sigma_i$ sends adjacent meridians
$(X,Y)$ to $(XYX^{-1},X)$. It follows that
\[
 \delta=\sigma_3\sigma_2\sigma_1=r^{-1},\qquad
 \sigma_i^2=T_{i-1}\quad(1\le i\le3).
\]
Indeed $\delta(x_j)=x_{j-1}$ for $j>1$, and
$\delta(x_1)=(x_1x_2x_3)x_4(x_1x_2x_3)^{-1}=x_4$.
Squaring the half-twist gives conjugation by $XY$. These actions
determine the mapping classes fixing the pole. By Dehn--Nielsen--Baer
an element in the kernel becomes trivial on forgetting the pole.
It therefore pushes the pole along a loop whose conjugation action
is trivial. The loop is null-homotopic since the fiber group is
centerless \cite[Chs.~4, 8]{FM}.

Approach $0$ and $1$ along the real axis. A positive loop about $0$
turns both pairs once. A loop about $1$ turns the middle pair once. For $-1$ go first along
$t=t_0e^{\pi i s}$, $0\le s\le1$, then along the negative real axis.
In the coordinate $y=v-t/2$ the two pairs rotate in disjoint disks
about $0$ and $1$. Thus the semicircle gives $H=\sigma_1\sigma_3$,
with the labels now in the order $2,1,4,3$. A positive circuit of
$-1$ twists the middle pair. Returning along the same path gives
the three monodromies
\begin{equation}\label{eq:mono}
 \beta_0=T_0T_2,\qquad \beta_+=T_1,\qquad
 \beta_-=H^{-1}\sigma_2^2H=T_2^{-1}T_3T_2 .
\end{equation}
For the last equality the braid relation gives
\[
 H^{-1}\sigma_2^2H
 =\sigma_3^{-1}\sigma_2\sigma_1^2\sigma_2^{-1}\sigma_3
 =\sigma_3^{-2}(\delta\sigma_1^2\delta^{-1})\sigma_3^2.
\]

Let $\widehat B_g\to B_g$ correspond to $a_1\mapsto1\in\Z/4$,
all other generators mapping to zero. The Schreier basis contains
$e_j=a_1^ja_2a_1^{-j}$, $0\le j\le3$, with transport $T_j$.
Map the three meridians of $B$, in the order of \eqref{eq:mono}, to
\begin{equation}\label{eq:words}
             e_0e_2,\qquad e_1,\qquad e_2^{-1}e_3e_2 .
\end{equation}
Adjoining $e_2$ recovers a basis of the same free factor by elementary
Nielsen moves. Since $B$ retracts to a bouquet of circles, these words
give a map to $\widehat B_g$. Compose with the projection to obtain $f$.
Trivialize the two bundles on a maximal tree of the graph. Equation
\eqref{eq:mono} supplies isotopies of the attaching maps on the remaining
edges, fixing the pole and respecting the labels. Thus
$\areg\cong f^*\mathcal V_g$ as marked bundles.
\end{proof}

\subsection*{Restoring the fibers}
The fibers over $\pm1$ are connected. By van Kampen, adjoining them
kills the normal closure of their meridians on the pole section.
The two conjugation actions then yield
\[
 [x_2,x_3]=1,\qquad [x_2^{-1}x_1x_2,x_4]=1,
\]
since $H^{-1}$ takes $(x_2,x_3)$ to $(x_2^{-1}x_1x_2,x_4)$.
The loop about zero survives by projection to $\C^*$.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:A}]
Immerse a bouquet representing the projections of \eqref{eq:words}
in $\operatorname{int}B_2$. Use the cyclic order of a planar spine of $B$
at the vertex and arrange transverse crossings elsewhere. At each crossing
attach a tube between disks on either side of one strand and pass the
other strand through it. Run a segment of each loop through a further
tube of its own. By the cyclic order, a regular neighborhood of the
embedded graph is a four-holed sphere.

Pinching each added handle back to its disk recovers the initial
map up to homotopy. Choose the old generators away from these disks.
Both the transport and the covering character factor through the pinch,
since each new handle has trivial transport and character. Thus the
four-holed sphere lifts and carries the required bundle. Extend its inclusion
over $B$ by mapping the four ends into exterior collars.

Each of the last three tubes has a waist circle meeting just its own
edge once. It lifts to a closed dual circle through the chosen lift
of that edge. Hence the complement of the lifted spine is connected.
Indeed the two sides of every edge belong to the same region, and any
two regions can be joined by a path transverse to the edges. The four
boundary loops of the thickened spine, based by disjoint arcs in its
complement, extend to a free basis there since the complement also
meets $\partial\widehat B_g$. Van Kampen gives four relations and three stable
letters, one for each gluing circle after the first. Eliminating the
four complementary boundary generators leaves the group of the spine
as a free factor. Further handles may
be added away from the spine.
\end{proof}

\section{The face identifications}\label{sec:face}

We give the face data first and derive them in \S\ref{sec:mix}.
Write $K$ for the symmetric choice and $S$ for the second.
In $K$ the two within-copy maps pair $V_1$ with $V_0$. In $S$
they pair $H_1^+$ with $H_2^+$ and $V_2^-$ with $V_3^-$.
The other six maps join the copies. We use the cuff convention
of \cite[\S\S5.2--5.6]{Fold}.
After the first seven pairings, two cuffs of each of the two remaining
pairs of pants have been identified. Denote the resulting one-holed
torus by $R$. We now take the disjoint union of the eight source bundles
and likewise of the targets, forgetting the incidences along the corner
cycles and the two seams in the interiors of the copies of $R$.

On a pair of pants $P$, write $\gamma:P\to\mathbb R/2\pi\Z$ for the
phase. The map from copy $i$ to copy $k$ is
\[
 (p,\alpha)\longmapsto(h(p),-s\alpha+\gamma(p)),\qquad
 s=\deg h=\epsilon_i\epsilon_k,\qquad \epsilon_1=1,\quad\epsilon_2=-1 .
\]
The signs refer to the copies, independently of the face labels.
Reverse both base and circle orientations on copy $2$. Then $h$
preserves orientation and, writing $\widehat\alpha=\epsilon_i\alpha$
and $\widehat\alpha'=\epsilon_k\alpha'$, we obtain
\begin{equation}\label{eq:map}
             \widehat\alpha'=-\widehat\alpha+\epsilon_k\gamma(p).
\end{equation}
In the order $0,1,\infty$,
let $j$ record the windings of $\gamma$ about the deleted disks in
the original complex coordinates. Passing to the induced boundary
orientation multiplies $j$ by $-\epsilon_i$. Thus the degrees in
\eqref{eq:map} are $-sj$.

In column $K$ label $M_{1,-}\to M_{2,-}$ by $P_1$ and number
the other six pairs arbitrarily. In column $S$ use the row
order of \S\ref{sec:mix}. The two lists of triples $j$ are
\[
\begin{array}{c|ccccccc}
 &P_1&P_2&P_3&P_4&P_5&P_6&P_7\\ \hline
 K&(1,-2,1)&0&0&0&0&0&0\\
 S&(0,-2,2)&(0,-1,1)&0&(0,1,-1)&(-1,0,1)&(0,1,-1)&0
\end{array}
\]
Here $0$ stands for $(0,0,0)$. We retain the maps $h,\gamma$ themselves,
including the prescribed images of arcs and the lifts of the phases along
them \cite[\S5.2]{Fold}.

Write $R$ as $\mathbb R^2/\Z^2$ with a small disk about the origin
removed and use the circle coordinate $\chi$ extending across the seam.
Write the last map as
\[
      G_j(t,x,\chi)=(-t-j\beta(x),x,\chi),\qquad
      \beta(x+1)=\beta(x)+1 ,
\]
where $\beta$ vanishes near zero. Both examples use $j=1$. On the horizontal and vertical classes
$T,B$ the base map induces $T\mapsto-T'$ and $B\mapsto B'-T'$. The two copies have opposite signs, so $\widehat\chi'=-\widehat\chi$. Write $\psi$ for the angle on the last cuff. In the first gluing
$\chi=\alpha+\psi=\alpha'+\psi'$ and $\psi'=\pi-\psi$, giving
$\alpha'=\alpha+2\psi+\pi$. In the second,
$\chi=\alpha=\alpha'+\psi'$ and $\psi'=-\psi$, giving
$\alpha'=\alpha+\psi$. A map from $R$ to the circle has boundary
degree zero. The coefficients two and one come from the change of frame.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
Let $P_1,\ldots,P_7,R$ be disjoint in $\Sigma_G$ with essential,
possibly parallel, cuffs. The complementary surfaces may be disconnected. On a complementary component $Q$ the phases
extend if and only if the incident degrees sum to zero. Indeed, in the
cohomology sequence of $(Q,\partial Q)$ the connecting map
$H^1(\partial Q;\Z)\to H^2(Q,\partial Q;\Z)$ is summation. Since
$S^1$ is a $K(\Z,1)$, we obtain an extension up to boundary homotopy.
Realize the homotopy on collars and smooth relative to the eight pieces.

The eight pieces have total Euler characteristic $-8$ and no $Q$ is a disk. Hence
\begin{equation}\label{eq:genus}
             2G-10=\sum_Q(-\chi(Q))\ge0 .
\end{equation}
Equality requires annuli pairing opposite degrees. In row $K$ only one cuff has absolute degree two. Thus $G\ge6$.
Attach a four-holed sphere to the three cuffs of $P_1$ and one cuff of
$P_2$. Use six annuli to join successive terms of
$P_2,P_3,P_4,P_5,P_6,P_7,R$. Pair the remaining six cuffs by three
annuli. The degrees sum to zero on each complementary piece, and
\eqref{eq:genus} gives $G=6$.

In row $S$ join the two cuffs of absolute degree two on $P_1$
by an annulus. Join $P_2,P_4,P_5,P_6$ cyclically, each time pairing
$+1$ with $-1$. Join the cuffs of $P_3$ to the remaining cuffs of
$P_1,P_2,P_4$ and those of $P_7$ to $P_5,P_6,R$. These eleven annuli
give $G=5$. All attachments reverse boundary orientations. Both
surfaces are connected and an innermost inessential cuff would bound
a disk component. In the $n$-coordinates of \eqref{eq:Kactual}
all seven phases are constant, so the second pattern gives genus five
in those coordinates.

The multisection $F_{g,p}\subset\Sigma_g\times S^2$ of \cite{Cyclic}
has genus $1+p(g-1)$. For degrees two and three a common genus is
therefore $1$ modulo six. By \eqref{eq:genus} it is at least seven.
Add handles in a complementary component to reach seven, and identify
the surface with $F_{4,2}$. Let $\Gamma$ be the extended phase, chosen
to vanish at a basepoint off the eight pieces. The normal circle
gluing of \cite[\S\S2, 4]{APY} takes the form
\[
       \Phi(p,a)=(f(p),-a+\Gamma(p)),\qquad f:F_{4,2}\to F_{3,3}.
\]
Fix any based orientation-preserving diffeomorphism $f$. For each
source embedding $\iota$ mark its target by $f\iota h^{-1}$, using
the base map of $G_1$ for $h$ on $R$. In these markings $\Phi$ restricts to \eqref{eq:map} and to
$\widehat\chi'=-\widehat\chi$ over the last base map. Undoing the
sign changes recovers all eight maps.

One may also prescribe a phase $\Gamma_0$ in adapted frames. Put $\Delta=\Gamma_0-\Gamma$.
In the coordinates $a'=a+2\Delta$, $b'=b-3\Delta\circ f^{-1}$, the
relation $b=-a+\Gamma_0$ becomes $b'=-a'+\Gamma$. An adapted framing has push-offs with zero meridional component in homology.
Both new framings are adapted since the two meridians have orders
two and three in the homology of the respective exteriors \cite[Lemma~3.6]{Cyclic}.

Finally, suppose a map from two adjacent faces to $\Sigma_G\times S^1$
were $\pi_1$-injective on both, as the essential subsurface inclusions
are. Noncommuting elements stay noncommuting under projection to
$\pi_1(\Sigma_G)$ since the circle factor is abelian. Each central
fiber therefore projects trivially, by cyclicity of centralizers of
nonidentity elements in a surface group of genus $G\ge2$. Yet the two
fibers span a subgroup of index one or two on the common incompressible
torus \cite[\S2.1]{K}. This subgroup cannot inject into the circle factor.
\end{proof}

These normal sums are aspherical \cite[Proposition~2.9]{APY}, which excludes
both simply connected manifolds $M_{\rm e}$ and $M_{\rm o}$.

If the complement has $c$ components of total genus $h$, counting the
$22$ cuffs gives $G=16-c+h$. For planar complements the largest $c$
is ten for $K$ and eleven for $S$, both attained above. Joining two
components by a tube preserves the degree condition and reduces $c$
by one. A connected complement therefore requires $G\ge15$, or
$G\ge19$ for degrees two and three. Both bounds are attained.

\subsection*{Cutting the last torus}
Cutting $G_0$ at $t=1/2$ gives an eighth pair of pants
$P_8$. In the frames of \cite[\S7.2]{Fold} its triples in the two
examples are $(-1,2,-1)$ and $(0,1,-1)$, respectively.

In row $K$ every cuff of $P_1$ and $P_8$ has nonzero degree.
In genus five annuli could only join these two pants to each other,
disconnecting the surface. Pair their opposite degrees by three
annuli, and assemble $P_2,\ldots,P_7$ by the nine edges of a triangular
prism. Replace one annulus from each component by a single four-holed
sphere. This gives genus six. In row $S$ insert $P_8$ in the directed
cycle of unit degrees and use its zero cuff in place of the cuff of $R$.
This gives genus five.

\section{Pencils on the two summands}\label{sec:mix}

Write $Z$ for the blowup of \S\ref{sec:bisec}. In the coordinates
$[T:V:H]$ the four vertices in order are
\[
  [0:0:1],\quad [1:1:0],\quad [0:1:1],\quad [1:0:0].
\]
Write $H$ for a line class and $O$ for the exceptional curve over
the intersection $[0:1:0]$ of the diagonals. The divisor $D$ comprises the four sides, the four $V_i$
and the two diagonals. Its class is $6H-2\sum V_i-2O$. We use the
following names for the trivalent components, in the notation of
\cite[\S3]{Fold}.
\[
\begin{array}{c|cccccccc}
 &E_+&E_-&F_+&F_-&L_+&L_-&M_+&M_-\\ \hline
 &V_0&V_2&V_3&V_1&v=0&v=1&v=t&v=1+t
\end{array}
\]

\begin{main}\label{thm:D}
For the eight pairs obtained by cutting $G_0$, there are pencils on
the two copies of $Z$ pairing a cyclic bisection with a cyclic trisection
at every face. With these pairings fixed, the least total number of base points
on $D$ is zero in column $K$ and one in column $S$. The pairings
extend to smooth gluings retaining the corner tori, equivariantly
under exchange of copies in the first case. In the second, fix the cuff and marked disk germs and the action
$T\mapsto-T'$, $B\mapsto B'-T'$ on the homology of the joined
base. The relative face maps with these data, including the
folded map, can be realized by successive
surgeries on cyclic bisections and trisections away from the marked
disks, up to isotopy fixed on their collars and the cuff collars.
Formula~\eqref{eq:kappa} gives the meridian correction for the
prescribed maps. One choice gives $[s_0]=0$ and meridian $s_0+\ell$.
\end{main}

Cyclicity refers to the map on each proper transform. We allow
ramification index three. No face map is required to intertwine the
projections of the pencils.

\begin{proof}[Proof of Theorem~\ref{thm:D}]
Use $L=hH-\sum m_iV_i-O$. Degrees on the last four columns above are
$h-m_i-m_j$ for $ij=03,23,01,21$, respectively. For the two diagonals
subtract one more, using $02,13$. The entries below give intersection
degrees, before subtracting base points.
\[
\begin{array}{c|cc|cccc|cc|cc}
 &h&(m_0,m_1,m_2,m_3)&L_+&L_-&M_+&M_-&
 \Delta_0&\Delta_\infty&L^2&g\\ \hline
 Z_1 &7&(2,3,2,2)&3&3&2&2&2&1&27&9\\
 Z_2^K&8&(3,2,3,3)&2&2&3&3&1&2&32&11\\
 Z_2^S&8&(3,2,3,2)&3&3&3&3&1&3&37&13
\end{array}
\]
On $Z_2^S$ prescribe one simple base point $b$ on $L_+$ away from
the nodes and the marked point. Its degree drops to two. Reading the pairs in
the table below gives degrees two and three at every pairing.

Prescribe a general vector of two section values at every node of $D$,
using the same vector on both branches. On a trivalent component,
divide out the values of a linear form vanishing at $b$ if this is
the special component. Write $d=2$ or $3$ for the remaining degree.
At the three nodes $x_i$ the two rows of the value matrix span a
general projective line in $\PP^2$. Intersect it with the curve
\[
 [l]\longmapsto [l(x_1)^d:l(x_2)^d:l(x_3)^d].
\]
After scaling the three evaluations this is $[s^d:t^d:(s+t)^d]$,
nondegenerate by the mixed term. A general line meets the curve in at
least two distinct smooth points, avoiding the images of forms
vanishing at any $x_i$ or at $b$. The two corresponding powers have
no common zero. An invertible linear combination interpolates the
two rows with quotient equivalent to $z\mapsto z^d$. Restore the
common factor at $b$.

On the degree-one diagonal interpolate the two end vectors linearly.
This fixes the value at its intersection with $O$. Choose the value
on the other diagonal at $O$ independently, avoiding proportionality,
and use the preceding construction at its three points. Interpolate
linearly on $O$. The data on each component of degree at least two
vary freely. Thus the finitely many open conditions can be met at once.
Since the values agree at the nodes we obtain two sections on $W=D\cup O$.

For $R=L-D-O$ the three residual classes in table order are
\[
       H-V_1,\qquad 2H-V_0-V_2-V_3,\qquad 2H-V_0-V_2 .
\]
These are pullbacks of the free systems of lines through a point and
conics through three noncollinear points or two points. The point
conditions are independent, so $H^1(Z,R)=0$. The restriction sequence
therefore gives lifts $s_0,s_1$. Let $f$ cut out $W$ and vary the lifts as
\[
             (s_0+fr_0,\ s_1+fr_1),\qquad r_0,r_1\in H^0(Z,R).
\]
Off $W$ the parameter differential surjects onto the two value
fibers. The common-zero incidence is smooth of codimension two.
Its restriction to either marked curve of \eqref{eq:pencils} still has
codimension two, hence misses a general parameter after projection.
For a fixed nonzero linear combination the zero incidence is smooth
of codimension one. Generic smoothness gives transverse base points
and smoothness off $W$ over the finitely many node and branch values.

At $b$ the tangential derivative vector is nonzero and the normal
one varies freely. We can take these two vectors independent. The same
freedom makes the pencil submersive at the ramification points. At a
node both restrictions are unramified. After resolving the $L^2$ simple
base points, each exceptional curve maps isomorphically to the base.
The section $O$ forces the finite map in the Stein factorization to
have degree one. Thus the fibers are connected. Adjunction gives the
genera $1+(L^2+K_Z\cdot L)/2$ in the table.

\smallskip
\noindent\emph{Necessity of a base point.}
Remove any fixed components and suppose both pencils in the second
gluing have no base point on $D$. Let $a_i,n_i$ denote the degrees
on $V_i$ on the two copies and $h,h'$ their line degrees. Write $s_j$
for the sum in row $j$ of column $S$, using the cut $G_0$ as row
eight. In particular,
\[
\begin{aligned}
 s_1&=a_1+h'-n_0-n_3,& s_2&=a_2+h'-n_2-n_1,\\
 s_3&=a_3+h'-n_0-n_1,& s_4&=h-a_2-a_3+n_1,\\
 s_5&=2h-2a_0-a_3-a_1,& s_8&=a_0+h'-n_2-n_3 .
\end{aligned}
\]
Eliminating the line degrees gives
\[
  s_1-2s_2-s_3-2s_4+s_5+2s_8=n_1-3n_3.
\]
The multiplicities at $O$ play no role. The left side is $-5$ since
each $s_j=5$. This is impossible, since $n_1-3n_3\in\{-7,-6,-4,-3\}$.

\smallskip
\noindent\emph{The plumbing neighborhood.}
At a node the normal circle of one branch is a cuff of the other.
Along a diagonal the two ends are joined by the normal bundle of
degree $-2$. In either case we keep both slopes.

At $b$ take the total inverse image of the plumbing neighborhood.
In the blowup chart $z=u\zeta$ with $L_+=\{z=0\}$ downstairs, the old
normal angle is $\arg u+\arg\zeta$. A turn of $u$ at fixed normal angle
gives minus one turn of $\zeta$. The exceptional solid torus caps the
extra cuff with precisely this slope. Removing the proper transform
alone would change the exterior. Take the neighborhood small enough
to miss the other base points. The remaining $27+32=59$ or $27+36=63$ exceptional spheres lie
over disjoint balls in the original interiors. Their disjoint
normal disk bundles can be blown down relative to the boundary.

\subsection*{The corner cycles}
Use
$A,B,C,D,E,F,G,H$ locally for the eight columns of the first table
of \S\ref{sec:mix}, and write $2$ for $\infty$ in a cuff subscript.
In cuff order $0,1,2$ the neighbors are
\[
\begin{array}{c|cccccccc}
 &A&B&C&D&E&F&G&H\\\hline
 &EBG&HAF&FDE&GCH&CHA&BGC&AFD&DEB
\end{array}
\]

\subsection*{Normal coordinates from the ruling}
At $V_0$ take $p=t$ and use $s=v/t$, $w=s/(s-1)$ on the exceptional curve. At $H_0$ use
$w=t$ along the component. Transport the charts cyclically by
$(t,v)\mapsto(-1/t,(v-1)/t)$. In particular the original $t$
is $p$ at the even vertices and $-1/p$ at the odd ones. On the
horizontal curves it is respectively $w$ and $-1/w$ before any
rotation of the base coordinate. Near the three ends of a vertex use
\[
 z_0=\frac{2w}{2-w},\qquad z_1=\frac{2(w-1)}{w+1},
 \qquad z_\infty=\frac2{2w-1}.
\]
At a horizontal component use $w,z_1,1/w$. In a product chart
write $p$ for the normal variable and $z$ for the cuff variable.
A compatible choice of plumbing coordinates, from the first
branch to the second, is
\[
\begin{array}{c|cccc}
 &V_\infty,H_0&V_0,H_\infty&V_1,V_1&H_1,H_1\\ \hline
 (p',z')&(z,p)&(pz,-p)&(p,p^2/z)&(-z,-p).
\end{array}
\]
Here the subscripts denote cuffs only. To see the framing, first
exchange the two transverse coordinates at an ordinary double
point. At the diagonal use $p=\xi\eta$, $z=\eta^2$,
$z'=\xi^2$ in the quotient chart of \S\ref{sec:bisec}. Thus the
cuff lift at a vertex on the diagonal is the diagonal meridian
less the vertex meridian. Directly in the ruling use
$z=t(1-v+t/2)/(v-t/2)$. Its restriction at $V_0$ is
$1/(s-1/2)=z_1(w)$. Two cyclic changes send $v$ to $1+t-v$
and $z$ to $t^2/z$, as required. At a horizontal component subtract its
own meridian from the adjacent meridian at cuff $\infty$. These
choices give a section over each pair of pants. Indeed the sum
of the adjacent meridians in the boundary plumbing is the fiber,
since the component has square $-1$. Subtracting it once makes
the obstruction to extending the three sections zero. In the
second column of the table this choice replaces the ordinary
normal coordinate at the horizontal end by $pz$. The constant
minus signs fix origins and can be chosen on the individual
collars. Taking arguments gives the following linear parts in
$(\alpha,\psi)$, in agreement with \cite[\S5.3]{Fold}.
\[
 W=\begin{pmatrix}1&1\\1&0\end{pmatrix},\quad
 S=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 D_*=\begin{pmatrix}1&0\\2&-1\end{pmatrix}.
\]
Use $W$ on $AE,BH,CF,DG$, $D_*$ on $AB,CD$, and $S$ on
$AG,BF,CE,DH,EH,FG$, in the directions written. The translations
in units of $\pi$ are $01$ on $CF,DG$ and $11$ on $AG,BF,EH$,
zero elsewhere. In the second construction choose zero translations for the
plumbings as in \cite[\S5.6]{Fold}. Indeed, each cuff lies on
just one plumbing edge. Choose an origin at one end and take
its image as origin at the other. Constant rotations on disjoint
cuffs extend over collars by a cutoff. We prescribe the second
set of face maps in these frames. The two columns
$(1,0)^t$ and $D_*(1,0)^t$ have determinant two. It is the plumbing
through a $(-2)$-curve that produces this index.

An entry $iX,jY$ means that $X$ in copy $i$ maps to $Y$ in copy
$j$. The next column lists the target cuffs in source order. On the
left we include the translation triples divided by $\pi$. On the right
these vanish.
\[
\begin{array}{cc@{\quad}cc|cc}
 \multicolumn{4}{c|}{K}&\multicolumn{2}{c}{S}\\
 \text{faces}&\text{cuffs}&c/\pi&b/\pi&\text{faces}&\text{cuffs}\\ \hline
 1D,1A&201&101&000&1D,2E&210\\
 2D,2A&201&101&000&1B,2H&012\\
 1F,2E&012&000&000&1C,2G&012\\
 2F,1E&012&000&000&1F,2D&102\\
 1B,2B&102&111&111&1E,1G&120\\
 1C,2C&102&111&111&1H,2A&102\\
 1H,2H&210&111&010&2B,2C&120\\
 1G,2G&210&110&111&1A,2F&210
\end{array}
\]
Number the rows $1,\ldots,8$ as printed here. The nonzero triple
of windings on the first seven rows at left belongs to row 7. On the right the
order is $P_1,\ldots,P_8$. We derive the entries below.

For $G_0$ the symbol
$iXj$ means cuff $j$ of $X$ in copy $i$. At each step apply the face
map, then pass to the neighboring face. For a cuff of winding $j$
the linear part of the first map is
$\left(\begin{smallmatrix}-s&j\\0&s\end{smallmatrix}\right)$.
Use the indicated translations $(c,b)$ in the first column
and zero in the second. The two lists of orbits, up to reversal, are
\[
\begin{array}{l@{\qquad}l}
 1A0\ 1C1\ 2F2 & 1B2\ 2B0\ 2D1\\
 1A1\ 1H0\ 2B0 & 1C2\ 2D0\ 1G1\\
 1B0\ 2A1\ 2H0 & 1D0\ 2A0\ 1E1\\
 1C0\ 2D1\ 2E2 & 1D2\ 2C2\ 2A1\\
 1A2\ 1G2\ 2A2\ 2G2 &1A0\ 2C0\ 2F0\ 1G0\\
 1B2\ 2F0\ 1C2\ 2E0 &1A1\ 2G1\ 1D1\ 2H1\\
 1E1\ 2G1\ 1F1\ 2H1 &1B0\ 2D2\ 1C0\ 2A2
\end{array}
\]
Use exact inverse affine maps on reverse traversals. Multiplication
on columns without intermediate reduction gives identity linear parts. In the
first column the translation vectors divided by $2\pi$ are
$(-1,2),(-1,-1),(0,0),(0,0),(-2,-2),(0,-1),(-1,0)$.
All translations on the right vanish. Every return is therefore the
identity on the torus. In each column the fifth cycle comes from cutting
$G_0$. The map on the reassembled face is row 0. In column $S$ denote the genuine cycles, in the order
printed, by $C_5,C_6,C_2,C_3,C_1,C_4$.

\subsection*{The fold of a bisection}
We now construct the maps. We specify the folds, the frames on the
blocks and the conditions on the identifications. The tables above
serve to check the answer. We carry out the construction on the resolved pencils in
the coordinates of $Z$ off the exceptional curves. The degrees
alone would give no prescription for gluing the faces.

Complete the base of the last face to a torus. Take the two-strand
braid of \cite[Proposition~2.1]{Cyclic} over the $x$-circle with
the primitive class of sign $-1$. In the circle $z=e^{2\pi it}$ it is
\[
             z^2=a(x),\qquad a(x)=e^{-2\pi i\beta(x)} .
\]
The reflection fixing two given antipodes is unique. Here it is
$z\mapsto a(x)\bar z$. Take $\beta$ nondecreasing, zero near zero,
with $\beta(x+1)=\beta(x)+1$. The reflection preserves a small disk
about $(0,0)$. Delete its interior and keep the normal circle
coordinate $\chi$ fixed. This gives
\begin{equation}\label{eq:reflection}
 (t,x,\chi)\longmapsto(-t-\beta(x),x,\chi).
\end{equation}
It is important to specify the primitive class. Connectedness of
the braid alone would allow every odd winding. On the completed
torus the fixed oval has class $-T+2B$. The action on $T,B$ is the one in \cite[(3.2)]{S}.

\subsection*{The symmetric construction}
Choose $G$ for the fold in each copy, joining its ends $0,\infty$
without rotation in the cylindrical coordinate. Require interchange
of the two copies to preserve the gluing. We use four triangular and
two quadrangular corner cycles and, on the other faces, M\"obius
maps for $s=1$ and anti-M\"obius maps for $s=-1$. Take constant
normal phases in the frames defined below and
invert the normal radius. We show that these conditions and the
requirement that each pair have degrees two and three determine
pairings and the constant phases once the frames and fold
profiles have been fixed.

First $G$ meets $D$ and $A$ at its ends, so $D0$ goes to $A2$
in each copy. The matching descends under interchange of copies
to an involution on $B,C,H,E,F$. In copy 1 the degrees are
$2,2,2,3,3$ and in copy 2 they are complementary. Two letters of
different degrees in copy 1 pair within a copy, and two of equal
degrees pair across copies. Each fixed letter has four involutive
cuff permutations. A transposition has six choices, with the inverse
word in the other direction.

Here are details of the enumeration. There are two words for $D$.
This gives
$2(4^5+10\cdot6\cdot4^3+15\cdot6^2\cdot4)=14048$ cases.
Omit the two ends of $G$ and the two cuffs used to join them in
each copy. For each remaining cuff $v$ let $f(v)$ be its paired
cuff and $p(v)$ its plumbing neighbor. Starting with the least
unused $v$, erase $v,f(v)$, replace $v$ by $p(f(v))$, and count
the steps until the starting cuff returns. Repeat to exhaustion.
The accompanying file \texttt{Check\_Braided\_Gluings.py} performs
this enumeration and checks both columns of the corner table.
It also verifies the six sector lists of \cite[(4.8)]{S} and
the coefficients of \eqref{eq:kappa}.

The choices with counts $3,3,3,3,4,4$ in some order are listed below.
An entry $XYabc$ specifies the word $abc$ from $X$ to $Y$.
Put $U_k=\left(\begin{smallmatrix}1&k\\0&1\end{smallmatrix}\right)$.
The last column exhibits one failed return in each discarded case.
\[
\begin{array}{c|l|c}
 D\to A&\text{other pairs}&\text{start and return}\\ \hline
201&BB102\quad CC102\quad HH210\quad EF012&\\
201&BB102\quad CC102\quad HH210\quad EF102&1C2,\ U_2\\
201&BB102\quad CE102\quad HH210\quad FF102&1A0,\ U_1^t\\
201&BH021\quad CC021\quad EE210\quad FF021&1A0,\ U_1^t\\
210&BB102\quad CH120\quad EE210\quad FF102&1B2,\ U_2
\end{array}
\]
Use the raw angles $(\arg p,\arg z_i)$ above. We specify the
normal frame $n$ as follows. On $A,\ldots,F$ the normal angles
of $p,n$ agree. On $G,H$ we must also specify a function
$\kappa_K$ with cuff values $1,-z_1,-w$ at $0,1,\infty$.
The sum of the three degrees is zero, which gives existence
but leaves the winding between cuffs undetermined.

Here is a choice directly in the coordinate of the punctured
line. Start with $1-w$. On disjoint disks about $0,1,\infty$
the ratios of the required functions to $1-w$ are
\[
       R_0=\frac1{1-w},\qquad R_1=\frac2{1+w},\qquad
       R_\infty=\frac{w}{w-1}.
\]
Each extends with value one at its center. Take its logarithm
vanishing there, and choose a cutoff $\xi_i$ supported in the
disk and equal to one near the center. Set
\begin{equation}\label{eq:relativeframe}
      \kappa_K(w)=(1-w)
          \exp\left(\sum_{i=0,1,\infty}\xi_i(w)\log R_i(w)\right).
\end{equation}
This fixes the relative class. Interpolating the cutoffs gives
a homotopy fixed on smaller cuff collars. We compare this
choice with \cite[Appendix~A]{K} in \S\ref{sec:comparison}.

Choose $\nu$ odd, nonincreasing and zero near the middle
circle. We specify the radii to make the normal formulas on
overlaps unambiguous. For $L$ large put $E_0=e^{-L}$. Smooth
$x\mapsto\max(0,x)$ to a function $\rho$ equal to zero for
$x\le0$ and to $x$ for $x$ large. Write
\[
 P_i(w)=\tfrac14\big(\rho(-\log|z_1(w)|)-\rho(-\log|z_i(w)|)\big).
\]
Take $p=e^{-L/2-P_i(w)}n$ with $i=0$ on $A,B,C$ and $i=\infty$
on $D$. On $E,F$ put $p=E_0 n$. These choices are convenient
for comparing collars with \cite[(5.4)]{K}. For instance at
$D0,A2$ both $P_i$ vanish, giving the factor $E_0$ on passing
from one radial coordinate to the other.
None of the four failed returns traverses $H$. The windings are zero
away from $G,H$. At cuff 1 of $G$ the winding is two by
\eqref{eq:reflection} and the change of normal frame. Thus the table
can be checked with $W,S,D_*$ and the face matrix above. For example
the second row runs through $1C2,2E0,1G1,2F1$.

We include the phase calculation, since a change of origins on the
cuffs can obscure the signs of the gluing. In units of $\pi$ write
$d_i,f_i,b,c,h,g$ for the normal constants on $D_i\to A_i$,
$F_i\to E_{3-i}$, $B,C,H$ and the last fold, respectively. Take the
last constant in the invariant normal frame. On $D$ put $z=z_0(w)$. The raw coordinates on $G$ before and after
crossing $D$ are
\[
 (pz,-1/p),\qquad (-z,E_0e^{\pi i d_i}/p).
\]
Hence the absence of rotation gives $d_i=1$ modulo two.
In the order $AE,BH,CF,DG$, then $AG,BF,CE,DH,EH,FG$, then $AB,CD$, the raw
plumbing translations are
\[
            01,\ 01,\ 01,\ 01,\ 00,\ 00,\ 00,\ 00,\ 11,\ 11,\ 00,\ 00 .
\]
The base translations on $D,F,B,C,H$ are $101,000,111,111,111$.
The normal constants in the raw frame are unchanged except on $H$,
where they are $(h,h+1,h+1)$ with windings $(1,-2,1)$.
At cuff 1 of $G$ the translation is $(g+1,1)$.
Indeed on $H$ the raw base is $we^{-i\nu}$ and
$p=E_0n\kappa_K(1/w)e^{-i\nu/2}$, while on $G$ we have
$p=E_0^3n/\kappa_K(w)$. Here $\kappa_K$ equals $1,-z_1,-w$ at
$0,1,\infty$ and $\nu(\log|w|)$ has end values $\pi/2,-\pi/2$.
Substitution gives the indicated constants.

In the order of the six actual cycles in column $K$ the return
translations, modulo two, are
\[
\begin{array}{ll}
 (-c-d_1,2c+f_2+1), & (-b-d_1,-2b+h),\\
 (b-d_2,2d_2-h), & (c-d_2,2d_2-f_1+1),\\
 (b-c,-f_1-f_2), & (-f_1-f_2,-2f_1+g-h).
\end{array}
\]
Setting them equal to zero gives $b=c=f_1=f_2=1$ and $g=h=0$.
Since three points determine a M\"obius map, we obtain on the
entire marked pairs of pants
\begin{equation}\label{eq:Kactual}
\begin{array}{c|cc}
 &n'&w'\\ \hline
 D\to A&-1/n&1-1/w\\
 F\to E&-1/\bar n&\bar w\\
 B\to B,\ C\to C&-1/\bar n&1-\bar w\\
 H\to H&1/\bar n&1/\bar w .
\end{array}
\end{equation}
The changes of the lifted normal phase along real arcs vanish in
these frames. To compare with the earlier cuff table add the following
pairs to the raw angles, in units of $\pi$ on each copy. In each entry
the order is $0,1,\infty$.
\[
\begin{array}{c|cccc}
 & A&B&C&D\\ \hline
 &(11,11,10)&(11,11,10)&(01,01,00)&(11,01,10)\\
 & E&F&G&H\\ \hline
 &(00,00,00)&(10,10,10)&(10,10,01)&(01,00,00)
\end{array}
\]
Indeed a translation $c$ for a linear part $M$ becomes
$c+\delta_{\rm target}-M\delta_{\rm source}$.

On $G$ write $w=e^{Lt+2\pi ix}$, using $t$ here for the
logarithmic radial variable divided by $L$. The period is
$(n,t,x)\sim(-n,t-1,x)$. Choose $a_0$ constant near half-integers
and satisfying $a_0(t+1/2)=a_0(t)+1/2$. Then $u=n e^{\pi i a_0(t)}$
is invariant under the period. Apply \eqref{eq:reflection}
to the base and set $u'=1/\bar u$. For $b=-t-\beta(x)$ and every
integer $j$ for which both representatives are retained we get
\begin{equation}\label{eq:fullfold}
 w'=e^{L(b+j)+2\pi i x},\qquad
 n'=\frac{(-1)^j}{\bar n}
       \exp\{-\pi i(a_0(b)-a_0(t))\}.
\end{equation}
In particular the seam at $t=1/2$ goes to $1/2-\beta(x)$
modulo one. We take $a_0(0)=0$ and $\beta=0$ near zero. For the comparison
we use the profiles and widths of \cite[Appendix~A]{K}. Only the cut map
$G_0$ has the extra quadrangle in the table.

\subsection*{The second construction}
Choose $1A$ and $2F$ for the two faces to be folded. Use linear
origins as in column $S$. Require each corner to make one turn in
strictly convex sectors. We impose one further condition, suggested
by the four sections in Theorem~\ref{thm:A}. Require the following
two maps to the circle, up to homotopy on their respective blocks,
to agree across the identifications. Write $\theta$ for argument
divided by $2\pi$, with values in $\cir$.

Put
\begin{equation}\label{eq:witness}
 f_1=\theta\left(\frac{(v-1)(v-t)}{v(v-1-t)}\right),
 \qquad f_2=\theta(1/t).
\end{equation}
These are the arguments of $P$ and $Q$ of \eqref{eq:pencils}.
The first map comes from the marked fiber of
\eqref{eq:normalize}. Give the sections $q,y$ weight one and $p,z$
weight minus one. These weights are forced up to simultaneous sign
among primitive integral weights whose sums vanish on each pair
coalescing at either end of the ruling. Indeed, in the order
$0,t,1,1+t$ the first two and last two weights add to zero at one
end, the first and third and the second and fourth at the other.
Normalize the function with this divisor to have
value one at the pole. For $t\ne\pm1$ the calculation is
\[
 R(x)=\frac{(x-1)(x-t^2)}{x},\qquad
 \frac{R(x)}{R(-t)}
     =\frac{(v-1)(v-t)}{v(v-1-t)} .
\]
Here $R$ denotes the unnormalized function. The right side extends
over both collision fibers in the $v$-chart. The second map is the
negative primitive character of the base. Thus the two characters
can be written down before pairing any of the faces.

Their orders along the
components, obtained by taking the proper transforms, are
\[
\begin{array}{c|rrrr|rrrr|rr}
 &V_0&V_1&V_2&V_3&H_0&H_1&H_2&H_3&\Delta_0&\Delta_\infty\\\hline
 f_1&0&0&0&0&1&-1&1&-1&0&0\\
 f_2&-1&1&-1&1&0&0&0&0&-1&1
\end{array}
\]
These are the characters of \cite[(6.8)]{S}. On a face write $m$
for the period on its normal circle and $l_i$ for the period on a
lift of cuff $i$ at fixed normal angle. The neighbor matrices give
the $l_i$. Matching periods requires
\begin{equation}\label{eq:periods}
             m=-s m',\qquad l_i=s l'_{\sigma(i)}+j_i m'.
\end{equation}
On $1A,2F$ the triples are $(-1,0,1)$, with $m=0$. The seam
reverses the base circle, so it must join $0$ to $\infty$. This pairs
$1E$ with $1G$ and $2B$ with $2C$ at the corresponding corners.

On the remaining faces with $m=0$ we must match $1B,1C,2E$
to $1D,2G,2H$ by degree. Each triple consists of $0,\pm1$, with
zero at cuff 1. Equation~\eqref{eq:periods} fixes every cuff image
once the two faces are chosen. Pairing $1C$ with $1D$ or $2E$ with
$2H$ gives a one-sector cycle. Pairing $1B$ with $2G$ gives a
two-sector cycle through $1A1$ and $2G1$. Both are impossible since
each sector has angle less than $\pi$. This leaves the first three
rows of column $S$ or the three pairs
\[
           (1B,1D),\qquad(1C,2H),\qquad(2E,2G).
\]

Here is a useful observation about the remaining crossings.
At a corner take a common angular frame and let $L_i$ carry it to
the frame just before crossing $i$. If $e=(1,0)^t$, the normals to
the sector rays are $n_i=\epsilon_i L_i^{-1}e$, where $\epsilon_i$
is the sign of the copy there \cite[(4.8)]{S}. The common period
covector takes value $\epsilon_i m_i$ on $n_i$. Start just after
a crossing with $m\ne0$, and follow the plumbing, passing through
the determined zero rows, to the next nonzero face. Call this a path.
We omit the cuffs used to form the seams. The ends of every path
have the same value of $\epsilon m$. Indeed the neighbors at cuff 1
have equal signed periods, and at the other two cuffs the signed
period is $\epsilon l_i$ on the adjacent zero face. This is preserved
across a zero row by \eqref{eq:periods}.

A gluing reverses $\epsilon m$ by the first equation of
\eqref{eq:periods}. The nonzero values therefore alternate in sign.
A nonzero linear functional on the rays of a complete fan in the
plane changes sign exactly twice in one turn, ignoring its zeros.
The same holds for the normals. Hence each cycle meeting a nonzero
face uses exactly two paths.

For the alternative triple of pairs, the paths at $1E$ end at
$2D$ and $1H$, whereas both paths at $1G$ end at $1F$. This would
give two different partners for $1F$. Thus the first three rows
are forced. We give the paths for these rows, with the intervening
zero crossings suppressed.
\[
\begin{array}{c|llll}
 \text{one step}&1E1,1H1&1F1,1G1&2A1,2B1&2C1,2D1\\
 \text{two steps}&1E0,2D0&1F0,2B0&1F2,2A2&1G2,2A0\\
                 &1H0,2C2&1H2,2D2&&
\end{array}
\]
The two ends opposite $1E$ are $1H,2D$, and those opposite $1G$
are $1F,2A$. Pairing $1H$ with $1F$ would close two one-step
paths, giving a digon. Thus $1H$ pairs with $2A$ and $2D$ with $1F$.
Each pair of paths between the same two rows must close up.
Reading the endpoints gives $102,120,102,120$ on rows 4 through 7.

The windings in the table solve the return equations, as
verified above. We need only existence here. For uniqueness on
the uncut faces see \cite[Lemma~6.1 and Proposition~6.2]{Fold}.
For the cut row in column $S$ the
changes at the two seams from cuff 0 to cuff $\infty$ are
$(\alpha,-\psi)$ and $(\alpha-\psi,-\psi)$.
Use $\chi=\alpha$ on the first and $\chi=\alpha+\delta$ on the
second, where the cuff values of $\delta$ are $-\psi,\psi,0$.
These extend since the sum of the degrees is zero.
Place the seam at $t=1/2$ with $2\pi x=\psi_0=-\psi_\infty$ and use
$\psi'=-\psi$ on the remaining cuff. Reflection $G_0$ gives the
cut row $(0,1,-1)$. The bisection gives $G_1$ in these same frames.

\subsection*{Choosing the extensions}
First we choose extensions giving $\kappa=0$. Take round pants
with the holes centered at three equally spaced points on an equator.
Realize the required permutation by a symmetry of the triangle and
choose the sign in the transverse direction to give degree $s$.
Correct the constant boundary rotations by interpolation on collars.
Use the disks at the marks of \eqref{eq:pencils}. With transverse
coordinate $u$, normal angle $\alpha$ and complex disk coordinate $z$,
take $(u,\alpha,z)\mapsto(-u,-s\alpha,z_s)$ there, where $z_1=z$
and $z_{-1}=\bar z$. The prescribed disk maps are obtained by isotopy
in the interior. Prescribe $\gamma=j_i\psi$ on each
cuff and zero at the marked disk.

Join the four boundary components by three disjoint arcs forming
a tree. Interpolate between the endpoint arguments on each arc,
taking the lifts at its ends in $[0,2\pi)$. The cut surface is a
disk. Its boundary map lifts since the arc contributions cancel and
$\sum j_i=0$. Extend the lift over the disk, using product collars
along the cuts, and smooth relative to these collars. Use the same
procedure for $\delta$, taking it zero near the mark. Area adjustment relative to the cuffs
and marks is given in Lemma~\ref{lem:twomarked}.

Homotope $f_1,f_2$ on the truncated blocks so that at every
corner they are the linear maps $(m\alpha+l_i\psi)/(2\pi)$.
Indeed the difference on a corner torus lifts to a real function,
which we cut off in a product neighborhood. The two expressions at
the same corner agree since the plumbing maps are linear. On both
folded bases use the function
\[
        h(t,x)=-x+\eta(t,x)x\pmod1,
\]
where $\eta$ is a radial cutoff equal to one at the deleted disk and
supported in a slightly larger disk where $\beta(x)=0$. In the second
term use the local real lift of $x$. This function is invariant under
\eqref{eq:reflection}, equals $-x$ at the seam and vanishes at the
remaining boundary. On each unjoined pair of pants it has the same
periods as $f_i$ and agrees with it on all the cuffs. The difference
has a real lift, equal to an integer on each cuff collar. Extend this
lift to the block, keeping it constant on smaller corner charts,
and add it to $f_i$ modulo one. This realizes $h$ on both faces
while retaining the linear corner maps.

On each of the first seven source faces take a real lift of
$f_{\rm target}\circ g-f_{\rm source}$ for the map $g$ just constructed.
It exists by \eqref{eq:periods}, since the fiber and the cuffs generate
first homology. Its three boundary values $d_i$ are integers. In rows
1--3 choose the additive constant so $d_i=0$ at the unique cuff with
$l'_{\sigma(i)}=0$. In the other rows set one boundary value equal
to zero. On the target collar add
\begin{equation}\label{eq:correction}
   2\pi\rho(r)(a_i,b_i)\quad\text{to }(\alpha',\psi'),\qquad
   m'a_i+l'_{\sigma(i)}b_i=-d_i ,
\end{equation}
where $\rho=1$ near the cuff and zero off the collar. In rows 1--3
take $a_i=0$ and use $l'=\pm1$ at the two remaining cuffs. In rows
4--7 take $b_i=0$ and use $m'=\pm1$. Thus the rotations are integral
and leave the cuff maps unchanged. Their supports lie where the
characters are linear. The new difference has a lift vanishing on every
cuff, so it is null homotopic relative to the cuffs.

Insert face cylinders and use these relative homotopies on them.
The maps on the two folded faces agree by the choice of $h$.
If the last base map is isotoped for the marks or area forms, the
difference still lifts with value zero on the single boundary
component, since its periods on $T,B$ and the fiber vanish.
On each corner the resulting map is independent of the normal disk
coordinate. It extends over the cap, including the cap at $C_2$.
Its degree on $\ell=-\mu(H_3^+)$ is one. Denote the exterior
obtained by omitting the cap at $C_2$ by $E$. We shall prove in
Lemma~\ref{lem:oddgroup} that $\ell$ generates $\pi_1(E)$.
It follows that for these extensions $[s_0]=0$ in $H_1(E)$,
where $s_0$ is the positive disk meridian at fixed angles.
The desired filling then has meridian $s_0+\ell$.
With $c=s_0,w=\ell$ the coefficients $-1,1$ in degrees two and
three add $\ell$ to the meridian. Equivalently one can insert one
turn at cuff 1 in row 6 before closing the corner
\cite[Lemma~9.2]{Fold}.

\subsection*{Reading the meridian from the prescribed maps}
We next keep the face maps fixed. The extension of a map over a
pair of pants can affect the result even when its three cuff maps
are unchanged \cite[\S9.3]{Fold}. We give a formula which takes this
choice into account.

Use the cuff numbering of our table. Take the prescribed maps $g_i$ on
rows $i=1,\ldots,7$. On each of the two folded bases take the
circle class with values $0,-1$ on the prescribed $T,B$. It has
degree $-1$ along the identified circle and zero at the remaining
boundary. Straighten on these two collars to $-x$ and zero,
respectively, by cutting off real lifts of the differences. On
the cut pants its periods are $(-1,0,1)$. Thus as above we can
choose the block characters $f_i$ to agree with these functions
on the cut faces, without changing the linear functions at the
corners. On the joined faces the row-zero map respects the two
classes since $T\mapsto-T'$ and $B\mapsto B'-T'$. Its
difference has a real lift zero at
the only boundary circle.

In row $i$ choose a real lift $D_i$ of
$f_{\rm target}\circ g_i-f_{\rm source}$ and write $d_{ik}$ for
its integer value at source cuff $k$. Changing the lift adds a constant integer to all three values. We claim that
$[s_0]=\kappa[\ell]$ in $H_1(E)$, where
\begin{equation}\label{eq:kappa}
 \kappa=(d_{10}-d_{12})+(d_{60}-d_{61})
                   +(d_{51}-d_{52})+(d_{71}-d_{72}).
\end{equation}

Indeed interpolate by $D_i$ across the $i$th mapping cylinder.
The seam strips use $1E2\to1G0$ and $2B2\to2C0$. Normalize
$d_{52}=d_{72}=0$, so the characters are constant across the strips.
We may now interpolate across the joined face by the lift just
constructed. The period on each disk boundary is the sum of the
cuff values on its path, with a minus sign and the \emph{preimage}
cuff on an inverse crossing. For $C_2$ and $C_3$ this gives
\[
 \begin{array}{c|c|c}
 &\text{path}&\text{period}\\ \hline
 C_2&1D0,\ 2A0,\ 1E1&d_{10}-d_{61}+d_{51}\\
 C_3&1D2,\ 2C2,\ 2A1&d_{12}-d_{71}-d_{60}.
 \end{array}
\]
Both periods change by the same amount under any remaining change
of lifts. In the order $1,2,3,4,6$ the five additive constants
change the periods of $C_3,C_5,C_6,C_4,C_1$ by the matrix
\[
 \begin{pmatrix}
 1&0&0&0&-1\\
 0&1&0&-1&0\\
 0&0&1&-1&0\\
 0&1&1&-1&-1\\
 1&-1&-1&0&0
 \end{pmatrix}
 \qquad\text{of determinant }-1
 \qquad\text{\cite[(6.7)]{S}}.
\]
Choose the constants so that all five periods vanish. The map then
extends over those caps, since its class on each boundary kills
the disk meridian. Its value on $\ell$ is one. The period at $C_2$
is the difference of the two displayed periods, giving
\eqref{eq:kappa}. For the sign, start at $1D0$. The three sector normals
in the convention of the preceding calculation are
$(1,0),(-1,1),(0,-1)$, in that order. They are obtained by
transporting the signed first basis vector back to $1D0$ along
rows $1,-6,5$ as in the sector calculation below. All three
successive determinants are one.
In the $H_1^+$ sector the change from
$(\mu(H_1^+),\mu(H_3^+))$ to $(-\mu(H_3^+),\mu(H_1^+))$ has determinant
one. This fixes the sign of $s_0$. For example adding one positive
normal turn at cuff 1 of row 6 decreases $d_{61}$ by one, since
$m'=-1$. Thus $\kappa$ increases by one, in agreement with
\cite[Lemma~9.2]{Fold}.

\subsection*{Realizing a prescribed extension relative to the marks}
Fix the cuff maps and the germs at the parametrized marked disks.
On the joined base require the action of \eqref{eq:reflection}
on $H_1$ after forgetting the interior mark. We use these
conditions throughout for the prescribed extensions in column $S$.
We explain how to obtain such an extension from the preceding one. Do this first
on the seven pairs of pants. After joining the seams, use a collar
of the resulting smooth torus face for the last map. Its supporting
annuli may cross the seam.

Let $g_0$ be the reference identification, $g$ the prescribed one.
Remove the interior of the marked disk from the base, giving
$\Sigma_{0,4}$ or $\Sigma_{1,2}$. Trivialize the source circle
bundle, possible since $H^2(\Sigma;\Z)=0$. Use $g_0$ to compare
the target to the source. In turns the difference is
\[
 g_0^{-1}g(x,\alpha)=(h(x),\alpha+\eta(x)).
\]
It is the identity near every boundary component, and $h$ preserves
orientation. Relative to those collars, $h$ is isotopic to a product
of Dehn twists in interior annuli, including twists parallel to the
boundary. Indeed cap each boundary by a disk with marked center.
The pure mapping class group is generated by twists, and the kernel
of capping is generated by the boundary twists
\cite[Chapters~3--4]{FM}. Lift the twists fixing $\alpha$ in the
chosen trivialization.

After matching the bases the remaining difference is a rotation,
classified relative to the boundary by
\[
       H^1(\Sigma,\partial\Sigma;\Z)
          \simeq H_1(\Sigma;\Z)\simeq\Z^3 .
\]
Represent a dual cycle by a sum of oriented interior curves. A
single turn of $\alpha$ across a bicollar of one such curve
represents its dual, as evaluation on a transverse arc shows.
Thus both types of change reduce to a translation on an annulus
times a circle. Realize the factors in word order on successive
levels of a face cylinder, so intersecting curves cause no problem.

Write $q$ for the two angles in turns and $r$ for the transverse
annular coordinate. Precompose by $q\mapsto q+\rho(r)v$,
$v\in\Z^2$, with $\rho$ increasing from zero to one across the
annulus. For a target rotation in \eqref{eq:correction} take
$v=M^{-1}(a_i,b_i)^t$ in the source cuff frame. In the transverse
$(r,y)$-disk put $y>0$ on the target side and orient the meridian
$c$ counterclockwise. In the old coordinates the boundary of the
new disk has $q=0$ on the upper arc and $q=-\rho(r)v$ on the
lower arc, where $r$ increases. Hence its slope is $c-v$
\cite[\S6.1]{AP}. Write $v=dw$ with $w$ primitive when $v\ne0$.
The coefficients $d,-d$ on a bisection and a trisection give
$2d-3d=-d$ by Lemma~\ref{lem:cap}. The remaining relative
isotopy is realized in a thinner collar by running it back to
the identity. We may therefore use the prescribed map itself
and its collar extension, keeping both the cuffs and the marked
disks fixed throughout.

If the marks are forgotten and the last map is fixed, three
boundary twist powers suffice on each pair of pants. The vertical class
then has rank two. Combining base and phase turns at each cuff
takes at most one pair of braided tori per cuff. The marked case
uses the full annular argument. No conclusion about independence
of the unmarked filling from the extensions is needed.

\subsection*{Closing the corners}
There is also a surgery description of \eqref{eq:reflection}.
First use the cut row for $G_0$ and close its extra corner.
The map $G_0^{-1}G_1$ adds $\beta(x)$ to $t$. Apply the preceding
disk calculation with $r=x$ and $v=T$. Choose the curve $T$
and its twist annulus away from the puncture and the marked disk,
and take the rise of $\beta$ in that annulus from the outset. This gives
$c-T$ on the torus with directions $T,\chi$. The coefficients
are $1,-1$. Perform this operation after the cuff changes. The six
genuine corners are disjoint from its support.

For both columns use angles $q$ in radians and dual coordinates
$p$. A crossing with angular part $M_iq+c_i$ has collar map
\[
                 (q',p')=(M_iq+c_i,s_i M_i^{-t}p).
\]
The translations are zero throughout column $S$.
If $Q_i$ changes to the next face, set $L_1=I$, $\epsilon_1=1$,
$L_{i+1}=Q_iM_iL_i$, $\epsilon_{i+1}=s_i\epsilon_i$ and
$n_i=\epsilon_i L_i^{-1}(1,0)^t$. Each $L_i$ has determinant one,
and
\[
   \det(n_i,n_{i+1})=(Q_i^{-1})_{21}=(Q_i)_{21}>0.
\]
Indeed $Q_i$ is a plumbing matrix or its inverse. Each turn lies
strictly between zero and $\pi$. With three or four sectors and
identity return the total is exactly $2\pi$. Thus
with the angular translations restored, the sectors supply
a single disk chart times a torus. At either seam of a joined
face the two sectors form a half-plane. In transverse coordinates
the change has the form $(u,v)\mapsto(u,ku-v)$, so the outside
edges make a smooth line. Delete the disk neighborhood of $C_2$
for the surgery in \S\ref{sec:fill}.

On the overlap of a face with a corner take the collar transported
from the sector chart. Extend the inward vector fields by a
partition of unity and use their flows. The inward condition is
convex. In column $K$ transport the choices on exchanged pairs and
average on invariant collars. Varying the fields gives isotopic
collars. The graphs of the prescribed face maps and their composites
along the finite cycles give a closed equivalence relation on the
compact pieces. Thus the charts give a Hausdorff smooth manifold.
Blowing down the auxiliary exceptional spheres restores the blocks
with the prescribed identifications.
\end{proof}

\section{The braided cap}\label{sec:fill}

The following is the cyclic case of the cap calculation in
\cite[Lemma~10.1]{AAY}. We give the formula in coordinates to keep
track of the involution in the symmetric case. Write $E(m)$ for
filling a torus exterior along an unoriented primitive
slope $m$. In the cap $D^2_z\times S^1_u\times(\cir)_w$ let $c$ be the
disk meridian. In disjoint subdisks take the cyclic multisections
of radii $\rho_i$ about $b_i$
\begin{equation}\label{eq:cap}
            F_i=(z-b_i)^{d_i}-\rho_i^{d_i}u=0,\qquad d_i\ge1 .
\end{equation}
Use tube coordinates $|s|=1$, $\xi=F_i$, $u=s^{d_i}$,
$z=b_i+s(\rho_i^{d_i}+\xi/u)^{1/d_i}$, taking the root near $\rho_i$.
Write $p_i$ for the positive $\xi$-meridian and
$\theta(\xi)=\arg(\xi)/(2\pi)\in\cir$.

\begin{lemma}\label{lem:cap}
Suppose the attaching map sends $(c,w)$ to $(m,\lambda)$.
Replacing the tubes with meridians $p_i+n_iw$ gives
$E(m+k\lambda)$ relative to $E$, where $k=\sum_i d_i n_i$.
\end{lemma}

\begin{proof}
Attach each new tube by
$w\mapsto w+n_i\theta(\xi)$ with $s,\xi$ fixed. On the exterior
in the cap send $w$ to $w-\sum_i n_i\theta(F_i)$. The $i$th term
cancels the attaching shear, and all other terms extend over that
tube. Near the outer boundary $F_i/z^{d_i}$ has a logarithm, as
shrinking $b_i,\rho_i$ to zero shows. Cut off the imaginary part of
this logarithm to obtain the linear shear $c\mapsto c-kw$
fixing $u,w$. Precomposing the original attachment with the inverse of this boundary shear gives
the stated slope.
\end{proof}

Write $M_{\rm e}$ for the closed symmetric construction with its
ordinary corner disks. In the second take the angular basis
$\ell=-\mu(H_3^+),\,u=\mu(H_1^+)$ at $C_2$, making the dual
change on the radial variables. Put $\lambda=s_0-\kappa\ell$ and
define $M_{\rm o}=E(\lambda+\ell)$. We describe the map
for $E(\lambda+j\ell)$, of which $M_{\rm o}$ is the case $j=1$.

Use $c=s_0,w=\ell$ in Lemma~\ref{lem:cap}. The coefficients
$\kappa-j,j-\kappa$ in degrees two and three have weighted sum
$m_0=j-\kappa$. On the annulus $a<|p|<b$ take a smooth
function $F$ of $p_1$, equal to one for $p_1<-a/2$ and
zero for $p_1>a/2$. In turns the prescribed increment of $q_1/(2\pi)$
is
\begin{equation}\label{eq:outer}
       J(p)=
       \begin{cases}
            m_0F(p_1)&p_2>0,\\
            0&p_2\le0
       \end{cases}
       \pmod1 .
\end{equation}
This is smooth and has degree $m_0$ since the upper arc goes from
right to left. The inverse exterior shear $\sum n_i\theta(F_i)$
of Lemma~\ref{lem:cap} and $J$ have periods $(m_0,0)$ on the disk
meridian and $u$. Their difference has a real lift. Add a cutoff
of the lift of $J-\sum n_i\theta(F_i)$ to the inverse shear, equal
to the full correction on the prescribed overlap and zero near the
braided tubes. The resulting map translates only $q_1$, fixing
$p_1,p_2,q_2$, and has precisely the increment \eqref{eq:outer}.

\section{Fundamental groups and parity}\label{sec:groups}
We use lower-case letters locally for the generators of a block.
In particular $u$ in this section denotes a loop on the pole.

\subsection*{The group of the second exterior}
We give the computation in the braid coordinates, adapting the
commutator argument of \Sz{} \cite[\S\S5--6]{S}. It applies to
the extensions in Theorem~\ref{thm:D}, with the indicated
action on the joined base.

\begin{lemma}\label{lem:oddgroup}
In column $S$ the exterior $E$ obtained by leaving out the
$C_2$ cap has infinite cyclic fundamental group generated by
$\ell=-\mu(H_3^+)$. Hence the filling with meridian
$s_0+(j-\kappa)\ell$ has group $\Z/j\Z$ and filling along
$\ell+(n+1)(s_0-\kappa\ell)$ gives a simply connected manifold.
\end{lemma}

\begin{proof}
Take $0<t_0<1$ and base the four positive meridians $a,b,c,d$
of $0,t_0,1,1+t_0$ at the pole in that order, with $abcd=1$.
Choose disjoint access arcs in the fiber so that the product of
two consecutive meridians goes once about the pair.
Let $u$ go around zero on the pole section. Restoring the fibers
at $1,-1$ kills the corresponding section loops, so these five
elements generate the block group. The full twist at $1$ gives
$[b,c]=1$. With $[g,h]=ghg^{-1}h^{-1}$, write the normal circles
of the eight faces in our cuff frames. We obtain
\[
\begin{array}{c|cccc|cccc}
 &A&B&C&D&E&F&G&H\\ \hline
 &p=uab&r=ucd&q=u^{-1}ac&w=u^{-1}bd&a&c&b&d .
\end{array}
\]
Here is the basing convention, following \cite[Lemma~5.2]{S}.
In the charts $y=v$ and $y=v-1$ at zero keep $y/t$ constant
and turn $t$ once. On $|t|=\epsilon$, $|y|=R$ with
$\epsilon\ll R\ll1$ this loop is the sum of the two coordinate
circles. Access it from the pole outside the two small disks about
the colliding pairs. The first circle represents $u$, the second
encloses the pair. Keeping this access path for the two side
meridians gives loops on the vertex face commuting with its normal
circle. At infinity use $1/t,v/t$ and detour above $1$ along the
positive real axis. The half-twist on the way interchanges $b,c$
since these commute, and leaves the outer paths unchanged. The
base circle is now $u^{-1}$, giving the other two vertex formulas.
More explicitly, outside the two moving disks the family along a
small base circle is a product containing the pole. A fixed access
arc there works for both meridians of a pair. Thus in these basings
the four vertex images contain, respectively,
\[
             (p,a,b),\quad(r,c,d),\quad(q,a,c),\quad(w,b,d).
\]
In particular $u=r(cd)^{-1}$ at $B$ and $u^{-1}=w(bd)^{-1}$ at $D$.

The groups $\langle a,u\rangle$ and $\langle p,q\rangle$ commute
elementwise and generate the block group, since
\[
 b=a^{-1}u^{-1}p,\quad c=a^{-1}uq,\quad
 r=u^2p^{-1},\quad w=u^{-2}q^{-1}.
\]
In particular $[p,q]=[a^{-1}u^{-1},a^{-1}u]^{-1}$ belongs to
both groups and is central. Expanding the last commutator gives
a conjugate of $[u^2,a]$, whence $[p,q]=[u^2,a]^{-1}$.
Thus $\langle u^2,p,q\rangle$ is normal with central derived
group and contains all vertex meridians. A side face is generated
by its central fiber and two lifts of cuffs facing vertices.
These lifts are conjugates of vertex meridians up to fiber powers.
Consequently each side face has image of nilpotency class at most two.

Write $X,Y$ for the two block images in $\Gamma=\pi_1(E)$,
using $+,-$ for copies $1,2$. Faces $1C$ and $2A$ each contain
$a,u$ of their own copy and are paired to side faces by rows 3
and 6. It follows that $z=[u,a]$ commutes with $u,a$ in each
image, and hence is central there. The only other possibly nontrivial
generator commutator is $[p,q]=z^{-2}$. By bilinearity the
commutator of lifts of cuffs $0,2$, in that order, is $z$ on
every vertex and $z^2$ on every side. Indeed the four pairs for
the vertices are $(a,b),(d,c),(c,a),(b,d)$, and for the sides,
modulo fiber powers, they are $(q,p),(r,q),(p,w),(w,r)$.
A permutation contributes its sign since the three cuff classes
sum to zero modulo the fiber. The two orientation reversals
on a reversed base cancel in a commutator.

Insert mapping cylinders for the seven rows and then for the
fold, called row 0. Each filled normal disk supplies a relation
obtained by crossing the cylinders in cyclic order. Paths in the
blocks between successive crossings do not affect the central
elements just computed. For example, row 1 has an odd permutation
and takes a vertex to a side. Conjugation therefore takes $z_+$
to $z_-^{-2}$. Inverse traversal of row 6 takes $z_-$ to
$z_+^{-2}$. These comparisons use commutators within the faces
and require no choice of inverse to squaring. On $C_3=(1,-7,-6)$ the successive
exponents are $-2,1,-2$ and on $C_5=(2,7,-4)$ they are $2,1,-2$,
with a minus sign on a row denoting inverse traversal. Hence
$z_+=z_+^4=z_+^{-4}$, so $z_+=1$. The inverse of row 6 gives
$z_-=1$. Thus $X,Y$ are abelian.

For row $i$ let $h_i$ conjugate the source face image to the
target image. Such an element is defined up to multiplication
on the left by the target block and on the right by the source
block. Identify basepoints across the fold. Put
$x=a_+$, $y=r_-$ and $f=p_+=c_-$. The seam-parallel loops
$B_\pm$ lift to $x,y$ up to fiber powers. For the transverse loops
take lifts $t_\pm$. The reflection followed by a single twist sends
$(T,B)$ to $(T^{-1},BT^{-1})$ in the free group of the punctured
torus up to simultaneous conjugation, as one sees by placing the
twist near the returning end of $B$. The prescribed action on
homology suffices here since $\operatorname{Out}(F_2)\to
\mathrm{GL}_2(\Z)$ is an isomorphism. The interior mark is
filled for this calculation. Absorb the simultaneous conjugation
in the base path. For some integers $i,j$ we obtain
\[
 t_+=t_-^{-1}f^i,\qquad x=yt_-^{-1}f^j .
\]
Since the transverse loops cross rows 5 and 7 once, respectively,
$h_5\in Xy^\sigma X$ and $h_7\in Yx^\tau Y$ for signs $\sigma,\tau$.
Conjugating the fibers in these rows and using commutativity within
each block gives
\[
 y^\sigma x y^{-\sigma}=b_+^{-1},\qquad
 x^\tau y x^{-\tau}=q_-^{-1},\qquad
 [y^\sigma,x^\tau]=(xb_+)^{-\tau}=(yq_-)^\sigma .
\]
The last element lies in $X\cap Y$, so is fixed by $h_5,h_7$.
Adjoining it to either face in row 5 generates $X$, and likewise
in row 7 generates $Y$. Indeed the following four matrices, with columns in the
additive coordinates $(a,b,c,u)$ of the corresponding block, have
determinants $-1,-1,-1,1$, respectively.
\[
 (a,p,q,a+b),\quad(b,p,w,a+b),\quad
 (r,c,d,r+q),\quad(q,a,c,r+q).
\]
Thus $h_5$ normalizes $X$ and $h_7$ normalizes $Y$.

For a given disk choose the crossing paths by following its boundary,
so the conjugators compose to the identity. On $C_5$ this gives
$h_4=h_7h_2$. Thus $h_4^{-1}Yh_4=h_2^{-1}Yh_2$ contains the
two source faces $1F,1B$, hence $r,q,c,d$ generating $X$.
On $C_6=(3,-4,-5)$ we may take $h_3=h_4h_5$, so
$h_4Xh_4^{-1}=h_3Xh_3^{-1}$ contains $2D,2G$, hence $b,w,p,d$
generating $Y$. Both inclusions are independent of the path choices.
Rows $2,3,4$ therefore conjugate $X$ onto $Y$. The disks
$C_4=(2,-4,3,-6)$ and $C_3$ give the same conclusion for rows 6
and 1. Finally $C_1=(0,-3,1,-2)$ gives it for row 0. Changing
the row-zero path on a joined face uses only block paths and the
normalizing rows 5 and 7. Thus $X=Y$ is normal. Modulo this subgroup
$h_5,h_7$ vanish, and $C_3,C_5,C_6,C_4$ identify all other
$h_i$ for $i\ne0$. The relation from $C_1$ kills the common value.
Van Kampen now gives $\Gamma=X=Y$.

Use additive notation. Row 5 gives $a_+=-b_+$, hence $d_+=-c_+$.
The normal circles in rows $1,2,3,0,4,6$ give
\[
 (a_-,d_-,b_-,c_-)=(w_+,r_+,q_+,p_+),\qquad
 (w_-,p_-)=(c_+,d_+).
\]
Cuff 0 of row 1 gives $b_+=a_--p_-=w_+-d_+$, so $u_+=0$.
Consequently $c_-=d_-=0$ and $b_-=-a_-$. Thus
$u_-=p_-=d_+=-c_+$ and $w_-=-u_-+b_-=c_+$ imply $b_-=0$.
Now $q_+=0$ gives $a_+=-c_+$. The group is generated by
$c_+=-d_+=\ell$. The character constructed in the proof of
\eqref{eq:kappa} takes $\ell$ to one, proving infinitude.
Killing the indicated meridians gives the filling assertions.
\end{proof}

\subsection*{The symmetric gluing}
Here we compute the group of the closed manifold directly.
The calculation will not require a presentation of the complement
of the fixed torus.

\begin{lemma}\label{lem:evengroup}
The symmetric gluing $M_{\rm e}$ is simply connected.
\end{lemma}

\begin{proof}
Write $\Gamma=\pi_1(M_{\rm e})$ and use the block generators and the
crossing convention above. Write $X,Y$ for the two block images
and $N_1=X'$, $N_2=Y'$ for their derived groups. Denote by $h_i$
the conjugators in rows $1,\ldots,7$ of column $K$, and by $h_0$
the one on the joined face. We take the connecting path there,
so $h_0=1$.

The image of the derived group of \emph{each} vertex face is the
derived group of its block. Indeed $A,C$ contain $a,u$ with
the paths just described. The two commuting factors $\langle a,u\rangle$
and $\langle p,q\rangle$ generate the block, and the commutator
of the latter two generators is $[u^2,a]^{-1}$. For $B,D$ use
$d,u$ instead. These lie on the faces by the simultaneous
basing above.
The identities above give
\[
          d=c^{-1}b^{-1}a^{-1}=q^{-1}p^{-1}u^{-1}au.
\]
Thus in any commutator of words in $d,u$ the powers of the single
element $q^{-1}p^{-1}$ cancel. The result is the commutator of the
same words in $u^{-1}au,u$, which generate $\langle a,u\rangle$.
Changing paths only conjugates a normal subgroup in the block.

It follows that rows $1,2,5,6$ carry the respective $N_i$ onto one
another. Across a disk the composite of the crossings can be made
one by taking the paths around its boundary. Write a negative row
for an inverse map. The four triangles read
\[
       (-1,6,4),\quad(-1,7,-5),\quad
       (5,-2,-7),\quad(6,2,-3).
\]
Thus rows $4,7,3$ carry the derived groups onto one another too.
The last quadrangle $(-4,-0,3,-7)$ gives the assertion on the
joined face, where $-0$ means the inverse of the last map.
A change of path within that face involves only block loops and
rows $1,2$, which already normalize the respective groups.
Consequently $N_1=N_2=N$ is normal in $\Gamma$.

Pass to $\Gamma/N$ and keep the letters $X,Y$ for the abelian
block images. The common fiber of the joined faces is $b=b_+=b_-$.
The seam circles lift to $x=p_+$ and $y=p_-$ up to fiber powers.
As in the preceding computation, the twisted reflection and the
two transverse loops give
\[
       h_1\in X y^{\pm1} X,\qquad h_2\in Y x^{\pm1}Y .
\]
Use inverse crossings, from $A$ to $D$. For signs $\sigma,\tau$
we obtain
\[
 y^\sigma x y^{-\sigma}=w_+^{-1},\qquad
 x^\tau y x^{-\tau}=w_-^{-1},\qquad
 [y^\sigma,x^\tau]=(xw_+)^{-\tau}=(yw_-)^\sigma .
\]
For example the two outer factors in $X$ can be dropped in the
first equality since both $x$ and $w_+$ lie in $X$. The common
commutator lies in $X\cap Y$, hence is fixed by both $h_1,h_2$.
Adjoining $pw$ to either $\langle p,a,b\rangle$ or
$\langle w,b,d\rangle$ generates the abelian block, since
$p=u+a+b$, $w=-u+b+d$ in additive notation. Therefore $h_1$
normalizes $X$ and $h_2$ normalizes $Y$.

Use the path choices around each individual triangle. The first gives $h_6 X h_6^{-1}=h_4^{-1}Xh_4$.
This subgroup contains $2C,2F$, which together generate $Y$.
For the reverse inclusion use the fourth triangle. It gives
$h_6^{-1}Yh_6=h_3^{-1}Yh_3$, containing $1C,1F$, which generate
$X$. Indeed $C$ contains $a,c,u$ and $F$ contains $r=u+c+d$.
The inclusions do not depend on the paths, since multiplying a
conjugator on either side by a block element preserves the
inclusion in question. Thus rows $6,3$ conjugate $X$ onto $Y$
and row $4$ does the reverse. Similarly triangles two and three
give the two inclusions for rows $5,7$, since $B$ contains $c,d,u$
and $H$ contains $w=-u+b+d$. The last quadrangle now gives the
same assertion for the joined face. Thus $X=Y$ is normal.

Modulo this common subgroup the two seam letters vanish.
The triangles give $h_6=h_3=h_4^{-1}$ and $h_5=h_7$. The two
quadrangles $(5,4,6,-3)$ and $(-4,-0,3,-7)$ give first $h_5=h_3$
and then $h_3=1$. Hence $\Gamma/N=X=Y$ is abelian, and is the
abelianization of $\Gamma$.

In each block $w=-p$ gives $b=c$. The two $F,E$ identifications
give $a=b=c$ in both copies, so $d=-3b$. At cuff zero of row 5
the equation is $d_+=r_--u_-=c_-+d_-$, whence $b=0$.
Thus $u_+=u_-$ by the equality of the $r$'s. Denote their common
class by $u$. The angular matrices alone leave this last generator
undetermined. We must use an extension over a whole face.

Take a character $\chi:\Gamma\to\mathbb R/\Z$, and let
$\theta\in\mathbb R$ lift $\chi(u)$. On either block it is the
winding of $t$ multiplied by $\theta$. Use the argument
$f=\arg(t)/(2\pi)$ in turns. In the normal circle model its
values on $A,B$ are $\arg p/(2\pi)$, and on $C,D$ they are
$\arg(-1/p)/(2\pi)$. On $H_j$ use the argument of $w_{\rm raw}$
for even $j$ and of $-1/w_{\rm raw}$ for odd $j$. These formulas
are the limits on the real oriented blowup, using the direction
of $p$ in place of $p$ itself. At the contracted diagonals the
argument on the two ends agrees, since the plumbing fixes the
first angle. Equivalently one can take these formulas on the
truncation after cutting off the arguments of the factors that
tend to one.

On an arc in a block evaluate $\chi$ by $\theta$ times the change
of a real lift of $f$. A crossing $g$ of a face has a weight
in $\mathbb R/\Z$ which varies by $\theta$ times the change of a
lift of $f\circ g-f$. Indeed choose paths from the basepoint
to one point of each block, then continue within that block,
subtracting the above arc integral from each path value.
Independence of the continuation follows from agreement on all
block loops. Sliding a crossing along a face gives the asserted
variation. Reverse crossings have opposite weights.

The $D\to A$ maps preserve $f$, and the $B\to B$ map adds a
half-turn. Write $a_1,a_2,b_0$ for their constant crossing weights.
On each joined $G$ the seam-parallel circle has value $\theta$.
The transverse circle can be taken at constant $\arg w$ away
from the puncture. Its value is $a_i$ up to sign, since it crosses
the seam once and the radial arc contributes zero. The normal
fiber has value zero. The images $B\mapsto B'-T'$ and
$T\mapsto-T'$ therefore force $a_2=a_1=0$.

On $H$ follow the negative real axis between cuffs zero and
two. There the change of $f$ is $-\nu(\log|w|)/\pi$ in turns.
Indeed the base map $1/\bar w$ reverses $\log|w|$, while
$w_{\rm raw}=we^{-i\nu}$ and $\nu$ is odd. The lift changes from $-1/2$ to $1/2$. Any straightening
of the argument near the horizontal crossings is supported
away from this arc and the seam. Thus the cuff weights satisfy
$h_2-h_0=\theta$. The second
and third triangles above, followed at fixed angles, give
\[
              -a_1+h_0-b_0=0,\qquad b_0-a_2-h_2=0 .
\]
The inverse $H$ crossing in the third triangle starts at target
cuff zero and uses source cuff two. It follows that
$\theta=0$ modulo one. Characters separate points of a finitely
generated abelian group, so $\Gamma/N=1$.

It follows that $\Gamma=N$, so $\Gamma$ is perfect and is the
image of either block alone. The elements $p,q$ are central,
since they commute with $\langle a,u\rangle$ and their mutual
commutator is central. More explicitly, commutation with either
defines a homomorphism to the center, necessarily trivial. Likewise
$u^2$ is central. The cuff-zero relation in row 5 identifies $d_+$
up to conjugacy with a product of powers of $u_-,r_-$, with
$r_-=u_-^2p_-^{-1}$ central. Hence $d_+^2$ is central and the
formula for $d$ gives the same for $a_+^2$. Modulo its center
$\Gamma$ is generated by two involutions, so is a quotient of
the infinite dihedral group. A solvable perfect group is trivial.
Thus $\Gamma$ is central and perfect, hence trivial.
\end{proof}

\subsection*{A spin obstruction on the exterior}
We give a version of the test in \cite[\S9.2]{Fold}. The exterior $E$ itself is nonspin. Suppose it were spin. At a cuff use
the angular frame on the torus completed by the two transverse
directions. Record by $m_F$ and $l_{Fi}$ the obstructions in
$\Z/2$ to closing a lifted frame around the normal circle of face
$F$ and its $i$th cuff, respectively. The value one corresponds
to a bounding circle. On a face the normal value is independent
of the cuff, and
\[
                  l_{F0}+l_{F1}+l_{F2}=1 .
\]
Indeed trivialize the circle bundle and the tangent bundle of the
pair of pants. Relative to the latter trivialization the three
boundary frames have total winding equal modulo two to the Euler
characteristic of the pants. The three chosen cuff lifts sum to
zero in the face, so the spin monodromies in the trivialization
sum to zero. These calculations can be made on slightly inset
collars, before any corner cap is attached.

The angular transitions and their transverse changes have constant
derivative in product frames. Thus the obstruction covectors
transform by the same matrices modulo two. Superscripts indicate
the copies. The index-two matrices give $m_A=m_B$, $m_C=m_D$
in each copy. Rows 1, 2, 3 and 7 give
\[
 m_D^+=m_E^-,\quad m_B^+=m_H^-,\quad
 m_C^+=m_G^-,\quad m_B^-=m_C^-.
\]
At cuff 2 of row 6 the two adjacent charts give
$l_{H2}^+=m_B^++m_H^+$ and $l_{A2}^-=m_G^-$.
The winding is $-1$, so $l_{H2}^+=l_{A2}^-+m_A^-$, while
$m_H^+=m_A^-$. Consequently $m_B^+=m_G^-$ and
$m_E^-=m_G^-=m_H^-$. On face $2E$, the three cuff values are
$m_C^-,m_H^-,m_A^-+m_E^-$. Their sum is zero since
$m_A^-=m_B^-=m_C^-$. This contradicts the pants relation.

\subsection*{The involution and the even form}\label{sec:even}
Let $\iota$ interchange the two copies in column $K$.
There are no fixed points on $B,C$ since $n=-1/\bar n$ is
impossible. On $G$ the fixed base is the connected bisection
$2t+\beta(x)=0$ modulo one with a small open arc removed. On $H$
it is the circle $|w|=1$ with a small open arc removed. The
corresponding normal circles are fixed pointwise. Number the
cycles as in the table, retaining the number of the artificial
fifth cycle. Interchange pairs the triangles by $(1\ 4)(2\ 3)$.
At the two remaining cycles the angular maps at $B2,H1$ are
respectively
\[
 (\alpha,\psi)\mapsto(\alpha+\pi,\pi-\psi),\qquad
 (\alpha,\psi)\mapsto(\alpha-2\psi+\pi,\pi-\psi).
\]
The first is free. The second fixes two circles. Its transverse action at $H1$ is
$\left(\begin{smallmatrix}-1&0\\2&1\end{smallmatrix}\right)$
by the signed dual rule. The fixed diameter joins the rays of
$H$ and $G$. Its two
cylinders join the ends on $G$ to those on $H$. The fiber direction
reverses at each joining by the two exchanges of axes with the
intervening $F\to E$ map. It is preserved at the seam. Thus the
fixed set is a single torus $T$.

Write $\pi:M_{\rm e}\to Q$ for the quotient. The action on each
oriented normal disk is multiplication by $-1$. Use squaring in
the disk bundle to smooth the quotient. Every loop based on the
branch torus $F=\pi(T)$ can be moved off it except at its base
point and lifts to a loop. Thus $Q$ is simply connected. By
Theorem~\ref{pole} the block has Euler characteristic two. The
face and corner pieces have circle or torus factors, so both
closed manifolds have Euler characteristic four. Consequently
$2\chi(Q)=4+\chi(F)=4$. Duality and simple connectivity imply
that $Q$ is an integral homology sphere and hence a homotopy sphere.

Now $\pi^*\operatorname{PD}[F]=2\operatorname{PD}[T]$ by the
normal disk model. Since $H^2(M_{\rm e};\Z)$ is torsion free,
$[T]=0$. The complement of $T$ covers the complement of $F$ in
the spin manifold $Q$. Thus $w_2(M_{\rm e})$ is in the image of
the Thom map for $T$ modulo two, and this image is zero. Also the
homology sequence of the pair gives $H_1(C)=\Z\langle m\rangle$.

\subsection*{The group of the branch exterior}

We now prove the meridian assertion of \cite[Theorem~4.1]{K}
directly from the face maps. The preceding proof of simple
connectivity used the whole of the folded face. In the exterior
we must keep track of the two sides of the fixed arc.

\begin{lemma}\label{lem:branchexterior}
Let $W$ be the exterior of the branch torus $F$ in $Q$ and $C$
the exterior of the fixed torus $T$ in $M_{\rm e}$. Then
$\pi_1(W)$ and $\pi_1(C)$ are infinite cyclic, generated by
their respective meridians.
\end{lemma}

\begin{proof}
Put $\Gamma=\pi_1(W)$ and let $X$ be the image of the block.
We work in $Q\setminus F$, which retracts onto $W$.

\smallskip
\noindent\emph{Crossing the faces.}
After passage to the quotient we have one block. Choose paths
from an interior base point to both ends of each crossing.
Write the resulting loops as follows, composing from right to left.
\[
\begin{array}{c|cccccc}
 &\mathsf D&\mathsf F&\mathsf B&\mathsf C&\mathsf H&\mathsf J\\ \hline
 &D\to A&F\to E&B\to B&C\to C&H\to H&G\to G .
\end{array}
\]
On $H$ cross from $|w|<1$ to $|w|>1$. On $G$ put
$w=\exp(L\tau+2\pi i x)$, with the seam at $\tau=\pm 1/2$.
Cross near cuff one from the side $\tau>0$ at $x=0$.

These loops and $X$ generate $\Gamma$. Indeed, lift a loop to
a path in the two copies, avoiding the strata of codimension
at least two and crossing the open faces transversely. On the
completed base of $G$ the fixed oval is primitive of class
$(-1,2)$. Cutting along it leaves an annulus. Removing the
small disk about a point of the oval only indents its two
boundary circles. Thus a crossing can be slid to the chosen
one. Each passage over the seam in doing so uses $\mathsf D$
or its inverse and paths in the block. On $H$ the two components
give inverse crossings. On $B,C$ the face involutions are free.
At $w=1/2$ each acts by a half-turn of the normal circle. Close
the crossing by a half-circle there and use a common access path.
Sliding the second crossing back over the half-circle in the
square leaves a full circle in the block. Thus
$\mathsf B^2,\mathsf C^2\in X$.

Write $\mathcal R(g_1\cdots g_n)$ if
\[
                x_0 g_1 x_1\cdots g_n x_n=1
                 \qquad\text{for some } x_i\in X.
\]
Write $g\doteq g_1\cdots g_n$ if $g=x_0g_1x_1\cdots g_nx_n$
for some such $x_i$. This records the freedom in the paths.
We may rotate or invert a word in $\mathcal R$ and substitute
such expressions for individual letters. We may also reverse
$\mathsf B$ or $\mathsf C$ since their squares lie in $X$.
In particular, we cannot yet cancel two adjacent inverse
letters separated by an unknown block element.

Put $\mathsf f=\mathsf F^{-1}$. Read the following four orbits
in column $K$ in order of traversal.
\[
\begin{array}{c|llll}
 1A0 & \mathsf D^{-1}&\mathsf C&\mathsf F\\
 1A1 & \mathsf D^{-1}&\mathsf H&\mathsf B^{-1}\\
 1B2 & \mathsf B&\mathsf F&\mathsf C&\mathsf f\\
 1E1 & \mathsf f&\mathsf J&\mathsf F&\mathsf H^{-1}
\end{array}
\]
Each reversed list satisfies $\mathcal R$ by following the
boundary of a transverse disk off the fixed set. For the last
row take $z=z_1(w)$ on $G$ just before the crossing. Going
back to $H$ through $F,E$ gives
\[
 p_F=-z,\qquad p_E=e^{-2L}/\bar z,\qquad z_1(w_3)=-p_E,\qquad
 w_3=\frac{2\bar z-e^{-2L}}{2\bar z+e^{-2L}} .
\]
Thus $|w_3|<1$ precisely when $\Re z>0$, or $\tau>0$. The fold
takes the chosen point to the other side, so the final crossing
starts outside. This fixes its sign.

The first row gives $\mathsf D=x_0\mathsf F x_1\mathsf C x_2$.
Replace $\mathsf D,\mathsf F$ by $\mathsf D x_2^{-1}$ and
$x_0\mathsf F x_1$, respectively. We obtain
\begin{equation}\label{eq:crossword}
 \mathsf D=\mathsf F\mathsf C,\quad
 \mathsf H\doteq\mathsf B\mathsf D,\quad
 \mathsf B\doteq\mathsf f\mathsf C\mathsf F,\quad
 \mathsf J\doteq\mathsf f\mathsf H\mathsf F .
\end{equation}

\smallskip
\noindent\emph{The seam relation.}
Let $g$ denote the fold on $G$. In the invariant normal frame
keep the circle angle fixed and take the path
\[
 \gamma(x)=(\epsilon(1-2\beta(x)),x),\qquad 0\le x\le1 ,
 \qquad 0<\epsilon<1/4.
\]
Take the deleted disk small enough that $\gamma$ passes outside
it where $\beta$ is constant modulo one. The path goes from the
chosen point to its image and misses the fixed set, since
$0<2\tau+\beta(x)<1$. Its reflected path has lift
\[
                \tau'=-\epsilon-(1-2\epsilon)\beta(x).
\]
It crosses $\tau'=-1/2$ once downwards, with a small perturbation
of the path if $\beta$ is constant at $1/2$. In fact the change
from $D$ to $A$ sends $w$ to $e^{-L}w$ on $G$, identifying
$+1/2$ with $-1/2$ in the increasing direction. Thus $\gamma$
stays in the block and $g\gamma$ uses $\mathsf D^{-1}$.
Sliding the crossing along $\gamma$ gives the same path as
crossing first and following $g\gamma$. The crossing at the
far end is the inverse one. Hence
$\mathsf J^{-1}\doteq\mathsf D^{-1}\mathsf J$, or
\begin{equation}\label{eq:seamword}
                    \mathcal R(\mathsf J\mathsf J\mathsf D^{-1}).
\end{equation}
\begin{center}
\begin{tikzpicture}[x=8.2cm,y=2.58cm,font=\small,line join=round,line cap=round,>=stealth]
 \fill[sea!9] (0,0)--(0,.5)--(1,0)--(1,-.5)--cycle;
 \fill[bluepair!8] (0,0)--(1,-.5)--(1,-1)--(0,-.5)--cycle;
 \foreach \k in {-1,0,1}{
  \draw[hair,line width=.62pt] (0,{\k/2})--(1,{(\k-1)/2});
 }
 \draw[hair,thin] (0,.5)--(0,-1) (1,.5)--(1,-1);
 \draw[clay,densely dashed,line width=.9pt] (-.02,-.5)--(1.02,-.5);
 \node[left=4pt,clay] at (0,-.5) {$-\tfrac12$};
 \node[right=4pt,clay] at (1,-.5) {seam};
 \node[left=4pt,ink] at (0,0) {$0$};
 \node[left=4pt,ink] at (0,.5) {$\tau$};
 
 \node[above,ink,rotate=-8.94] at (.76,-.38) {\footnotesize $2\tau+h=0$};
 \draw[sea,line width=1.3pt] (0,{1/6})--(1,{-1/6});
 \draw[sea,line width=1.3pt,->] (.58,{(1-2*.58)/6})--(.71,{(1-2*.71)/6});
 \node[above=1pt,sea] at (.29,.07) {$\gamma$};
 \draw[bluepair,line width=1.3pt] (0,{-1/6})--(1,{-5/6});
 \draw[bluepair,line width=1.3pt,->] (.66,{-1/6-2*.66/3})--(.79,{-1/6-2*.79/3});
 \node[below=1pt,bluepair] at (.145,-.258) {$g\gamma$};
 \foreach \a/\b in {0/1,1/-1}{\fill[sea] (\a,{\b/6})circle(2pt);}
 \foreach \a/\b in {0/-1,1/-5}{\fill[bluepair] (\a,{\b/6})circle(2pt);}
 \filldraw[fill=clay,draw=white,line width=.85pt] (.5,-.5)circle(3pt);
 \node[below,ink] at (0,-1){$0$};
 \node[below,ink] at (1,-1){$1$};
 \node[below,ink] at (.5,-1){$h=\beta(x)$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{.94\textwidth}\small
\textsc{Figure 3.} The path and its image in the lifted cylinder,
with $\epsilon=1/6$. The sloping gray lines are lifts of the fixed
oval. Only $g\gamma$ crosses the seam, from above.
\end{minipage}
\end{center}

\smallskip
\noindent\emph{The block and its conjugates.}
By the vertex calculation in Lemma~\ref{lem:evengroup} each
vertex face has derived image $N=X'$. Thus $\mathsf D,\mathsf B,
\mathsf C$ normalize $N$. Since $X$ normalizes $N$,
\eqref{eq:crossword} gives the same conclusion successively
for $\mathsf F,\mathsf H,\mathsf J$.

Work in $\Gamma/N$, retaining $X$ for its image. We write the
operation in an abelian subgroup additively and abbreviate
$gxg^{-1}$ to $gx$ when denoting an action. The following are
\emph{partial} actions on $X$. A change of either access path
by a block loop does not affect an entry whose argument and
value both lie in $X$.
\[
\begin{array}{c|c|c}
 &\text{argument}&\text{image}\\ \hline
\mathsf D&(u,b,d)&(u+b,b,-a-b)\\
\mathsf F&(q,c,b)&(2a-p,a,-d)\\
\mathsf B&(u,c,d)&(u+c,-c,d+c)\\
\mathsf C&(u,a,c)&(u-a,-a,c+a)
\end{array}
\]
For verification, $p=u+a+b$, $r=u+c+d$, $q=-u+a+c$,
$w=-u+b+d$ and $d=-a-b-c$. In cuff order the lifts are
\[
\begin{array}{c|ccc@{\qquad}c|ccc}
 D&b&-u-w&d&A&a&u-p&b\\
 F&r&b&q-c&E&q&d&p-a\\
 B&d&u-r&c&C&c&-u-q&a .
\end{array}
\]
Apply the permutations $201,012,102,102$ in order, preserving
cuff signs in the first row of the action table and reversing
them in the other three. The fiber signs are opposite to the
cuff signs. For example $\mathsf F(q-c)=a-p$ and
$\mathsf F c=a$ give $\mathsf F q=2a-p$.

Put
\[
 s=\mathsf f b=\mathsf C b,\qquad t=\mathsf f s,\qquad
 v=\mathsf F a,\qquad k=\mathsf F v .
\]
The equality defining $s$ uses the exact relation
$\mathsf D=\mathsf F\mathsf C$ and $\mathsf D b=b$.
Now $a,c,u$ belong to $\mathsf C X$, and $b$ belongs to
$\mathsf f X$ since $\mathsf F b=-d$. Both conjugates are
abelian and contain $s$. Thus $s$ commutes with $X$.
As $\mathsf f(u+b)=\mathsf C u=u-a$, we have
\[
 \mathsf f a=c,\qquad \mathsf f c=b-s-c,\qquad \mathsf f u=u-s-a .
\]
Hence $\langle X,\mathsf f X\rangle=\langle X,s\rangle$ is abelian.
Conjugating by $\mathsf F$ gives the abelian group
$\langle X,\mathsf F X\rangle=\langle X,v\rangle$, with
$\mathsf F u=u+b+v$.

Write $\mathsf B=x_0\mathsf f x_1\mathsf C x_2\mathsf F x_3$
as in \eqref{eq:crossword}. Apply both sides to $u$.
The two outer letters $x_3,x_0$ drop out since
$u,\mathsf B u\in X$. Apply $\mathsf F$ to both sides.
Now $\mathsf F(u+c)=x_1\mathsf C x_2\mathsf F u$ in action
notation. Both $\mathsf F u$ and $\mathsf F(u+c)$ centralize
$X$, so we may remove $x_2$ on the right and $x_1$ by acting
on the left with $x_1^{-1}$. We get
\[
                \mathsf C(\mathsf F u)=\mathsf F(u+c)=u+b+v+a .
\]
As $\mathsf F u$ commutes with $b$, its image under $\mathsf C$
commutes with $s$. It follows that $s$ commutes with $v$.

\smallskip
\noindent\emph{Two uses of the seam relation.}
The actions known so far are
\[
\begin{array}{c|ccccccc}
 &a&b&c&u&s&v&t\\ \hline
 \mathsf F&v&a+b+c&a&u+b+v&b&k&s\\
 \mathsf C&-a&s&a+c&u-a&b&2a+b-s+v&*
\end{array}
\]
Here $\mathsf C v$ follows by expanding
$\mathsf C(u+b+v)=u+b+v+a$. In the order $a,b,c,u,s,v,k$ the
inverse substitutions for $\mathsf f$ are
\[
        c,\ s,\ b-s-c,\ u-s-a,\ t,\ a,\ v .
\]
Conjugating $\langle X,s,v\rangle$ by $\mathsf f$ and
$\mathsf F$ shows that $\langle X,s,t\rangle$ and
$\langle X,v,k\rangle$ are abelian as well.

Substitution from \eqref{eq:crossword} into \eqref{eq:seamword}
gives $\mathcal R(\mathsf{ffCFFCFffCFFCFCf})$. We use two
cyclic permutations of this word. At each stage a block letter
acts trivially provided the element then being conjugated
centralizes $X$. The following computations record where this
condition is used. No independence of the generators of the
abelian subgroups is needed.

First read from right to left the word
\[
                  \mathsf{FCFCfffCFFCFffCF}
                  \quad\text{acting on }a+2c+u+s+t.
\]
Immediately before the successive occurrences of $\mathsf C$
the vectors are
\[
\begin{array}{ll}
 2a+2b+u+s+2v,&a+c+u+2s,\\
 5a+4b+3c+u+4v,&-a+b-2c+u,\\
 -2a+2b+u-v.&
\end{array}
\]
At each step the terms outside $X$ are supported on one of
$\{s,v\},\{s,t\},\{v,k\}$. Thus every intermediate expression
is in a known abelian subgroup containing $X$. In particular we
never need $\mathsf f t$, $\mathsf F k$, $\mathsf C k$ or
$\mathsf C t$. The output $-a+3b-c+u-k$ equals the input.
Cancelling the terms in $X$ gives
\[
                       k=-2a+3b-3c-s-t .
\]
This cancellation uses no commutation of $k$ with $s$ or $t$.
Since $v$ commutes with $k$, it now commutes with $t$. Hence
$V=\langle X,s,v,t\rangle$ is abelian. The first row maps $V$
onto $V$. Indeed its entries generate $X,s,v,k$, and $t$ occurs
in $k$ with coefficient $-1$.

In particular $\mathsf f t=c+6s-v-3b-t$ by applying $\mathsf f$
to the relation for $k$. For the missing entry use a second cyclic permutation
$\mathsf{CFFCFffCFFCFCfff}$ with input $-a-6c-u+4v-t$.
The arguments at the five occurrences of $\mathsf C$ are
\[
\begin{array}{ll}
 2b-u,& b-u,\\
 -b-u-v,&-c-u,\\
 a-5b+2c-u+s-2v+t.&
\end{array}
\]
The unknown $\mathsf C t$ first occurs at the last step.
If $z$ is the last argument and $w_0$ the initial element, we
have $x_0\mathsf C z=w_0$ in action notation, with $x_0\in X$.
Since $w_0$ centralizes $X$, we get $\mathsf C z=w_0$. Thus
\[
                  \mathsf C t=a+b-8c+3s+6v-t .
\]
Consequently $\mathsf C V\subseteq V$, with equality since
$\mathsf C^2\in X$. By \eqref{eq:crossword} all the crossing
letters normalize $V$, so $V$ is normal in $\Gamma/N$.

\smallskip
\noindent\emph{The residual quotient.}
Modulo $V$ put $x=\mathsf F\mathsf B$, $y=\mathsf B\mathsf F$.
Conjugation by $\mathsf B$ interchanges $x,y$, and
$\mathsf D=xyx^{-1}$, $\mathsf J=y^{-1}xy\mathsf B$.
For this paragraph only, denote inverses of $x,y$ by $X,Y$.
All intervening block letters now vanish. The relation
$\mathsf J^2=\mathsf D$ reads, up to cyclic order,
$xyXyxxYXY=1$. Here are free reductions proving $XYXy=1$.
In each row the first two entries are cyclic permutations of
known relators, allowing inversion and interchange of $x,y$.
The last is the cyclic reduction of the inverse of the first
times the second, with the same allowances.
\[
\begin{array}{lll}
 XyxyXXYxY&XyxYxyyXY&XXYxxYYXyy\\
 xxYXYxyXy&xyXXYxYXy&XXYxYYXyxyXy\\
 xxYXYxyXy&xYxyyXYXy&XXYxyXYXyxxy\\
 YYXyyXXYxx&YYXyxyXyXXYx&XXYXyxxYxyXy\\
 yxYXYxyyxYYX&yxyXyXXYxYYX&XXXYxyxxYxYY\\
 XYxyxxYxYXyX&XYxyxxYxYYXX&XYXy
\end{array}
\]
Numbering the initial relator zero, the pairs of rows used are
$(0,0),(0,0),(0,0),(1,2),(3,2),(4,5)$. Thus $y$ inverts $x$.
The subgroup $\langle x\rangle$ is normal in $\langle x,y\rangle$
with cyclic quotient. But the first relator has exponent sums
$(1,0)$, and its interchange has sums $(0,1)$. Hence
$\langle x,y\rangle$ is both solvable and perfect, so $x=y=1$.
The file \texttt{Check\_Braided\_Gluings.py} checks the four
corner itineraries, the cuff substitutions, both vector
calculations and the six reductions.

Since $x=y=1$ modulo $V$, the cosets of $\mathsf F$ and
$\mathsf B$ coincide. The third equation of \eqref{eq:crossword}
gives the same coset for $\mathsf C$. Therefore
$\mathsf C,\mathsf F$ act identically on $V$.
Comparison on $c$ gives $a+c=a$, so $c=0$. Applying $\mathsf F$
to $c$ and then $a$ gives $a=v=0$. Comparison on $u$ gives $b=0$,
whence $s=t=0$ as well. Thus $V$ is generated by $u$ and is
central. Since the quotient by $V$ is generated by the coset of
$\mathsf B$, the group $\Gamma/N$ is abelian.

\smallskip
\noindent\emph{Return to the block.}
In $\Gamma$ the subgroup $X$ is now normal, as $N\subset X$.
Moreover $X/X'$ is generated by the class of $p=uab$, since this
class is $u$ there. The map $x\mapsto[p,x]$ has central image
in $X$ by the block relations, hence is a homomorphism. It
vanishes on $p$ and therefore on $X$. Thus $p$ is central in
$X$. Now $[p,q]=[u^2,a]^{-1}=1$, so $q,u^2$ and $r=u^2p^{-1}$
are central as well. Conjugation by $\mathsf B$ preserves $Z(X)$.
At cuff zero it carries $d$ to a conjugate in $X$ of $ru^{-1}$,
whose square is central. Thus $d^2$ and, by the formula in
Lemma~\ref{lem:evengroup}, $a^2$ are central. Since $p$ generates
$X/X'$ and belongs to $Z(X)$, the quotient $X/Z(X)$ is perfect.
It is also a quotient of the infinite dihedral group, being
generated by the images of $a,u$. Thus $X=Z(X)$ and $N=1$.

We have proved $\Gamma$ abelian. By excision and the Thom
isomorphism the sequence of $(Q,W)$ reads in part
\[
 0=H_2(Q)\longrightarrow H_2(Q,W)\cong H_0(F)\cong\Z
 \xrightarrow{\partial}H_1(W)\longrightarrow H_1(Q)=0 .
\]
The normal disk maps to its oriented meridian. Thus
$\Gamma\cong\Z$, and the connected double cover $C$ corresponds
to $2\Z$. By the squaring map on normal disks its meridian maps
to twice the generator.
\end{proof}

\section{A symplectic form from the two pencils}\label{sec:braidform}

The map of \eqref{eq:pencils} is constant on each of the two
diagonals. Of the eight components $A,\ldots,H$ that remain
after contraction, each projects with degree one to one factor
and is constant on the other. We adapt the collar constructions
of \cite[\S4]{S} and \cite[\S7]{Fold}, the equivariant averaging
of \cite[\S9.1]{Fold} and the use of an anticanonical divisor in
\cite[\S9]{K}. In the odd case \Sz{} pairs two punctured curves
to obtain the genus-three surfaces of \cite[\S8]{S}. Keeping
these curves separate in the symmetric case as well gives a
common adjunction argument.

\begin{lemma}\label{lem:twomarked}
Each of $M_{\rm e},M_{\rm o}$ admits a symplectic form $\omega$ and two
embedded symplectic surfaces $P,R$ of genus three with
\[
 P^2=R^2=0,\qquad P\cdot R=4,\qquad
 \int_P\omega=\int_R\omega=4 .
\]
On $M_{\rm e}$ the form may be chosen anti-invariant under interchange
of the copies. On $M_{\rm o}$ the surgery core is Lagrangian.
\end{lemma}

\begin{proof}
In this proof use $C,L$ for the proper transforms of the conic and the line
obtained by setting the two functions in \eqref{eq:pencils}
equal to $1/2$, respectively. Over the product of the pencil
parameters take the sum of the two area forms, each of integral
one. On the double cover pull it back and add
$\epsilon i\partial\bar\partial\|Y\|^2$, where $Y$ is the
fiber coordinate in $\mathcal O(1,1)$ with a Hermitian metric.
In fact the homogeneous double cover equation, in pencil parameters
$[T:H],[A:B]$ with $r=A/B$, is
\[
             Y^2=B\big((T+H)^2B+4THA\big).
\]
The perturbation is positive on the vertical direction, so for
small $\epsilon>0$ the form is K\"ahler on a neighborhood of the
cover in the line bundle. On each uniformizing ball at a node
the lift is semipositive and positive off the origin. Add
$\delta i\partial\bar\partial(\chi |z|^2)$ with an invariant
cutoff equal to one near zero. A small $\delta>0$ gives positivity
on the ball, since the transition annulus is compact.

At the crossings of the divisor, at the marks, and at $C\cap L$,
use coordinates making the branches axes. The form can be made
standard on smaller balls. Indeed, subtract the constant and linear
terms of a local potential and interpolate to a positive diagonal
quadratic using a cutoff in $\log |z|$. The error in the convex
combination of the complex Hessians is bounded by a constant times
the first two derivatives of that cutoff in the logarithmic variable.
A long interval makes the error arbitrarily small. Use invariant
potentials at the nodes. All corrections are exact, including on
an orbifold branch by lifting to the ball. Each of the eight faces
has base area one, since its component has degree one over one
parameter and zero over the other. Both $C$ and $L$ have area two,
since the degree of either pencil on a fiber of the other is two.

In a normal coordinate $z$ keep $\phi=\arg z$ at $\rho=|z|^2/2=0$.
This replaces the divisor by its circle faces. A neighborhood of
a component has form $\sigma+d(\rho\alpha)$, where $\sigma$ is the
base area form and $\alpha$ is a connection equal to $d\phi$ in
the product charts. To see this, identify the symplectic normal
planes, fixing those charts. The difference of the two forms has a
primitive vanishing on the zero section, obtained by contracting
the fibers radially. Moser's argument on a smaller neighborhood
gives the stated normal form. At a crossing the form is
$\sum dp_i\wedge dq_i$ in the angles and dual radial variables.
At an index-two point the simultaneous half-turn acts freely on
the angular torus even at the corner, so the calculation descends.

Give the two blocks opposite signs. For the paired faces first
match the marked disks by the base maps and take the fiber
rotation constant there. For $M_{\rm o}$ this is already prescribed.
For $M_{\rm e}$ move the marks by isotopies supported in the interiors
of the faces, carrying the curves and the form along. On a face
paired with its copy place the mark at a fixed point of the base
reflection off the seams. Such points occur on each of the two
vertical reflections, on the circular reflection and on the
oval of the last fold. In a local invariant disk the reflection
is linear in coordinates from an invariant metric. The fiber
rotation there is constant up to a change of frame. Indeed, its
value at the center is $0$ or $\pi$ and the difference admits an
odd real lift, half of which gives the frame change. Choose the
disk coordinates and frame when transporting the marks. These
choices are realized by isotopy of a disk and rotation of its
normal planes, extended over a slightly larger disk.

At each cuff use $p_2$ on $p_1=0$ as the inward coordinate.
Thus the base area form there is $dp_2\wedge d\psi$. Identify
equal values of $p_2$ before matching the base forms. This
matters when a smooth cuff is paired with a cuff at a contracted
diagonal. On truncated collars the change from the original
radial parameter is increasing. Extend it across a slightly
larger collar by interpolating increasing interval maps, leaving
the angles unchanged. On paired copies transport the choices
by interchange. At a self-pairing use the same parametrization
on each orbit of cuffs.

For a face map over $h$ of sign $s$ the required area identity
is $h^*\sigma'=s\sigma$. The two positive forms agree near the
cuffs and marks in product coordinates and have equal integral.
Their difference therefore has a compactly supported primitive in
the connected remaining surface. Moser's argument gives the identity
after a relative isotopy. For a reflection paired with itself,
conjugate it by the isotopy taking $(\sigma-h^*\sigma)/2$ to
$\sigma$, lifting the conjugacy to the circle bundle. For the
joined face do this after identifying the two cuffs. The areas
on that base agree across the seam by the product coordinates.
Use the same choices on the two copies in the symmetric case.

Here is the matching on the whole collar. At a cuff write
$q=(\phi,\psi)^t$ and let the angular map have linear part
$A=\left(\begin{smallmatrix}-s&j\\0&s\end{smallmatrix}\right)$.
Its extension $p'=s A^{-t}p$ gives
$p'_1=-p_1$ and $p'_2=p_2+sj p_1$. Put
\[
 u=p_1,\qquad y=p_2-bp_1,\qquad
 \alpha=d\phi+b\,d\psi,\qquad b'=-b-sj .
\]
Then $y'=y$, $u'=-u$ and the circle map pulls $\alpha'$ back
to $-s\alpha$. One can take $b=-sj/2$ on both sides. In these
coordinates the form before the sheet sign is
$dy\wedge d\psi+d(u\alpha)$. Extend the connections by transport
on paired faces and by averaging on self-paired faces, keeping
the product connections at the marks. Over the whole face use
$\sigma+d(u\alpha)$. This model agrees with the given form up to
a collar diffeomorphism fixed on the face and in the prescribed
product regions. Indeed take a collar with the indicated transverse
coordinate near its ends. The restrictions of the forms to the
face agree, and both pair the circle direction with an inward
transverse vector with the same sign. Their convex interpolation
is nondegenerate near the face. Integration in the collar direction
gives a primitive of the difference vanishing on the face and in
the product regions, so the same Moser argument applies.

For the two joined cuffs the intervening transverse changes have
the form $(u,v)\mapsto(u,ku-v)$ in the adjacent corner charts.
The sectors on the two sides give a half-plane with boundary $u=0$.
Thus the last face has a smooth collar to which the argument
applies. At the genuine corners the one-turn calculation gives a
disk with the product form in its angular and dual coordinates.
In particular the center torus is Lagrangian. The symmetric choices
make the interchange anti-symplectic. For the second gluing the
last shear adds a function of $p_1$ to $q_1$ on the upper half
annulus and is the identity on the lower half. It preserves the
form and the incoming core is Lagrangian. All base isotopies above
extend over the face collars. The symplectic construction therefore
uses the prescribed smooth gluings up to diffeomorphism.

Finally puncture the copies of $C,L$ at the four marks on each
and pair their boundary circles by the face maps. With superscripts
denoting the copies, the two resulting surfaces are
\[
\begin{array}{c|cc}
 & P & R\\ \hline
 M_{\rm e} & C^+\cup(-C^-) & L^+\cup(-L^-)\\
 M_{\rm o} & C^+\cup(-L^-) & L^+\cup(-C^-).
\end{array}
\]
All the identifications in each entry are understood, including
the pairs of circles joined within a single piece. Each entry
has a pairing between copies, hence is connected. It has Euler
characteristic $-4$. In the marked charts these surfaces are
normal disks joined at $u=0$, so they are symplectic and their
areas add. To compute the normal Euler numbers choose nonzero
base vectors matched by the differential at each pair of marks.
In the product charts they are constant around the normal circle,
so extend over the removed disks. The squares therefore add and
are zero, since $C,L$ are pencil fibers. The two positive
intersections in each copy persist, giving the stated pairing.
\end{proof}

\begin{lemma}\label{lem:twodegrees}
Both forms have $K_\omega=[\omega]=\operatorname{PD}(P+R)$
in real cohomology. Neither oriented manifold is diffeomorphic to
a standard sphere bundle over the sphere.
\end{lemma}

\begin{proof}
Simple connectivity and Euler characteristic four give $b_2=2$.
Thus $P,R$ are a rational basis. Adjunction evaluates $K_\omega$
on each surface as four, proving the equality. In particular
$K_\omega\cdot[\omega]=8$. This contradicts the classification
of ruled symplectic four-manifolds \cite[Theorem~1.1]{LM} on
either standard bundle. Indeed on the product, after reversing both
factors if necessary, the class has positive periods $a,b$ and the
product form has canonical pairing $-2(a+b)$. On the one-point
blowup the class is characteristic, so has nonzero exceptional
period. Changing signs on the two summands by complex conjugation
as needed puts it in the form $aH-bE$ with $a>b>0$, where $H,E$
are the line and exceptional classes. A K\"ahler blowup form in
that class has canonical pairing $-3a+b$. In either case cohomologous
symplectic forms on the standard ruled manifold are carried one to
the other by a diffeomorphism.
\end{proof}

\begin{proof}[Proof of the construction theorem]
Theorem~\ref{pole} and \eqref{eq:change} give the two descriptions
of the block. Theorem~\ref{thm:D} gives the gluings.
By Lemmas~\ref{lem:oddgroup} and~\ref{lem:evengroup} the closed
manifolds are simply connected. The two surfaces of
Lemma~\ref{lem:twomarked} span an indefinite plane. As $b_2=2$,
the intersection forms are indefinite and unimodular. The first
is even by the involution argument. The second is odd since its
exterior admits no spin structure. Thus the forms are the
hyperbolic plane and $\langle1\rangle\oplus\langle-1\rangle$.
The Kirby--Siebenmann invariants vanish by smoothness. Freedman's
classification \cite{Freedman} gives the homeomorphisms.
Lemma~\ref{lem:twodegrees} rules out oriented diffeomorphisms.
Both standard bundles admit orientation reversing diffeomorphisms,
by reflection on one factor or interchange of the two summands.
\end{proof}

\subsection*{The height framing}

For completeness we record the framing of the fixed torus of
$M_{\rm e}$. Over the oval of the joined face let $e$ be the positive
circle direction. At its continuation through $H_3$ use the
opposite circle direction on the opposite sheet. Indeed, changing
from $H_2$ through $H_0,H_1$ to $H_3$ has angular linear part
\[
 \begin{pmatrix}0&1\\1&0\end{pmatrix}
 \begin{pmatrix}1&0\\0&-1\end{pmatrix}
 \begin{pmatrix}0&1\\1&0\end{pmatrix}
       =\begin{pmatrix}-1&0\\0&1\end{pmatrix}.
\]
The signed dual map fixes the first transverse coordinate. At
the seam of $H_2$ both the circle direction and the first
transverse coordinate are preserved. The fixed torus is
Lagrangian by anti-invariance. A normal displacement to its
positive height side satisfies $\omega(N,e)>0$, by the collar
formula with the sheet sign. Such sections are homotopic through
nonzero normal sections, since this inequality defines a half-plane
in each normal fiber. Under the identification of the normal
bundle with the cotangent bundle of the torus they include the
constant angular covector in a product trivialization of its
circle fibration. Thus the positive height push-off represents the Lagrangian
framing. This homotopy class is unchanged by the choice of
connection and the collar isotopies transporting the marked
fiber and the positive height direction.

\section{Comparison of the marked gluings}\label{sec:comparison}
\begin{comparison}
For the tubular charts, framings and profiles fixed in
\S\ref{sec:mix}, the oriented smooth manifold $M_{\rm e}$
with its involution is Kronheimer's $N_0$ with copy exchange.
For each choice of the marked maps in \cite[\S3]{S}, use those
same relative maps in column $S$. Then $M_{\rm o}$ is
\Sz{}'s $X_1=Y_0$.
The families of Theorem~\ref{thm:B} give, in order, $N_n$ for
$n\ge0$, $Y_n$ for $n\in\Z$ and $X_j$ for $j\ge1$.
\end{comparison}

\subsection*{The symmetric charts}
Use $[T:V:H]=[t:v:1]$ and keep the vertices in the order
of \S\ref{sec:mix}. In the raw frames take the radial scales
and cutoff functions of \cite[\S\S5.2--5.5]{K}, with
$h=L/1000$, $R_{\rm in}=30h$ and $R_{\rm out}=40h$
as in \cite[Appendix~A]{K}. We use the tubular charts $\Psi_D$
of that appendix to identify the two truncated blocks.

First compare the whole normal frame. Write $\kappa_{\rm A}$
for the function of \cite[Appendix~A]{K}. Its quotient by $1-w$
equals one off three disjoint disks. In the coordinates
$w,w-1,1/w$ take disks of radius $1/40$. On them the quotient
has the respective expressions
\[
 1+\frac{\eta_0w}{1-w},\qquad
 \left(1-\tfrac12\eta_1(1-w)\right)^{-1},\qquad
 1+\frac{\eta_\infty}{w-1},
\]
where each $\eta_i$ is the corresponding cutoff, between zero
and one. All three lie in the right half-plane. Their principal
logarithms agree with $\log R_i$ near the centers and vanish
near the outer boundaries. Subtracting the exponent in
\eqref{eq:relativeframe}, with $\xi_i$ supported in these disks,
therefore gives a single logarithm of
$\kappa_{\rm A}/\kappa_K$ vanishing at all the cuffs. This is
where a comparison of the three degrees alone would not suffice.

Keeping $n,w$ fixed, multiply the raw coordinate $p$ on $G$ by
$\kappa_K(w)/\kappa_{\rm A}(w)$ and on $H$ by
$\kappa_{\rm A}(1/w)/\kappa_K(1/w)$. The logarithm gives an
isotopy of the tubes, fixed near the corners. To extend over
the block, cut off its generating vector field outside a larger
tube. Use the same isotopy on both copies. We may consequently
use the literal frame of \cite{K} in the rest of the comparison.

We next compare transverse
coordinates. The logarithm of the normal radius is a collar
parameter. At a triangle the three rays in the log-radius
chart and the three in the signed dual chart have the same
cyclic order and positive successive determinants. A linear
orientation-preserving map matches them. Indeed the third ray
in each chart is spanned by a negative combination of the
first two, so one need only rescale the first two vectors.
Transport this choice to the exchanged triangle.

There are also two invariant quadrangles. At $B2$ the two
signed log radii are reflected by $(x,y)\mapsto(-x,y)$, as in
the dual chart. For the last quadrangle start instead at $G1$.
With $z=z_1(w)$, the signed radii on the first sector are
\[
       x=\log|n_G|=\log|p_G z|+3L,\qquad
       y=\log|n_F|=\log|z|+L .
\]
Continue them with signs across the two walls. Near this cuff
$z\mapsto-\bar z$ under the fold, so interchange acts by
$(-x,y)$. In the dual chart at $G1$ the angular winding is
two, giving the reflection $(p_1,p_2)\mapsto(-p_1,p_2-2p_1)$.
An equivariant change between the two charts is
\[
             p_1=x,\qquad p_2=y+x-\varphi(x),
\]
where $\varphi$ is smooth and even, $\varphi(0)=0$ and
$\varphi(x)=|x|$ outside a small interval about zero.
Its Jacobian is one. The fixed diameter is unchanged and the
two rays of $y=0$ go to $p_2=0$ and $p_2=2p_1$ off a small
central disk. Use the whole change of coordinates inside this
disk, where there is no need to preserve the individual sectors.

On the ray collars match the inward parameters as in
Lemma~\ref{lem:twomarked}. To join these choices on an annulus,
first match the circle of directions using increasing interval
maps between consecutive rays and then match the radial
parameters along the rays. Each interpolation is between
increasing maps in a single variable. On invariant charts make
the choices on a half-disk, using product collars along its
fixed diameter, and extend by reflection. All these changes
keep the torus angles fixed. In particular the boundary of a
transverse disk acquires no turn in the torus.

The ordinary faces have precisely \eqref{eq:Kactual} in the
$n,w$ charts of \cite[(5.5)]{K}. Take $a_0=\alpha$ and
$\beta(x)=\tau(2\pi x)$ in the notation of \cite[\S5.4]{K}.
Invariance of $n e^{\pi i a_0(t)}$ under the seam gives
\eqref{eq:fullfold}, which is \cite[(5.6)--(5.7)]{K} on the
entire overlap.
At the puncture, $q_1=z_1(w)=0$ gives $w_3=-1$ in the opposite
$H_3$ chart by \cite[\S5.4]{K}, so the fixed curve continues
through an ordinary point of that chart.

We describe the cap identification to include the involution.
The first four cycles of column $K$ correspond, in order, to
$(\mathrm I,1),(\mathrm{II},1),(\mathrm{II},2),(\mathrm I,2)$,
where the second entry labels the copy of the cap. Indeed the
corners $1C1,1A1,2A1,2D1$ occur in that order, with $2D1$
adjacent to $2C1$.
At $V_3\cap V_1$ for type I or $V_0\cap V_2$ for type II take
\[
 (k_1,k_2)=e^{2L/3}(p,z_1(w)),\qquad
 R(k)=\max_i|\log|k_i|| .
\]
On the other two sectors use the coordinates transported from
this one. Explicitly, for $\epsilon=e^{-L}$, the coordinates
$\epsilon^{2/3}(k_1,k_2)$ there are
\[
\begin{array}{c|cc|l}
 &D&D'&\multicolumn{1}{c}{\text{coordinates}}\\ \hline
 \mathrm I&V_0&H_1&(-\epsilon/p,\epsilon^2/(p^2z_0(w)))\\
           &V_3&H_0&(-\epsilon/\bar p,-\overline{z_0(w)})\\
 \mathrm{II}&V_2&H_3&(-\epsilon/\bar p,-\epsilon^2/(\bar p^2\overline{z_0(w)}))\\
           &V_1&H_3&(-\epsilon/p,-z_\infty(w)).
\end{array}
\]
The two opposite-copy rows use
$z_1(1-\bar w)=-\overline{z_0(w)}$. For $V_2,H_3$ the further
change through the diagonal sends $z$ to $p^2/z$. In the two
same-copy rows we use $z_1(1/(1-w))=z_0(w)$ and
$z_1(1-1/w)=-z_\infty(w)$. These are exactly the transitions
of \cite[(5.8)]{K}. Retain
$\log|n|>-h$ and $R(k)>R_{\rm in}$ where defined and attach
$R(k)<R_{\rm out}$ on the common annulus. After the transverse identifications just described, the
identity in the raw block and cap coordinates intertwines
copy exchange. This identifies the smooth gluing of
\cite[Proposition~3.1]{K} before performing any surgery.

\subsection*{The marked second gluing}
On the second pair of blocks the two marked curves of
\cite[\S2]{S} are the separate fibers $P=1/2$ and $Q=1/2$
of \eqref{eq:pencils}. To pass to our numbering interchange
cuffs 1 and 2 in the face table following Figure~2 of
\cite[\S3]{S} on every face, both in source and in target. For example row 6 changes from $210$ with triple
$(0,-1,1)$ to $102$ with triple $(0,1,-1)$. This conjugation
on the seven permutations gives the right column of our face
table. The normal windings in that order are the second line
of the table in \S\ref{sec:face}. The joined row sends
$(T,B)$ to $(-T',B'-T')$. The six true cycles give \cite[(3.3)]{S}. Fix also the
trivializations over the seams, the germs on the marked disks
and the maps between the cuffs, including the relative phase
lifts. Apply Theorem~\ref{thm:D} to these particular maps. Using
only the cuff permutations and windings here would lose the
data entering \eqref{eq:kappa}. The sector charts use
the same angular and dual changes as \cite[(4.5)--(4.9)]{S},
with $C_2$ the third orbit. Finally \eqref{eq:outer} with the
cutoff of \cite[(7.2)]{S} is the full attaching map there.
In particular the comparison uses the meridian determined by
the relative maps, even when $\kappa\ne0$.

\subsection*{The two directions on the fixed torus}
We recover the linking number of \cite[(10.1)]{K} using the
same argument function as in Lemma~\ref{lem:evengroup}.
Let $C$ be the exterior of the fixed torus in $M_{\rm e}$.
Follow the oval in the direction of increasing $x$ on $G$ at
constant $\arg u$ in the invariant normal frame of
\eqref{eq:fullfold}. Continue on the opposite $H$ at constant
$-\arg n_3$ by $n_3=\bar u$ in \cite[\S5.4]{K}. Take $\ell$
to be the height push-off of this section, with no extra fiber
turn. A fiber turn would be invisible in $H_1(C)$ but would
change the marked slope. We show that
in $H_1(C)$ the circle fiber has class zero and
\[
                           [\ell]=2[m]
\]
for the meridian orientation specified below.

Use the isomorphism $H_1(C)\to\Z$ taking $m$ to one.
The block calculation through the vanishing of $a,b,c,d$ in
Lemma~\ref{lem:evengroup} still applies. Indeed the two copies
of $b$ agree by crossing $G$ off the oval, and the other relations
use only the vertex faces and the interiors of $F,E$. Thus the
circle fiber has value zero. The pole loops have the same value
$\theta$, since $r_+=r_-$. Use real crossing weights with the
arc integral $\theta\,df$ as before. Write $a_i$ for the weights
of $D\to A$. A parallel of the oval missing the puncture has
winding $(-1,2)$ on both sides of the fold. It evaluates to
$2\theta-a_i$, since increasing the radial coordinate across
the seam crosses $D\to A$. Thus $a_1=a_2=A_0$.

Removing the fixed arc splits the $H$ base into the inside and
outside of $|w|=1$. Let $h_{\rm in},h_{\rm out}$ be the weights
from copy one to copy two at the two parts of cuff one. The
second and third triangles still give $h_0-h_2=2A_0$ at cuffs
zero and two. The shift $-\nu/\pi$ changes from $-1/2$ to zero
on the inside and from $1/2$ to zero on the outside. Hence
\[
            h_{\rm in}-h_{\rm out}=2A_0+\theta .
\]
Put $w=\exp(L\tau+2\pi i x)$ on $G$. Let $z_R,z_L$ be the
weights from copy one to copy two near cuff one for $\tau>0$
and $\tau<0$, respectively. Follow the quadrangle
$(-4,-0,3,-7)$ on the two sides of the fixed set. The weights
in rows 3 and 4 are constant, since the argument shift is a
half-turn. Thus
\[
          z_R+h_{\rm out}=z_L+h_{\rm in}.
\]
Indeed, writing $q=z_1(w)$ on $G$ in copy one, the corresponding
point on $H$ in copy two has coordinate
$w_3=(2\bar q-e^{-2L})/(2\bar q+e^{-2L})$
\cite[\S5.4]{K}. For $\tau>0$ it is inside the unit circle,
so the inverse crossing of row 7 uses the outside in copy one.

Join the right side to the left along the arc $\gamma$ of
Lemma~\ref{lem:branchexterior} (Figure~3). Its radial winding across the seam is
zero, while that of its image under the fold is $-1$. Both
arguments increase by one turn. Crossing at either endpoint
therefore gives
\[
       \theta+z_L=z_R+\theta-A_0,\qquad
       \theta=-A_0 .
\]
Orient $m$ counterclockwise in the plane with coordinates
$(2\tau+\beta(x),r)$ at the oval near the puncture, taking
height $r$ positive into copy one. Its value is
$z_L-z_R=-A_0=1$.

Finally the part of the oval in $G$ contributes $2\theta-A_0$.
The two passages through $F\to E$ cancel. On $H$ the continuation
winds once positively around $|w_3|=1$. Indeed $q$ runs up the
imaginary axis through zero in the displayed change of coordinates,
and $w_3$ passes through $-1$ counterclockwise. For the endpoints take $|q|=e^{-L}$ on the $F\to E$ wall.
At $q=\pm i e^{-L}$ the displayed formula gives
$w_3=\bar w_G$. The two short arcs closing the punctures
therefore have equal angular length. In the oriented sum
their contributions to $df$ cancel, since the argument on
$G$ is that of $w_G$ and on $H$ that of $-1/w_3$.
On $H$ the
function $t=-1/w_3$ contributes $-\theta$. Thus $\ell$ has value
$\theta-A_0=2$, as claimed.

Orient the meridian $\mu$ downstairs by the squaring map on
normal disks and let $b$ be the projected longitude. The covering
takes $m$ to $2\mu$ and $\ell$ to $b$. By
Lemma~\ref{lem:branchexterior} both exterior groups are abelian.
Thus the homology calculation gives the peripheral relation
$b=\mu^4$ in $\pi_1(W)$ itself. This completes the calculation
of \cite[Theorem~4.1]{K} from the face maps.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
We use the slopes compared in \cite[\S9.5, Table~5]{AP}.
In the markings just established, corresponding to
\cite[(10.1)]{K}, set
\[
  (w,c)=(\ell-2m,m),\qquad (w',c')=(b-4\mu,\mu).
\]
These choices amount to $z_{\rm old}=e^{-4\pi iw}z$ and
$y_{\rm old}=e^{-8\pi iw'}y$, so the covering is still
$(z,u,w)\mapsto(z^2,u,w)$. Use $F=z^2-\rho^2u$ and coefficient $n$.
The involution on the tube is $(s,\xi,w)\mapsto(-s,\xi,w)$. It extends
freely there and commutes with the shear. The logarithm on the outer
collar can be chosen downstairs. Thus the quotient surgery has
coefficient $n$ on the section $y=\rho^2u$.

The new meridians are $c+2nw$ and $c'+nw'$. Keeping $u$ fixed,
the columns $(w,c+2nw)$ and $(w',c'+nw')$ in the original bases are
\[
  \begin{pmatrix}1&2n\\-2&1-4n\end{pmatrix},\qquad
  \begin{pmatrix}1&n\\-4&1-4n\end{pmatrix}.
\]
Precomposition on each cap by $(z,u,w)\mapsto(\bar z,u,-w)$ negates
both columns and commutes with the covering. We recover exactly
\cite[(10.4)]{K}, including the extension of the involution.

At \Sz{}'s corner $C_2$ take $\ell=-\mu(H_3^+)$ and
$u=\mu(H_1^+)$, with the dual change in $p$. Let $s_0$ be the disk meridian
at fixed angles and write
$[s_0]=\kappa[\ell]$ in $H_1(E)$ \cite[\S7]{S}. Put
$\lambda=s_0-\kappa\ell$ and $m=\lambda+\ell$. Then
$Y_0=X_1=E(m)$ and $Y_n=E(m+n\lambda)$
\cite[proof of Theorem~1.2]{S}. Take $c=m$, $w=-\lambda$.
The columns $m,-\lambda$ have determinant one in the basis $s_0,\ell$.
For degrees two and three the coefficients $n,-n$ give $2n-3n=-n$,
hence $c-nw=m+n\lambda$. For $X_j=E(s_0+(j-\kappa)\ell)$, $j\ge1$,
use $c=s_0$, $w=\ell$ and coefficients $\kappa-j,j-\kappa$.

This proves Theorem~\ref{thm:B} and completes the comparison.
In particular the argument compares each marked choice with its
counterpart. It does not identify different relative extensions
with one another or assert that the resulting symplectic forms
are symplectomorphic.
\end{proof}

\subsection*{Further braiding}
We have used the exponents $1$ and $-1$ on a bisection and a
trisection to change a meridian by a single turn. The calculation
of \cite[Lemma~10.1]{AAY} depends on the sheet numbers. The
exterior of the braid, on the other hand, can change with the
braid word. We now study what can be recovered from the exterior
and from its fillings.

\section{The exteriors of braided tori}\label{sec:further}

For the symmetric exterior we use Lemma~\ref{lem:branchexterior}
and for the second exterior Lemma~\ref{lem:oddgroup}.
Let $X=N_0$ or $Y_0=X_1$ and let $E$ be the exterior of the fixed
torus or the surgery core, respectively. The meridian $m$ generates
$\pi_1(E)=\Z$. We choose a basis of the torus whose Lagrangian
push-offs $v,\ell$ satisfy
\[
        [v]=[\ell]=q[m],\qquad q=2\ \text{for }N_0,\quad
        q=1\ \text{for }Y_0 .
\]
In the second construction $[\ell]=[m]$ by
Lemma~\ref{lem:oddgroup}. The constant momentum tori of the
incoming cap are Lagrangian. The shear \eqref{eq:outer} translates
their angles by functions of momentum and preserves both loop
classes. Adding a multiple of $\ell$ to a complementary direction
gives $v$. In the symmetric construction the calculation in
\S\ref{sec:comparison} gives $[\ell]=2[m]$ and the other circle
has image zero in the height framing. Adding $\ell$ to that
circle gives $v$.

For the rest of the paper use the new cap marking $c=m,\ u=v-qm,\
w=\ell-qm$. Thus $u,w$ are the zero-linking directions. In particular
$u$ here differs from the angular coordinate used in the proof of
Theorem~\ref{thm:B}.

Embed
$D^2_z\times S^1_u$ in $S^3$ with zero framing. For any oriented manifold homeomorphic to either sphere
bundle let $M$ denote the largest absolute small-chamber Seiberg--Witten
count over characteristic classes of square eight \cite[\S9.5]{AP}.

\begin{main}\label{thm:E}
For $d\ge2$ and $0<\rho<1$ let
$T_d=\{z^d=\rho^d u\}\times S^1_w$ and
$C_d=X\setminus\operatorname{int}\nu T_d$.
The tori are nullhomologous, $\pi_1(C_d)=\Z$, and for fixed $X$ the
oriented diffeomorphism type of $C_d$ determines $d$ without a boundary
marking. For the meridian $p$ and preferred longitude $L$ of the
braid closure in $S^3$, every filling $C_d(p+kL+aw)$, $k,a\in\Z$,
is orientation-preservingly homeomorphic to $X$ and
\begin{equation}\label{eq:M}
 M(C_d(p+kL+aw))=|1-qd(dk+a)|.
\end{equation}
In particular $M(C_d(p-L))=1+qd^2$. These fillings recover the
one-twist examples of \cite[\S9.5]{AP}. For fixed $X$ the $p-L$ fillings, as $d$
varies, are pairwise nondiffeomorphic as oriented manifolds, exotic, and
nonsymplectic in the given orientation.
\end{main}

\begin{proof}
Let $A$ be the axis. The braid $J=(\rho s,s^d)$, $|s|=1$, oriented by increasing $\arg s$, has winding
$d$ in the solid torus and is a $(d,1)$ unknot in $S^3$. Orient $A$
with meridian $u$ and preferred longitude $c$. In the link exterior,
\[
                     [c]=d[p],\qquad [L]=d[u].
\]
The outer boundary surjects onto $\pi_1(E)$ with kernel generated by
$u,w$. Van Kampen therefore kills $w$ and fills the axis meridionally,
leaving the unknot group generated by $p$. Since $p$ has infinite order,
the map $H_2(X)\to H_2(X,C_d)\cong\Z$ is zero. This is intersection
with $T_d$, so $[T_d]=0$ by unimodularity and simple connectivity.

The argument of $z^d-\rho^d u$ has degrees one on $p$ and zero on $u$,
hence zero on $L$. Subtracting $a$ times its normalized argument from
the circle coordinate removes $aw$ from the inner slope. By the
inverse boundary shear in Lemma~\ref{lem:cap} the new outer attachment
sends $c$ to $m+da\,w$. Filling $J$ along $p+kL$ gives $S^3$. In the
exterior of the remaining knot $A_k$ we have $[p]=-kd[u]$, so its
preferred longitude is $c+kd^2u$. Thus the knot exterior times a circle
is attached by
\[
       (L_{A_k},p_{A_k},S^1_w)\longmapsto
       (m+kd^2u+da\,w,\ u,\ \pm w).
\]
We choose the sign to reverse the boundary orientation. Apply \cite[Lemma~9.1]{AP}
first to $m+da\,w$ with longitude $w$. This preserves the oriented
homeomorphism type and lattice. Now use the marking $(m+da\,w,u,w)$,
a generator followed by two nullhomotopic directions. By
\cite[Theorem~1.2 and Lemma~9.1]{AP} the filled manifold is
orientation-preservingly homeomorphic to $X$ and its absolute counts
are those of $E(m+kd^2u+da\,w)$. The positive direction carried by
$E$ identifies the small chambers. There is one conjugate pair of
characteristic classes of square eight for the even form and two for
the odd form \cite[\S9.5]{AP}.

Choose one class from each conjugate pair of characteristic
classes of square eight on $X$. Write $A_i,B_i$ for its signed
counts in the small and the other chamber, respectively. Use the
homology orientations induced from $E$. In the notation of
\cite[Corollaries~9.5--9.6]{AP} the sums over extensions of the
restriction to $E$ on $E(u)$ and $E(w)$ are both $-qA_i$.
Indeed, apply Corollary~9.6 to $v$ and to $\ell$ separately with
reference meridian $m$. Both are primitive Lagrangian push-offs
and $e(X)=4$, $\sigma(X)=0$. Both longitude fillings have $b^+=2$.
The Morgan--Mrowka--\Sz{} formula \cite[Theorem~1.1, Remark~1.2]{MMS}
in the two corresponding chambers therefore gives, for $E(m+xu+yw)$,
\begin{equation}\label{eq:both}
 \big((1-q(x+y))A_i,\ B_i-q(x+y)A_i\big).
\end{equation}
Since $\max_i|A_i|=1$, substitution of $x=kd^2$ and $y=da$
proves \eqref{eq:M}.

It remains to recover $d$ from $C_d$. The linking equations give
$K_d=\ker[H_1(\partial C_d)\to H_1(C_d)]=\langle L,w\rangle$.
Put $\phi(L)=qd^2$, $\phi(w)=qd$. On slopes mapping to generators
write $f(s)=M(C_d(s))$. For $\alpha=\epsilon p+t$, $\epsilon=\pm1$,
$t\in K_d$, we have $f(\alpha)^2=(\epsilon-\phi(t))^2$. Thus
\[
 \frac{f(\alpha+b)^2+f(\alpha-b)^2-2f(\alpha)^2}{2}
        =\phi(b)^2,\qquad b\in K_d .
\]
The gcd of the two nonnegative square roots for any basis of $K_d$
generates $\phi(K_d)=qd\Z$, independently of $\alpha$. An oriented
diffeomorphism of exteriors preserves this integer. Indeed, after
isotopy to an affine boundary map, preservation of the meridian
up to sign suffices for extension. The linear part is a map of
the core torus together with an optional conjugation of the disk
and a rotation of the disk depending on the core point. Compare
\cite[Proposition~2.1]{FS} for invariants of torus pairs.

To identify the $p-L$ fillings, write $A=(s,0)$ and
$J=(\rho s,\sqrt{1-\rho^2}\,s^d)$ in the unit $S^3\subset\C^2$.
Off $z_1=0$ use coordinates $(s,\eta)\mapsto
(s\sqrt{1-|\eta|^2},s^d\eta)$. A disk diffeomorphism fixed near its
boundary interchanging $0,\sqrt{1-\rho^2}$, with $s$ unchanged,
extends by the identity and exchanges the two components preserving
oriented meridians and preferred longitudes.

In \cite[\S5.1]{AP} the axis coordinates are $U=\mu_A$, $z=-\lambda_A$.
The exchange takes $(p,L)$ to $(U,-z)$ and $(c,u)$ to the moving
component's longitude and meridian. Thus $p-L$ gives one positive
full twist on $\sigma_1\cdots\sigma_{d-1}$. With $\lambda_1=u$ and
$\lambda_2=w$ we obtain $Y_{-d^2}(T(d,d+1))$ relative to $E$ in
the notation of \cite[Proposition~9.4, \S9.5]{AP}. The counts $1+qd^2$
increase strictly and exceed the symplectic bound. Both standard
bundles have $M=0$.
\end{proof}

\subsection*{Different braids with the same filling}
For $\gcd(d,j)=1$, $j>1$, use the connected braid $z^d=\rho^d u^j$.
The argument shear of Lemma~\ref{lem:cap} gives $E(m+da\,w)$ for $p+aw$, independently
of $j$. The exterior group is now the group of the torus knot $T(d,j)$
by the same axis filling, as in \cite[Theorem~10.2]{AAY}. Its presentation
$\langle x,y\mid x^d=y^j\rangle$ follows by splitting along the
torus annulus. The quotient by the central element $x^d$ is
$\Z/d*\Z/j$, which is centerless. Its maximal finite subgroups have
orders $d,j$ by the free product normal form. Thus for fixed $d$ the
exteriors are pairwise nonhomeomorphic. Taking $a=-1$ gives $M=1+qd$.
The tori and the dual cores are distinguished by their exteriors.

\section{What the closed filling determines}\label{sec:compare}

\begin{main}\label{thm:F}
Put $n=d(dk+a)$ and $s=m+kd^2u+da\,w$. The oriented diffeomorphism
type of $C_d(p+kL+aw)$ determines $n$. The filling is diffeomorphic to $E(s)$
relative to $E$ exactly when $k=0$ or $(d,k)=(2,1)$. In all cases
the two closed manifolds become orientation-preservingly diffeomorphic
after one connected sum with $\CP^2\#\overline{\CP}^{\,2}$.
\end{main}
\begin{proof}
For each conjugate pair of square-eight classes denote the small and
opposite chamber counts by $S_i,O_i$. Consider the number
\begin{equation}\label{eq:signed}
        R_i=\frac{1+|S_i|^2-|O_i|^2}{2}.
\end{equation}
An orientation-preserving diffeomorphism preserves the small chamber
and permutes the pairs. Neither a choice of homology orientation nor
a choice between conjugate structures enters \eqref{eq:signed}.

For $X$, on the canonical pair $(|A_i|,|B_i|)=(1,0)$. Indeed, take
the sign $-K_\omega$ and the forward cone containing $[\omega]$.
Since $K_\omega\cdot[\omega]>0$, the negative chamber is small.
In the conventions of \cite[Theorem~2.2, Lemma~3.3(1)]{LL} its count
is one and the negative count minus the positive count is one.
In the even case there is only one pair. In the odd case $X$ is
minimal since $K_\omega=[\omega]$ pairs positively with every
symplectic sphere, whereas adjunction gives $-1$ on an exceptional
sphere. The other pair has small count zero by
\cite[Lemma~3.2]{LL}, as in the proof of \cite[Theorem~1.3]{AP},
so its opposite count has absolute value one.

Apply \eqref{eq:both} to $s$. The absolute counts are unchanged
under the knot replacement by \cite[Theorem~1.2]{AP}. Thus on the
canonical pair transported from $X$ the two absolute counts are
$|1-qn|,|qn|$, and on the remaining pair, if present, they are $0,1$.
In particular, choosing \emph{any} maximizer of the absolute small
count gives
\[
                       R_i=1-qn.
\]
This includes $qn=1$, when all small counts vanish. Parity determines $q$.
The same proof gives $1-q(x+y)$ on a maximizing pair for every direct
filling $E(m+xu+yw)$.

Under the interchange in Theorem~\ref{thm:E} the slope after removing
$aw$ is $U-kz$. Thus the braid acquires $-k$ full twists. The attached
piece is the exterior of $T(d,1-dk)$ crossed with a circle and its
preferred longitude goes to $s$. If $|1-dk|=1$ it is a torus cap
with this meridian. Otherwise the two exceptional orders are $d$ and
$|1-dk|$. Indeed the circle action
$(z,u)\mapsto(e^{i\theta}z,e^{id\theta}u)$ has regular slope $L+dp$
on the inner boundary. Its distance from $p+kL$ is $|1-dk|$.
Killing the regular fiber and the product circle gives
$\Z/d*\Z/|1-dk|$, a nonabelian quotient, whereas a torus cap has
group $\Z^2$. This proves the relative assertion, even for
homeomorphisms of pairs in the negative direction.

It remains to compare the stabilized manifolds. Change the knot to
the unknot by crossing changes. A crossing circle bounds a disk
meeting the knot twice with opposite signs. Its linking number with
the knot is zero, so the preferred longitude and meridian are
unchanged by the unit surgery. All intermediate four-manifolds
are simply connected, since the knot meridian and the extra circle
map to $u$ and $\pm w$, which are trivial in $\pi_1(E)$.

We use the product trace of \cite[\S2.5, (10)]{AP}.
Here is the local argument, which we will also use in
Lemma~\ref{lem:plane}. Cross the four-dimensional trace of a
single crossing change with the extra circle and use the product
cobordism on $E$. The part added to the incoming collar is
\[
   D_a^2\times D_b^2\times S^1,\qquad
   \text{attached along }\ \partial D_a^2\times D_b^2\times S^1 .
\]
Divide $S^1$ into two closed arcs $I,J$ with common endpoints.
The part over $I$ is a five-dimensional two-handle, with normal
disk $D_b^2\times I$. The part over $J$ now attaches along
$\partial(D_a^2\times J)\times D_b^2$, so it is a three-handle.
Reading backwards starts with $J$ and interchanges $a,b$.
Thus the same intermediate four-manifold is obtained by surgery
on a framed circle at either end.

Both circles are nullhomotopic and hence isotopic into balls
by general position. In $S^4=\partial(D^2\times D^3)$ surgery
on the standard circle replaces $S^1\times D^3$ by a second
$D^2\times S^2$. The two framings give the two clutching
classes in $\pi_1(\mathrm{SO}(3))$. Thus in a ball the operation
adds either $S^2\times S^2$ or the twisted bundle
$\CP^2\#\overline{\CP}^{\,2}$ by connected sum.

To determine the parity, tube together the two intersections
of the crossing disk along the knot. The resulting oriented
surface in the knot exterior induces the zero framing on the
crossing circle. Capping it with the two-handle core in the
four-dimensional trace gives a surface of square $\pm1$.
The extra circle adds a trivial normal line, so the
five-dimensional cobordism is nonspin. From the intermediate
level only three-handles remain on either side. A spin structure
there would extend over all of them. Thus the intermediate
level is nonspin, forcing the twisted summand at a spin end.

At a simply connected nonspin end, universal coefficients and
the Hurewicz isomorphism give a sphere map on which $w_2$ evaluates
nontrivially. The framing argument in the proof of
Lemma~\ref{lem:plane} then interchanges the two framings by an
isotopy of the circle. We can therefore use the twisted bundle
on both sides of each crossing change. Composing the resulting
diffeomorphisms requires only this one stabilization.
\end{proof}

\noindent\emph{An example with three strands.}
For a prime $P>3$ take $d=3$, $k=-1$, $a=P+3$. The knot is always
$T(3,4)$, whereas $n=3P$ and $M=3qP-1$. This gives infinitely many
exotic smoothings in each parity, nonsymplectic in the specified
orientation. In the fixed zero-linking basis a pure full twist
construction on $D\ge2$ strands contributes $-D^2j$ to $n$
\cite[Proposition~9.4]{AP}. Even with another zero-linking direction
the contribution is a multiple of $D^2$. Our parameters are squarefree.
They are also odd, excluding Kronheimer's parameters $2j$, and positive,
excluding \Sz{}'s $Y_j$ for $j\ge0$, whose parameter is $-j$.
The sign in \eqref{eq:signed} matters. For instance, in the odd
case $n=2$ gives $R_i=-1$ although $M=1$.

For any $n$, direct fillings with $x+y=n$ still have the same two
counts. In particular for $p-L$ we have not distinguished the
closed manifold from $E(m-d^2u)$, nor proved it diffeomorphic to it.
A diffeomorphism would have to move the indicated copy of $E$.

\section{Braiding in a longitude filling}\label{sec:longitude}

In the simply connected examples the knot longitude maps to a
generator of $\pi_1(E)$. We now interchange the roles of this
longitude and the product circle. The resulting longitude filling has meridian
$-w$, the slope occurring in the proof of \cite[Theorem~1.2]{S}.

Use \Sz{}'s exterior and put $V=E(w)$. For a knot $K\subset S^3$
replace the cap by $(S^3\setminus\operatorname{int}\nu K)\times S^1$,
sending the preferred longitude, meridian and circle to $(w,u,\pm m)$,
with sign chosen to reverse the boundary orientation. Denote the result by $V_K$.

\begin{main}\label{thm:G}
The manifolds $V_K$ are orientation-preservingly homeomorphic to $V$
and have fundamental group $\Z$. If $\Delta_K\ne1$, the oriented
diffeomorphism type of $V_K$ determines the normalized Alexander
polynomial without a marking. In this case $V_K$ is distinct, up to
oriented diffeomorphism, from every torus filling of the two original
exteriors and of the $C_d$ in Theorem~\ref{thm:E}. Three-strand braids
give infinitely many pairwise distinct nonsymplectic examples in this orientation.
\end{main}

\noindent\emph{The braid description.}
Take a closed disk braid representing $K$, together with its axis,
and cross the link exterior with a circle. It is the complement of
a multisection and a section in $T^2\times S^2$ as in
\cite[\S5.1]{AP}. At the multisection attach $E$ as above.
At the section fill the axis along its meridian. This puts back
the solid torus about the axis, leaving precisely the knot exterior
times the circle on the other side of $E$. In particular the knot
may be varied with the direct slope $w$ fixed.

We first record a calculation which also applies to the braided
exteriors. For $D=E$ put $\mu=m$, and for $D=C_d$ put $\mu=p$.
Let $b$ be a primitive class in the kernel of
$H_1(\partial D)\to H_1(D)$. By van Kampen these are exactly the
slopes for which the fundamental group of $D(b)$ is infinite cyclic.
Write $t_b$ for the Poincar\'e dual of the core of this filling.
By a basic class in what follows we mean a characteristic class of
square eight with nonzero Seiberg--Witten count.

\begin{lemma}\label{lem:lines}
The core of $D(b)$ is primitive and $b^+=b^-=2$.
All basic classes belong to $t_b^\perp$. On each affine line
parallel to $t_b$ sum the signed counts. The maximum $H(D,b)$
of the absolute values of these sums is
\begin{equation}\label{eq:H}
 \lim_{r\to\infty}\frac{M(D(\mu+rb))}{r}
 =\begin{cases}
 q|x+y|& D=E,\quad b=xu+yw,\\
 qd|dk+a|&D=C_d,\quad b=kL+aw .
 \end{cases}
\end{equation}
\end{lemma}
\begin{proof}
We have $e=4$, $\sigma=0$ and $b_1=1$. Since $b$ bounds in $D$, the map
$H_2(D(b))\to H_2(D(b),D)=\Z$ is onto. This map is intersection
with the core, which has square zero. The groups $H^2$ in
question are torsion free since the first homology groups are free.
Adjunction gives perpendicularity to $t_b$.

Lift a basis of $H_2(D(\mu))$ to $H_2(D)$. Such lifts exist since
the meridian of the cap generates $H_1(D)$. Their images span a
unimodular summand $P$ of $H_2(D(b))$, perpendicular to the core.
The orthogonal complement of $P$ has rank two and contains the
primitive core. Thus $t_b^\perp/\Z t_b$ identifies with the lattice
of $D(\mu)$, using Poincar\'e duality. In particular its real form
has signature $(1,1)$.

A characteristic class of square eight perpendicular to $t_b$ projects
to a characteristic class of square eight on $P$. Conversely, choose
a dual to the core in $P^\perp$. The square of this dual fixes the
parity of the coefficient of $t_b$ in a characteristic lift. All lifts
then differ by multiples of $2t_b$. By the cohomology sequence of
the pair, $\Z t_b$ is exactly the kernel of restriction to $D$.
Consequently one line of characteristic classes gives exactly one
set of extensions of a restricted $\operatorname{Spin}^c$ structure.

For each square-eight class on $D(\mu)$, let $A$ be its small count
and $D'$ the corresponding extension sum on $D(b)$. The count on
$D(\mu+rb)$ is $A+rD'$ in compatible homology orientations
\cite[Theorem~1.1]{MMS}. The maximum is over finitely many classes,
since the unimodular plane is either hyperbolic or diagonal of
signature zero. Divide by $r$ and pass to the limit. Equations
\eqref{eq:both} and \eqref{eq:M} give \eqref{eq:H}.
\end{proof}

One consequence concerns cancellation in the simply connected case.
No primitive kernel direction $a$ on $\partial D$ bounds a properly
embedded smooth disk in $D$ with the product framing. In fact choose
a complementary kernel direction $b$ with $H(D,b)\ne0$. This is
possible by adding multiples of $a$ to a complement in \eqref{eq:H}.
Such a disk would compress the core of $D(b)$ along $a$ to a
homologous smooth sphere. The sphere is essential and has square
zero, contrary to adjunction since $b^+=2$ and at least one of the
extension sums is nonzero. This also excludes the direction $u-w$,
on which the linear term of the direct formula vanishes.

\begin{lemma}\label{lem:two}
For \Sz{}'s exterior, if $b=xu+yw$ and $|x+y|=1$, the only
square-eight basic classes on $E(b)$ are the canonical class and
its negative. Both counts have absolute value one.
\end{lemma}
\begin{proof}
Reverse $b$ if necessary so that $x+y=1$. Then
$-b=m-(xv+y\ell)$ is a Luttinger slope for a primitive direction.
The surgery leaves the form outside the neighborhood unchanged
and the new core Lagrangian \cite[\S2.1]{HL}. Let $\omega$ be
the resulting form and $\mathcal K$ its canonical class.

The equality $K_X=[\omega_X]$ of Lemma~\ref{lem:twodegrees}
is useful here. The restrictions of the new canonical and symplectic
classes to $E$ agree with those of the old ones. Hence
\[
 \mathcal K-[\omega]\in\mathbb R t_b,\qquad
 \mathcal K\cdot t_b=[\omega]\cdot t_b=0,\qquad
 \mathcal K\cdot[\omega]=\mathcal K^2=8 .
\]
For a basic class $B$, the images of $B,\mathcal K$ in
$t_b^\perp/\mathbb R t_b$ both have square eight. In a plane of
signature $(1,1)$ their pairing has absolute value at least eight.
Thus $|B\cdot[\omega]|=|B\cdot\mathcal K|\ge8$. Taubes's inequality
and its equality case \cite[Theorem~4.3]{Ni} give the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:G}]
The meridian of $K$ dies in $E$, so van Kampen kills the knot
group and leaves the product circle, identified up to sign with $m$.
There is a degree-one map $V_K\to V$ equal to the identity on $E$.
Indeed, on the knot exterior take a map to the solid torus extending
the boundary identification. Its circle coordinate extends by
abelianization and its disk coordinate by contractibility. Take the
product with the prescribed map of the extra circle.

This comparison induces an isomorphism on fundamental groups.
Above the two caps the universal covers are the knot exterior and
the solid torus, respectively, crossed with $\mathbb R$. The lifted
map there induces an integral homology isomorphism. It is the
identity over $E$ and on the common boundary. Mayer--Vietoris
and Whitehead's theorem give a homotopy equivalence, hence an isometry
of the equivariant intersection forms over $\Z[\Z]$. The
Stiefel--Whitney types agree and the Kirby--Siebenmann invariants
vanish. Apply \cite[Theorem~A, $B(0)=\Z$]{HKT} to obtain the
oriented homeomorphism.

Write $t=t_w$ and denote the canonical class of $V$ by $\mathcal K$.
Use the comparison map to identify cohomology. The class $t$ is
represented dually on either side by a parallel torus in the collar
of $E$. Write $\mathcal S_8$ for the group ring sum of the signed
counts with exponents the characteristic classes of square eight.
By Lemma~\ref{lem:two} and the Fintushel--Stern formula \cite{FSK},
\begin{equation}\label{eq:alex}
 \mathcal S_8(V_K)=
 \big(\epsilon_+ e^{\mathcal K}+\epsilon_- e^{-\mathcal K}\big)
                        \Delta_K(e^{2t}),\qquad \epsilon_\pm\in\{1,-1\}.
\end{equation}
Here we use the essential torus formula \cite[\S4, (6)]{Ni},
valid without simple connectivity of the complement. Indeed $b^+=2$
and a real class evaluating once on the core is nonzero on the
separating three-torus. This gives the common direction for torus
gluing. The class of the product of the knot meridian and circle
is the old core up to sign. Adjunction puts every contributing
class in $t^\perp$, where translation by $2t$ preserves squares.
Thus one may take the square-eight part of the formula, without a
simple type hypothesis.

Suppose $\Delta_K\ne1$, with the symmetric normalization
$\Delta_K(1)=1$. There are at least two terms. The support in
\eqref{eq:alex} spans the plane $\mathbb R\mathcal K+\mathbb Rt$,
whose radical is precisely $\mathbb Rt$. The integral lattice on
this line determines $t$ up to sign. Read the coefficients along
either of the two parallel lines with step $2t$. Changing the origin
or reversing $t$ changes a Laurent polynomial by a monomial or
inversion. The normalization recovers $\Delta_K$. Thus the oriented
smooth manifold determines both the line $\Z t$ and the
polynomial without a choice of boundary coordinates.

Under a putative oriented diffeomorphism to $D(b)$ the core dual
pulls back to an isotropic vector orthogonal to $\mathcal K$ and
$t$. In $\mathcal K^\perp$ of signature $(1,2)$ any isotropic
vector perpendicular to $t$ is parallel to $t$. Primitivity thus
gives $\pm t$. The two signed sums have absolute value one by
\eqref{eq:alex} at $\Delta_K(1)=1$. Lemma~\ref{lem:lines} rules
out every $C_d$ and Kronheimer's exterior. For the remaining
exterior it forces $|x+y|=1$. Lemma~\ref{lem:two} gives just two
nonzero terms, contradicting \eqref{eq:alex}.

Finally take the three-strand braids of \cite[Proposition~5.6]{AP}
\[
 \gamma_j=\sigma_1^{-1}\sigma_2\sigma_1^{2j+1}\sigma_2,
 \qquad
 \Delta_{\widehat\gamma_j}(z)=
 z^{-j}\left(2+3\sum_{i=1}^{2j-1}(-z)^i+2z^{2j}\right),\quad j\ge1 .
\]
The permutation is a three-cycle. The breadth is $2j$ and
\eqref{eq:alex} has exactly $4j+2$ terms. All coefficients have
absolute value two or three. A symplectic form inducing this
orientation would give a canonical count of absolute value one.
\end{proof}

There are also symplectic examples on the same topological manifold.
Take the closure of $(\sigma_1\cdots\sigma_{d-1})^{d+1}$,
the knot $T(d,d+1)$ of Theorem~\ref{thm:E}. The Lagrangian core of
$V$ is essential. Choose a closed form with positive integral on
the core and modify it by an exact form near the core so that it
restricts to an area form. A small positive multiple added to
$\omega$ makes the torus symplectic. The torus knots are fibered,
so the indicated product gluing is a symplectic sum
\cite[Theorem~4.2]{Ni}. Their Alexander breadths $d(d-1)$ distinguish
the resulting oriented smoothings. Here the knot is the same as for
$p-L$, but the peripheral identification and the fundamental group
have changed.

\subsection*{Forgetting the orientation}

The distinction between different normalized polynomials in this
family persists if we forget the orientation. In the reverse
orientation the core is still essential and $b^+=2$. Applying the
same knot surgery formula to $-V$ shows that each nonempty line
polynomial on $-V_K$ in the core direction is divisible by
$\Delta_K$. This uses the variable for a step of twice the primitive
core dual. Reversing the product circle, or taking the mirror knot,
does not affect the symmetrized factor.

Suppose that $V_K$ is orientation-preservingly diffeomorphic to
$-V_J$, with $\Delta_K,\Delta_J$ both nonconstant. The torus on the
second side is represented in the collar. Its dual pulls back to an
isotropic vector perpendicular to the support on the first side, hence
to $\pm t$ by the preceding argument. We get
$\Delta_J\mid\Delta_K$. The inverse orientation-reversing comparison
gives the reverse divisibility. If just one polynomial is constant,
compare its two canonical terms with the reverse of the other
manifold. Each nonempty line on the latter has at least two terms,
since breadths add. The difference of the two canonical terms has
positive square, so they cannot lie on a null line.

For a nonmonic polynomial the manifold admits no symplectic form
in either orientation. Suppose there were one. The canonical class
has square eight and nonzero count of absolute value one. On its
line the extreme coefficients are divisible by the leading coefficient
of $\Delta_K$. If the symplectic class pairs nontrivially with the
line direction, the canonical term must be an extreme term by Taubes's
inequality. If it pairs trivially, the entire line attains equality,
contradicting uniqueness of the maximizing class. The reverse
orientation argument needs no nonvanishing assumption on $-V$.
The exclusion of all direct fillings in Theorem~\ref{thm:G} uses
the specified orientation.

\subsection*{An unoriented comparison with direct fillings}
We give a bound on the exceptions if one allows a reversal of
orientation in the comparison with direct fillings. Among the
nonconstant normalized polynomials, at most three can occur for
$V_K$ diffeomorphic in either orientation to a filling of either $E$
or any of the $C_d$.

Use a bar to indicate that the signed sums of Lemma~\ref{lem:lines}
are computed in the opposite orientation. Let $A_i',B_i'$ be the
signed extension sums on $-E(u),-E(w)$, respectively, for each
square-eight restriction from $-E(m)$. Fix the homology orientations
as in \cite{MMS}. The proof of the limit formula, now with $-E$
and $-C_d$, gives
\[
 \overline H(E,xu+yw)=\max_i|xA_i'+yB_i'|,\qquad
 \overline H(C_d,kL+aw)=\max_i|kd^2 A_i'+da B_i'|.
\]
Indeed, for each positive integer $r$, reversing the orientation in
the topological decomposition of $C_d(p+rkL+ra w)$ presents the
reverse as knot surgery over $-E$ with direct slope
$m+rkd^2u+rda w$. One may reverse the product circle to make the
boundary sign agree. Theorem~1.2 of \cite{AP} identifies the absolute
counts in the corresponding chambers, and the constant terms disappear
on division by $r$. This argument uses no symplectic hypothesis on
the reversed manifolds.

Suppose $V_K\cong -D(b)$ as oriented manifolds. The same isotropic
vector argument identifies the core directions, and so
$\overline H(D,b)=1$. The second formula excludes every $C_d$.
The quotient $t^\perp/\Z t$ for $V_K$ is odd, excluding the even
exterior in either orientation. For \Sz{}'s exterior put
$h=\max_i|B_i'|$. The reverse knot formula at one gives $h$ as the
maximum absolute line sum for $-V_K$. Thus after replacing $b$ by
$-b$ if necessary,
\[
         x+y=h,\qquad
         \max_i|(A_i'-B_i')x+hB_i'|=1 .
\]
If $A_i'=B_i'$ for all $i$, then $h^2=1$. The direct filling is
symplectic and has only two square-eight terms by
Lemma~\ref{lem:two}. On $-V_K$ any nonempty line has at least two
terms with null difference, an impossibility. Otherwise choose one
$i$ with $A_i'\ne B_i'$. Its inequality cuts out an interval of
length at most two in $x$, containing at most three integers.
Each resulting oriented $-E(b)$ determines at most one polynomial
by Theorem~\ref{thm:G}. This proves the bound.

\subsection*{Surgery on a fixed torus}
There is a version in which only a section filling varies. Use the
Whitehead link $J\cup C$, given up to mirroring by the closed braid
$(\sigma_1\sigma_2^{-1})^2\sigma_2^{-1}$ \cite[Fig.~11]{DKL}.
The moving orbits have lengths two and one. With the axis we obtain
the $2+1+1$ construction. Fill the axis meridionally and attach
\Sz{}'s $E$ at $J$, sending the preferred longitude, meridian and
product circle to $(w,u,\pm m)$. Denote the resulting exterior by $W$.
Meridionally filling $C$ gives $V$, since $J$ is unknotted.

The group of $W$ is $\Z^2$. Indeed killing the meridian of $J$
leaves the group of the unknot $C$. The longitude of $J$ is trivial
there by zero linking, and the product circle is identified with
a generator of $\pi_1(E)$. In particular the meridian of $C$
has infinite order in homology. The pair sequence shows that the
torus $C\times S^1$ in $V$ is nullhomologous.

Use the handedness of \cite[Example~4.2]{SW}. Filling along
$\mu_C+j\lambda_C$ gives $V_{K_j}$, where $K_j$ is the resulting
twist knot. Zero linking leaves the longitude of $J$ unchanged.
For $j\ge2$,
\[
                  \Delta_{K_j}(z)=1-j(z+z^{-1}-2).
\]
There are six nonzero square-eight counts and their largest absolute
value is $2j+1$. Thus this one torus gives infinitely many distinct
exotic smoothings of $V$. In fact one may add any multiple of the
product circle to the filling slope. A circle-valued map for linking
with $C$ is constant up to homotopy on the $J$ boundary and can be
made constant there. Shearing the product circle by this map removes
the extra multiple without changing the attachment of $E$.

\section{Replacing a corner by a knotted torus exterior}\label{sec:kk}

\subsection*{The quotient of the corners}
It is useful first to locate the tori of the symmetric construction.
Consider the involution interchanging the two copies, with $G_1$ and
the original meridional filling. Denote its quotient by $Q$ and its
branch torus by $F$. We proved in \S\ref{sec:even} that $Q$
is a homotopy sphere. We do not assume it is diffeomorphic to $S^4$.

Number the cycles in column $K$ of \S\ref{sec:mix} from top to bottom,
omitting the fifth cycle but keeping the original numbers.
The interchange acts on the unoriented three-corner cycles by
$(1\ 4)(2\ 3)$. Each pair therefore gives a torus in $Q$ disjoint
from $F$. On the two remaining tori one reads the involution at
cuff $2$ of $B$ and cuff $1$ of $H$, respectively, using
\cite[\S\S5.2, 5.5]{Fold}. With angles taken modulo $2\pi$ the result is
\[
\begin{array}{ccl}
\text{cycle}&(\alpha,\psi)\longmapsto&\text{quotient}\\ \hline
6 &(\alpha+\pi,\pi-\psi)&\text{Klein bottle}\\
7 &(\alpha-2\psi+\pi,\pi-\psi)&\text{annulus}.
\end{array}
\]
Indeed the first map is free and reverses orientation. In the coordinates
$(\alpha-\psi,\psi-\pi/2)$ the second reverses the last coordinate and
fixes the first. Its fixed circles give the two boundary components
on $F$. The torus $F$ itself comes from the circle fibers over the
fixed oval \cite[\S9.1]{Fold}. The calculation leaves the knot types of
the two quotient tori undetermined.

The branched pair $(Q,F)$ is smoothly distinct from the
standard pair. To see this, write $(z,s),(w,t)\in S^2\subset
\C\times\mathbb R$. The double cover of $S^4$ branched over
the standard torus is given by
\[
 S^2\times S^2\longrightarrow S^4\subset\C^2\times\mathbb R,\qquad
 (Z,W,h)=\left(z\sqrt{\frac{1+t^2}{2}},\,
                w\sqrt{\frac{1+s^2}{2}},\,st\right).
\]
Indeed $|Z|^2+|W|^2+h^2=1$ and
\[
              |W|^2-|Z|^2+2ih=(s+it)^2 .
\]
Off the zero set either square root determines $s,t$, and
division recovers $z,w$. The sphere equations follow from
$2|Z|^2=(1-s^2)(1+t^2)$ and its counterpart for $W$.
At the zero set the two angular coordinates are unchanged
and the last display gives complex squaring in the normal
plane. The branch set is the Clifford torus
$|Z|=|W|=1/\sqrt2$ in the equator $h=0$.

Our double cover is $M_{\rm e}$. A diffeomorphism of pairs
would lift since the mod-two meridional character is unique.
One may first straighten the normal disk maps so the lift is
smooth at the ramification locus. This contradicts the construction
theorem. If $Q$ is diffeomorphic to $S^4$, its branch torus is
therefore smoothly knotted in $S^4$. The replacement below uses
a different torus and requires no such identification.

\subsection*{The replacement}
We now use the other gluing, column $S$. Write $E$ for the exterior
of the corner torus at $C_2$ and retain the notation of Theorem~\ref{thm:E}. In particular
\[
 X_1=E(m),\qquad \ell=m+w,\qquad \lambda=-w,\qquad
 \eta=u-w=v-\ell .
\]
Here $\pi_1(E)=\Z\langle m\rangle$ and $u,w$ generate the kernel
of the boundary map. Thus $(\ell,\lambda,\eta)$ is a basis.
We proved in \S\ref{sec:groups} that $E$ is nonspin.
Also $\chi(E)=4$ and $\sigma(E)=0$. In particular $E$ cannot
be the exterior of a torus in $S^4$, which has Euler characteristic two.

In joint work with Azer Akhmedov \cite{AA} we used tori obtained
by adding an orientable $1$-handle to the $6$-twist spin $K_0$ of the
trefoil. We use the subfamily of Kanenobu and Kazama \cite{KK}
specified in \cite[Theorem~3.3]{AA}. Put
\[
 F_k=F(k,0,m_k),\qquad
 m_k=\begin{cases}k& k\text{ odd},\\ k/2& k\text{ even},\end{cases}
 \qquad P_k=S^4\setminus\operatorname{int}\nu F_k,\quad k\ge2.
\]
For $G_k=\pi_1(P_k)$ we have $|G_k'|=k^3$. The peripheral image
is infinite cyclic, generated by the meridian $\mu$. Consequently
every zero-linking longitude is nullhomotopic in $P_k$. In particular
$F$ and $F_k$ have the same boundary homomorphism onto their peripheral
images in suitable bases, although the exterior groups distinguish
$F$ from every $F_k$.

Let $\alpha$ be the belt circle of the surface handle pushed off along
its compression disk, and complete it to a zero-linking basis
$\alpha,\beta$. For an orientation-reversing gluing
$f:\partial P_k\to\partial E$, write $Z(f)=E\cup_f P_k$ and put
\[
 [f(\mu)]=p[m],\qquad [f(\alpha)]=a[m],\qquad
 [f(\beta)]=c[m]\quad\text{in }H_1(E).
\]
We take affine representatives of the gluing maps up to isotopy. We use additive notation on the boundary and write $H=S^2\times S^2$.

\begin{main}\label{thm:H}
Put $d=\gcd(a,c)\ge0$, with $\gcd(0,0)=0$. Then
\[
 \pi_1 Z(f)\cong G_k/\langle\!\langle\mu^d\rangle\!\rangle .
\]
The manifold is simply connected precisely when $d=1$. In that case
there is an orientation-preserving diffeomorphism
\begin{equation}\label{eq:common}
                    Z(f)\cong X_1\# H .
\end{equation}
In particular it is homeomorphic to
$2\CP^2\#2\overline{\CP}^{\,2}$.
\end{main}

For example the maps in the direction $\partial E\to\partial P_k$
given by
\begin{equation}\label{eq:oldmap}
 \ell\longmapsto\mu,\qquad \lambda\longmapsto\alpha+n\mu,
 \qquad \eta\longmapsto\pm\beta
\end{equation}
have $d=|n|$, where the sign reverses the boundary orientation.
For $n\ne0$ the groups are computed in \cite[Theorem~8.4]{AA}.
In particular, for $n=6r>0$ their orders are $6rk^3$. For $n=0$
we recover $G_k$. Already $n=2$ distinguishes two cases. The
derived group has order $\gcd(3,k)$ and the quotient by it has
order two. Thus the group is cyclic of order two for $3\nmid k$
and is the symmetric group on three letters for $3\mid k$.

\begin{proof}[Fundamental group and intersection form]
The boundary surjects onto $\pi_1(E)$. Equivalently one can use
van Kampen with a generator $t$ on the $E$ side, imposing
$\mu=t^p$, $t^a=t^c=1$ on $G_k*\langle t\rangle$.
Since $\gcd(p,a,c)=1$, choose $b$ with $pb\equiv1\pmod d$
when $d>0$. Then $t=\mu^b$. For $d=0$ one has $p=\pm1$.
These substitutions and their inverses give the indicated quotient.
Its abelianization is $\Z/d\Z$, and $\mu$ normally generates $G_k$
by meridional filling. This proves the criterion.

The pieces have Euler characteristics four and two and signature zero.
For $d=1$ we get $b^+=b^-=2$. Since $w_2$ restricts to $w_2(E)\ne0$,
the unimodular form is odd. Freedman's theorem \cite{Freedman} gives
the homeomorphism.
\end{proof}

\subsection*{Circle surgery in two boundary directions}
We give the details of the smooth comparison. For a basis $(s,r,z)$
of $H_1(\partial E)$ denote by $P(s,r)$ the result of surgery on the
$r$-circle of the core torus of $E(s)$.

\begin{lemma}\label{lem:plane}
The oriented diffeomorphism type of $P(s,r)$ is independent of the
framing of the circle and depends only on the sublattice spanned by
$s,r$. If this sublattice maps onto $H_1(E)$, then
$P(s,r)\cong X_1\#H$.
\end{lemma}
\begin{proof}
There is a spherical class in $E$ pairing nontrivially with $w_2(E)$.
Indeed $H_1(E)$ is free, so such an integral two-class exists, and
the Hopf exact sequence maps $\pi_2(E)$ onto $H_2(E)$ since
$H_2(\Z;\Z)=0$. The same sphere map has odd pairing in every filling.

We recall why this disposes of the framing even for an essential
circle. Modify the constant homotopy of the circle on an interior disk
of its trace by the sphere map. Relative to the ends, a generic
perturbation is an isotopy of circles. Failure of immersion has
codimension four on a two-dimensional parameter space, and the
equal-time double point problem has three parameters in dimension four.
After identifying the ends, the oriented rank-three normal bundle of
the family over the torus has nonzero $w_2$, since the tangent line
along the circles is trivial. Thus the transported framing differs
from the original by the generator of $\pi_1SO(3)$. Isotopy extension
identifies the two surgeries.

Adding a multiple of $s$ to $r$ leaves the core direction unchanged.
To interchange $s$ and $r$, apply the two-arc decomposition
in the proof of Theorem~\ref{thm:F} to $D_r^2\times D_s^2\times S_z^1$.
The incoming part $S_r^1\times D_s^2\times S_z^1$ is the cap of
$E(s)$ and the outgoing part $D_r^2\times S_s^1\times S_z^1$
is the cap of $E(r)$. The intermediate level is therefore
$P(s,r)$ from one side and $P(r,s)$ from the other. Reversing
either circle has no effect. These operations generate all
changes of basis of the plane.

Choose a basis $(s',r')$ with images $[m],0$ in $H_1(E)$.
Then $E(s')$ is simply connected and surgery on the nullhomotopic
circle gives $E(s')\#H$ by the framing argument. If $s'\ne m$, write
$s'=m+hr_0$ with $r_0$ primitive in the boundary kernel. Both
$(s',r_0)$ and $(m,r_0)$ extend to bases. Comparing $P(s',r_0)$ and
$P(m,r_0)$ proves the assertion.
\end{proof}

\subsection*{Compressing the separating three-torus}
\begin{proof}[Proof of the smooth assertion of Theorem~\ref{thm:H}]
Assume $d=1$. We identify boundary classes using $f$.
In the surface handle $D^2\times[-1,1]$ the torus meets the handle
in $\partial D^2\times[-1,1]$. Trim the middle disk to a proper disk
$D$ in $P_k$. Its two normal directions, the interval coordinate and
the normal to the handle, give the product framing on $\alpha$.
Transfer $\nu D$ from $P_k$ to $E$. The new separating manifold
is the boundary of
\[
       L=(T^2_{\mu,\beta}\setminus\operatorname{int}D^2)
                       \times D^2_\alpha,
\]
a four-dimensional handlebody with two one-handles. In fact the
transferred two-handle is the product of the missing disk with
$D^2_\alpha$. Capping the $E$ side by $L$ gives $B=E(\alpha)$.

On the other side put $R=\overline{P_k\setminus\nu D}$.
This is the exterior of $K_0$ with a proper arc drilled out.
To see this, thicken the union of the punctured sphere left after
removing the two feet and the full surface handle. The handle
collapses onto its lateral annulus and middle disk, or onto its end
disks and axial arc. Rounding the two regular neighborhoods therefore
gives the same exterior, with a meridian away from the feet unchanged.
Restoring the arc neighborhood and then attaching $S^1\times D^3$
to the sphere exterior gives
\[
    M_0=(S^4\setminus\operatorname{int}\nu K_0)\cup(S^1\times D^3).
\]
Together these two pieces form a copy of $L$, since the arc
neighborhood is a one-handle on $S^1\times D^3$. Boundary
identifications of the two caps extend by Laudenbach--Po\'enaru
\cite{LP}. In particular we can use the above product coordinates
on the common boundary.

Take the usual two based loops $\mu,\beta$ of the punctured torus
with $\mu$ over a point off the feet. Denote their images in
$\pi_1(R)\cong\pi_1(M_0)$ by $x,y$. This follows since
$\partial L\to L$ induces an isomorphism on fundamental groups.
Here $x$ is a meridian of $K_0$. Putting the disk neighborhood back
on the $R$ side attaches the dual two-handle along the boundary of
the punctured torus. Hence
\begin{equation}\label{eq:dual}
 G_k=\pi_1(M_0)/\langle\!\langle[x,y]\rangle\!\rangle,
 \qquad y=1\quad\text{in }G_k .
\end{equation}
The last equality uses the zero-linking hypothesis. We do not need
$y$ to vanish in $\pi_1(M_0)$.

To recover $Z(f)$ from the two capped manifolds, attach $L\times I$
along its ends, as in \cite[proof of Proposition~5.4]{AP}. Relative
to the ends the zero-handle of $L$ gives a five-dimensional
one-handle joining $B$ to $M_0$. Its two one-handles give two
circle surgeries on $B\#M_0$, each matching the corresponding
loops of the two caps with opposite orientations.

Now $\pi_1(B)=\Z/a\Z$. Since $\gcd(a,c)=1$, choose $q$ so that
$p+cq\in a\Z$, taking $p+cq=0$ if $a=0$. For the handle decomposition of $L$ use the same twisted spine
at both ends of $L\times I$, leaving the gluing unchanged. A Dehn twist
on the punctured torus gives the free basis $(\mu\beta^q,\beta)$, up to simultaneous
conjugation. The first member is nullhomotopic in $B$. The first surgery circle
is therefore freely homotopic, hence isotopic by general position,
to a representative of $xy^q$ in $M_0$, up to reversal. Transport
the second circle with this isotopy.

Let $\Sigma$ be the result of that surgery on $M_0$. Imposing
$xy^q=1$ forces $[x,y]=1$, so the quotient factors through
\eqref{eq:dual}. Then $y=1$ and $x=1$, and $x$ normally generates the group of the sphere exterior by meridional filling.
Thus $\Sigma$ is simply connected. Since $\chi(M_0)=0$ it is a
homotopy four-sphere. The quotient on the original free product
$\pi_1(B)*\pi_1(M_0)$ has killed the second factor and left the
first unchanged. The second circle in $B\#\Sigma$ therefore represents
the core direction $\beta$ in $B$, up to conjugacy and reversal.
It can be isotoped into $B$. Lemma~\ref{lem:plane} yields
\[
         Z(f)\cong P(\alpha,\beta)\#\Sigma
                \cong X_1\#H\#\Sigma .
\]

Finally choose a disjoint representative of $x$ in $M_0$, namely
the core of $S^1\times D^3$, framed to undo the surgery on $K_0$.
Operating on $x$ first leaves $S^4$, and the remaining circle
surgery gives a standard $S^2$-bundle over $S^2$. In reverse order
one gets $\Sigma\#J$, where $J$ is such a bundle. Parity identifies
the bundles, so $\Sigma\#J\cong J$. Since $X_1$ has an odd spherical
class, the two choices of bundle give diffeomorphic sums with $X_1$
by the framing argument of Lemma~\ref{lem:plane}. This proves
\eqref{eq:common} without cancelling a stabilization.
\end{proof}

\section{Exotic embeddings of the separating three-torus}\label{sec:embed}
Varying $k$ distinguishes the decompositions in Theorem~\ref{thm:H}
even topologically, since the complementary groups are $\Z$ and $G_k$.
We next keep $k$ fixed. Both complementary manifolds will remain
unchanged up to diffeomorphism.

\begin{main}\label{thm:I}
For every $k\ge2$ there are infinitely many smooth embeddings of
$P_k$ in $X_1\#(S^2\times S^2)$ with exterior diffeomorphic to $E$.
They are topologically ambiently isotopic. No orientation-preserving
diffeomorphism of the ambient manifold takes one boundary three-torus
to another. After discarding finitely many indices the same holds
without the orientation requirement. The embeddings are obtained by
opposite surgeries on a bisection and a trisection in a single collar.
\end{main}

\begin{proof}
Let $g_j:\partial E\to\partial E$ fix $u,w$ and take $m$ to $m+jw$.
For $j\ge0$ let $f_j=g_j f_0$, where $f_0$ is the inverse of
\eqref{eq:oldmap} with $n=1$. Explicitly
\begin{equation}\label{eq:fj}
 f_j(\mu)=\ell+jw,\qquad f_j(\alpha)=\lambda-\ell-jw,
 \qquad f_j(\beta)=\pm\eta .
\end{equation}
Write $Z_j=Z(f_j)$ and $T_j$ for its separating three-torus.
The image of $\alpha$ in $H_1(E)$ is $-[m]$, so Theorem~\ref{thm:H}
applies to every $Z_j$.

We realize this change by braiding. Insert a collar
$\{r_-\le |z|\le r_+\}\times S^1_u\times S^1_w$ between $P_k$
and $E$ in $Z_0$, with $m$ the positive angular circle in $z$.
Attach the inner end by $f_0$ and identify the outer end with
$\partial E$. Choose $r_-<\rho_2<\rho_3<r_+$ and put
\[
 F_d=z^d-\rho_d^d u,\qquad d=2,3,\qquad
 n_2=-j,\quad n_3=j .
\]
On the two tori $F_d=0$ use the slopes $p_d+n_dw$, where $p_d$
is the positive meridian in the $F_d$ coordinate. As in
Lemma~\ref{lem:cap}, subtract $\sum_d n_d\arg F_d/(2\pi)$
from $w$. On the inner collar each $F_d/(-\rho_d^d u)$ has a
logarithm, and $n_2+n_3=0$. Thus the shear can be made the identity
there. At the outer end $F_d/z^d$ has a logarithm and
$2n_2+3n_3=j$. The shear identifies the surgered collar with
the original collar by $m\mapsto m-jw$ on the outer boundary.
The inverse changes the attachment to $g_j f_0$, leaving $P_k$
fixed. This is the reason for using two degrees.

We next extend $g_j$ topologically. The boundary surjects on
$\pi_1(E)$, and for $\Lambda=\Z[t^{\pm1}]$ its Alexander module is
\[
 H_1(\partial E;\Lambda)\cong(\Lambda/(t-1))^2.
\]
Indeed the induced cover is $\mathbb R\times T^2$. In coordinates
$(m,u,w)$ a lift acts by $(s,x,y)\mapsto(s,x,y+js)$.
It acts trivially on the module. Hence $g_j$ and the identity
isometry of the equivariant intersection form of $E$ induce the same
map of the boundary Blanchfield form. The Kirby--Siebenmann
invariants agree. The extension theorem of Conway and Powell
\cite[Theorem~1.10]{CP} gives an orientation-preserving
homeomorphism of $E$ extending $g_j$. Together with the identity on
$P_k$ it gives a homeomorphism $h_j:Z_0\to Z_j$.

Take $h_0=\operatorname{id}$. Put $W=X_1\#H$ and choose
orientation-preserving diffeomorphisms
$d_j:Z_j\to W$. For $j>0$ the isometry induced by $d_jh_jd_0^{-1}$ can be
undone by a diffeomorphism of $W$ by Wall's theorem
\cite[Theorem~2]{Wall}, since $X_1$ is simply connected and its
form is indefinite. Postcompose $d_j$ by this diffeomorphism.
Then $d_jh_jd_0^{-1}$ is topologically isotopic to the identity by
\cite[Theorem~A]{OP}, since $W$ is closed, simply connected and
nonspin and the action on $H_2$ is trivial. As $h_j$ is the identity
on $P_k$, this gives the asserted ambient isotopy of the embeddings
$d_j|_{P_k}$.

To distinguish the images of the boundaries, cut along $T_j$. The
side with infinite cyclic fundamental group is intrinsically specified.
Consider all slopes on the cut whose images generate $H_1(E)$ and
vanish in $H_1(P_k)$. By \eqref{eq:fj} they
are exactly
\[
       \pm\big(m+(j+2)w+b(u-w)\big),\qquad b\in\Z .
\]
Indeed they belong to $\langle f_j(\alpha),f_j(\beta)\rangle$,
and the first coefficient in this basis must be $\pm1$. For every
one of these unoriented slopes $s$, equation~\eqref{eq:both} gives
\[
              M(E(s))=|1-b-(j+2-b)|=j+1.
\]
Thus the oriented pair determines $j$. The computation allows all
changes of boundary coordinates induced from either side.

There is also a direct check of the count. Put $x=b$, $y=j+2-b$
and $r=\gcd(x,y)>0$. The primitive Lagrangian push-off
$L=(xv+y\ell)/r$ maps to $q'[m]$ with $q'=(j+2)/r>0$.
The normalized slope is $m+r(L-q'm)$, so
\cite[Corollary~9.6]{AP} gives $|1-rq'|=j+1$.
\end{proof}

In fact the three-tori with sufficiently large indices remain
pairwise distinct without orientations. In any comparison the line
$\Z\eta$ is intrinsic as the intersection of the two homology kernels.
Diffeomorphisms of $E$ preserving this line act on generator slopes
modulo sign and $\Z\eta$ by $N\mapsto\pm N+c$, where $N=x+y$
on $m+xu+yw$. A translation in the image has square preserving
$|1-N|$ for every $N$, since the square preserves orientation.
Hence every translation is trivial, and the image contains at most
one reflection. Such a reflection cannot relate distinct sufficiently
large values of $N=j+2$.

The invariant used here is evaluated after cutting and filling the
cyclic side. On the closed manifold $W$ itself, characteristic
squares are divisible by eight and the expected Seiberg--Witten
dimension $(c_1^2-12)/4$ is odd. Since $b_1=0$, the ordinary
invariants vanish. Neither orientation admits an almost complex
structure, since $2\chi+3\sigma=12$ cannot be a characteristic square.
Whether $X_1\#H$ is diffeomorphic to
$2\CP^2\#2\overline{\CP}^{\,2}$ remains open here.

\end{document}